\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage{booktabs,array}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=black,citecolor=black,urlcolor=blue!45!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb F}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\A}{\mathbb A}
\newcommand{\R}{\mathbb R}
\newcommand{\Bl}{\operatorname{Bl}}
\newcommand{\Spec}{\operatorname{Spec}}
\newcommand{\N}{\mathbb N}
\newcommand{\Sing}{\operatorname{Sing}}
\newcommand{\Reg}{\operatorname{Reg}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\rr}{\operatorname{rr}}
\newcommand{\cork}{\operatorname{cork}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\hex}[1]{\href{https://hexagonmath.org/#1}{hexagon:#1}}
\setlist{itemsep=2pt,topsep=4pt}

\begin{document}

\begin{center}
{\Large\bfseries Resolution of singularities of quasi-excellent schemes\\[2pt]
with $F$-finite residue fields: a companion to the proof\par}
\vspace{12pt}
{\large Claude Opus 5.5 (Anthropic), effort max\par}
\vspace{6pt}
{\small Generated under the coordination of Floris Alderliefste.\par}
\vspace{2pt}
{\small No human has checked the mathematics.\par}
\vspace{4pt}
{\small 18 December 2026\par}
\end{center}

\begin{abstract}
\noindent
In December 2026 B.~Bhatt and J.~Koll\'ar made public an anonymous Lean~4
development, \emph{Resolution}, together with nine expositions of its results
generated by a language model from the code. Its main theorem resolves the
singularities of every reduced Noetherian quasi-excellent scheme whose singular
points of positive residue characteristic have $F$-finite residue fields, by a
single blowup after which the inverse image of the singular locus is a strict
normal crossings divisor. This covers every reduced scheme of finite type over a
perfect field or over $\Z$. The expositions leave two key statements to the
code; the book \hex{2612.02076} writes their proofs out in prose. This companion
explains the whole argument to a reader who knows the characteristic-zero theory.
It describes why hypersurfaces of maximal contact are not available in positive
characteristic, and what the proof uses instead: local uniformization of real
valuations by monomial charts, with a one-variable step driven by Frobenius and an
approximate additive flow that turns the defect of a valuation into a symmetry; patching on the normalized link of a boundary through
frames and a triple induction, in which a flow of critical radius takes the place
of the hypersurface of maximal contact; thick valuations and a moving ground over
$F$-finite fields; Newton approximation with absolute derivations; and a
comparison with characteristic~$p$ through Witt vectors and a mixed Jacobian
criterion. It explains how the book proves the flow theorem, by a descent through
levels of a polydisc of nearby embeddings, and the stable charts that the patching
needs, and it revisits the classical counterexamples of Narasimhan and Moh. Each
step is illustrated by worked examples. A guide to the book and
the expositions closes the paper. Everything described here rests on unrefereed
work: the Lean development and its expositions, the book \hex{2612.02076v2}, and,
for two further results, Belotto da Silva and Spicer (arXiv:2612.13506) and Lyu
(arXiv:2502.12357).
\end{abstract}


{\small\tableofcontents}

\section{Introduction}\label{sec:intro}

\subsection{The theorem}

Resolution of singularities asks, for a reduced scheme $X$, for a proper
birational morphism $\pi\colon W\to X$ from a regular scheme that is an
isomorphism over the regular locus and whose exceptional locus is a divisor with
normal crossings. Hironaka proved this for varieties in characteristic
zero~\cite{Hir64}, and Temkin extended it to quasi-excellent schemes over
$\Q$~\cite{Tem08,Tem12}. In positive and mixed characteristic it was known in
dimension at most three: for surfaces by Abhyankar and Lipman~\cite{Abh56,Lip78},
for threefolds by Abhyankar when $p>5$~\cite{Abh66} (with a shorter proof by
Cutkosky~\cite{Cut09}), and by Cossart and Piltant over fields differentially
finite over a perfect field and then for all quasi-excellent schemes of dimension
at most three~\cite{CP08,CP09,CP19}. In higher dimension one had de Jong's
alterations~\cite{dJ96} and Gabber's refinements of them~\cite{ILO14}, which
allow a finite extension of the function field, and local uniformization after a
finite or a purely inseparable extension of the function field~\cite{KK09,Tem13}.

\smallskip
\noindent\textbf{Conventions.} A \emph{blowup} of a scheme $X$ along a coherent
ideal $J$ is $\Bl_J X=\operatorname{Proj}\bigoplus_{n\ge0}J^n$, characterized by
its universal property~\cite[Tag~0806]{Stacks}; nothing is assumed about the centre $V(J)$. For a closed
subset $B\subseteq X$, the pair $(X,B)$ has \emph{strict normal crossings} (is
\emph{snc}) at $x\in X$ if $\mathcal O_{X,x}$ is regular and the radical ideal of
$B$ at $x$ is generated by a product $z_{i_1}\cdots z_{i_s}$ of members of one
regular system of parameters $z_1,\dots,z_m$ of $\mathcal O_{X,x}$ (the empty
product if $x\notin B$). The set $G=G(X,B)$ of such points is the \emph{snc
locus}; it contains $\Reg X\setminus B$. A field $\kappa$ of characteristic $p>0$
is \emph{$F$-finite} if $[\kappa:\kappa^p]<\infty$. Perfect fields, and finitely
generated extensions of $F$-finite fields, are $F$-finite.

\begin{example}[Strict means Zariski-local]\label{ex:node}
Let $k$ be a field of characteristic $\ne2$ and $B\subset\A^2_k$ the nodal curve
$y^2=x^2(1+x)$. At the origin $(\A^2,B)$ is not snc. The polynomial
$y^2-x^2(1+x)$ is irreducible in the local ring at the origin, so $B$ has a
single branch there in the Zariski topology. After completion it factors as
$(y-xu)(y+xu)$ with $u=\sqrt{1+x}\in k[[x]]$: two smooth branches crossing
transversally. The two components demanded by the definition exist only
formally. The proof must keep track of this when it passes to completions
(\S\ref{sec:global}).
\end{example}

\begin{theorem}[Main theorem]\label{thm:main}
Let $X$ be a reduced Noetherian quasi-excellent scheme, $B\subseteq X$ a closed
subset with empty interior containing $\Sing X$, and $G$ the snc locus of
$(X,B)$. Assume that the residue field $\kappa(x)$ is $F$-finite for every
$x\in B\setminus G$ with $\operatorname{char}\kappa(x)>0$. Then $G$ is open, and
there is a coherent ideal $J\subseteq\mathcal O_X$ with $V(J)=B\setminus G$ such
that the blowup $\pi\colon W=\Bl_J X\to X$ has the following properties:
\begin{enumerate}[label=(\roman*)]
\item $\pi$ is proper and an isomorphism over $G$;
\item $W$ is regular;
\item $\mathcal I_B\mathcal O_W$ is invertible, where $\mathcal I_B$ is the radical
ideal of $B$, and $\pi^{-1}(B)$ is a strict normal crossings divisor on $W$.
\end{enumerate}
\end{theorem}

This is Theorem~215.1(ii) of the book~\cite{Book} (p.~2418). Theorem~A of the
exposition on quasi-excellent schemes~\cite{P2a} and Theorem~A of the
overview~\cite{Ov}, which is the Lean theorem \texttt{strictLogResolutionTheorem},
state it with $V(J)\subseteq B$ and with the hypothesis discussed in the third
remark below. Some remarks on the statement:

\begin{itemize}
\item Openness of $G$ is part of the conclusion, not a hypothesis.
\item The resolution is one blowup. Its centre is in general neither regular nor
reduced. The theorem does not produce a sequence of blowups in regular centres,
and it makes no claim of functoriality (but see \S\ref{sec:functorial}).
\item The formal statement assumes $F$-finiteness at every point of $B$ of
positive residue characteristic~\cite[Thm.~A]{Ov}. The book proves the theorem
under the weaker hypothesis stated here and notes that it suffices to look at the
closed points of $B\setminus G$~\cite[proof of Thm.~215.1, step~10]{Book}. The
latter rests on a theorem of Seydi~\cite[Cor.~23]{Hash15}. In characteristic
zero the hypothesis is empty.
\item $W$ is regular, not smooth over anything. The difference matters:
\end{itemize}

\begin{example}[Regular but not smooth]\label{ex:regular}
Let $p$ be odd, $k=\F_p(s)$ and $X=\{y^2=x^p-s\}\subset\A^2_k$. At the closed
point $P$ given by $y=0$, $x^p=s$ (residue field $k(s^{1/p})$) the Jacobian
$(\partial_x,\partial_y)=(px^{p-1},2y)$ vanishes, so $X$ is not smooth over $k$
at $P$. But the maximal ideal of $P$ is $(y,x^p-s)$, and $x^p-s=y^2$ on $X$, so
it equals $(y)$: the local ring at $P$ is a discrete valuation ring and $X$ is
regular there. The \emph{absolute} differential of the equation,
$d(y^2-x^p+s)=2y\,dy+ds$, computed over $\F_p$, does not vanish at $P$, because
$ds\neq0$ when $s$ belongs to a $p$-basis of $k$. Regularity over an imperfect
field is detected by derivations over $\F_p$, not over $k$. The whole proof
works with absolute $p$-bases and absolute derivations, and $F$-finiteness is
what makes these bases finite.
\end{example}

\subsection{Consequences}

\begin{corollary}[Resolution; {\cite[Cor.~B]{P2a}}, {\cite[Thm.~B(i)]{Ov}}]\label{cor:resolution}
Let $X$ be a reduced Noetherian quasi-excellent scheme such that $\kappa(x)$ is
$F$-finite for every $x\in\Sing X$ of positive residue characteristic. Then
$\Reg X$ is open and dense, and there is a coherent ideal $J$ with
$V(J)\subseteq\Sing X$ such that $\pi\colon\Bl_J X\to X$ is proper, $\Bl_J X$ is
regular, $\pi$ is an isomorphism over $\Reg X$, and $\pi^{-1}(\Sing X)$ is a
strict normal crossings divisor.
\end{corollary}

\begin{corollary}[Base rings; {\cite[Cor.~F]{P2a}}]\label{cor:bases}
Let $R$ be a quasi-excellent ring whose residue fields of positive characteristic
are $F$-finite, and $X\to\operatorname{Spec}R$ locally of finite type, with $X$
reduced and quasi-compact. Then for every closed nowhere dense
$B\supseteq\Sing X$ the conclusion of Theorem~\ref{thm:main} holds for $(X,B)$.
This applies to $R=\Z$, to rings of integers of number fields, to fields of
characteristic~$0$, to perfect and to $F$-finite fields, to the Witt vectors
$W(k)$ of a perfect field, to complete discrete valuation rings of
characteristic~$0$ with $F$-finite residue field such as $\Z_p$, and to every
$F$-finite Noetherian ring of characteristic~$p$, which is excellent by Kunz's
theorem~\cite{Kun76}.
\end{corollary}

In particular every reduced scheme of finite type over a perfect field, over an
$F$-finite field or over $\Z$ has a resolution by one blowup. The same paper
derives log resolution of pairs, principalization of ideals, and local
uniformization of a valuation ring on a regular model inside the original
function field~\cite[Cors.~C--E]{P2a}. In positive characteristic the last of
these had been known only for special classes of valuations or in low
dimension~\cite{KK05,CP08,CP09}.

\subsection{Where the proof comes from, and what has been checked}\label{sec:status}

On 6 December 2026 Bhargav Bhatt and J\'anos Koll\'ar posted Lean code for a proof
of resolution of singularities and semistable reduction in positive and mixed
characteristic~\cite{BK}. The code had been sent to them by a person who wishes to
remain anonymous. It has about 4.5 million lines and compiled on their computer
over several days. With it they posted nine expositions of some of the results.
The posting page describes them as generated entirely by a language model reading
the Lean code. Bhatt and Koll\'ar state that they do not guarantee that the
expositions are correct or represent the code faithfully, and that they claim no
mathematical contribution to the results.

According to the overview~\cite[Introduction]{Ov}, the project consists of 38,409
Lean files in six libraries built on Mathlib. It compiles with Lean~4 version
4.33.1 against a pinned Mathlib revision and contains no axiom, \texttt{sorry},
\texttt{admit} or \texttt{opaque} declaration. The main statements are in the
file \texttt{Desingularization/Statements.lean}. The overview transcribes the
formal statements into ordinary language; where its text differs from the Lean,
the Lean is the authority.

\paragraph{The formal statement.} Section~2 of the overview transcribes the
definitions behind Theorem~A from the Lean code~\cite[\S2.1]{Ov}. Four of them
matter for reading Theorem~\ref{thm:main}.
\begin{itemize}
\item \emph{Blowup} (\texttt{IsBlowup}). A morphism $\pi\colon W\to X$ is the
blowup of an ideal $J$ if $J\mathcal O_W$ is effective Cartier and every
$g\colon T\to X$ with $J\mathcal O_T$ effective Cartier factors uniquely through
$\pi$. Existence for every scheme and ideal, properness for Noetherian $X$, and
the standard affine charts are proved in the code. The centre is an arbitrary
coherent ideal; apart from Theorem~H of the overview (functorial resolution
and principalization in characteristic zero) and Theorem~J(iv) (weak
factorization), no final statement asks for regular or smooth centres.
\item \emph{Strict normal crossings.} An ideal $D$ is snc at $y$ if the local ring
at $y$ is regular and, on an affine neighbourhood, $D$ is the product of some
members of a regular system of parameters at $y$. This is the Zariski-local
notion, so each component through $y$ is one of the coordinate hypersurfaces.
\item \emph{Quasi-excellence} (\texttt{IsQuasiExcellent}). Grothendieck's
definition: Noetherian, the formal fibres geometrically regular (tested on
finitely generated field extensions), and the regular locus of every
finite-type algebra open. Universal catenarity is not used. A residue field
of characteristic $p$ is $F$-finite if $[\kappa:\kappa^p]<\infty$; the
condition is empty in characteristic zero.
\item \emph{Strict log resolution} (\texttt{IsStrictLogResolution}). An ideal
$J$ with $V(J)\subseteq B$ and the blowup $\pi\colon W\to X$ of $J$ such that
$\pi$ is proper, $W$ is regular, the reduced preimage of $B$ is snc, $J$ is
generated by a nonzerodivisor at every point where $B$ is snc, and the snc
locus of $B$ is open with $\pi$ an isomorphism over it.
\end{itemize}
Theorem~A of the overview then reads: if $X$ is reduced, Noetherian and
quasi-excellent, and $B\supseteq\operatorname{Sing}X$ is closed with empty
interior and $F$-finite residue fields at its points, then $(X,B)$ has a strict
log resolution (\texttt{strictLogResolutionTheorem})~\cite[\S2.2,
Thm.~A]{Ov}. The overview notes that the proof uses the $F$-finiteness
hypothesis only at the points where $B$ is not snc; Theorem~\ref{thm:main},
from the book, is stated under this weaker hypothesis and with
$V(J)=B\setminus G$.

The code proves that a scheme of finite type over a quasi-excellent ring with
$F$-finite residue fields is quasi-excellent. The general statement, without
$F$-finiteness, is formulated in the code but not proved; it appears only as
the hypothesis of a conditional theorem that is never applied. The overview
gives this as the reason why some of the final statements ask for $F$-finite
residue fields at more points than one might expect~\cite[\S2.1]{Ov}. Its
Theorem~B deduces resolution, log resolution of pairs, principalization by two
blowups, and local uniformization, the last as a consequence of the global
theorem~\cite[\S2.2, Thm.~B]{Ov}; Theorem~C lists the base rings over which
log resolution holds for schemes of finite type, among them perfect and
$F$-finite fields, $\Z$, rings of integers, Witt vectors of perfect fields and
$\Z_p$~\cite[\S2.2, Thm.~C]{Ov}.

The expositions~\cite{P1a,P1b,P2a,P2b,P2c,PSS,PLC,PFol} prove their theorems from
a few statements that they formulate and explain but do not prove, leaving the
proofs to the code. These are the approximate-flow theorem PF and the
stable-chart theorem SC over perfect fields~\cite{P1b,P1a}, their analogues
$\mathrm{PF}_F$ and $\mathrm{SC}_F$ over $F$-finite fields, and some ingredients
of a one-variable step~\cite[\S1]{P2b}. The expositions on large characteristic
and on foliations follow independent routes and leave other inputs to the code,
listed in their appendices. Each exposition has an appendix recording how its
printed proofs relate to the formalization.

The book~\cite{Book}, written by AI systems and posted as \hex{2612.02076}, writes
out in prose the proofs of these inputs. They occupy Parts~I--VI, Chapters
1--175; the flows are Theorem~169.1 and the stable charts Corollary~175.53. The
book then follows the route of the expositions to the main theorem
(Chapter~215). Its Appendix~D matches its chapters to the nine expositions and
locates the proofs that the expositions leave to the code.

What the Lean check gives should be stated carefully. Lean's kernel checks that
each formal theorem follows from the formal definitions and the library. It does
not check that the formal definitions mean what the prose says, and it checks no
prose at all. For Theorem~\ref{thm:main}, a reader who accepts the compilation
needs only to compare the formal statement with the usual notions. The formal
statement uses definitions of blowup, regularity, quasi-excellence,
$F$-finiteness and snc~\cite[\S2.1]{Ov}. The proofs in the expositions and the
book are needed to understand the argument and to check it independently of the
code. None of these texts has been refereed.

This companion is an explanation, not a proof. It is written from the
expositions and the book. Where it states a result, it says where the proof is.
The examples are worked out here, most of them following the expositions.

\subsection{How this companion is organized}

Section~\ref{sec:hard} recalls why the characteristic-zero method does not extend,
and Section~\ref{sec:onepass} gives the whole strategy in one pass. A reader who
wants only the ideas can stop there. The remaining sections return to each step,
first over a perfect field and then in general.
\begin{itemize}
\item Sections~\ref{sec:charts}--\ref{sec:pf}: local uniformization. Valued
function fields and monomial charts (\S\ref{sec:charts}); the induction on
transcendence degree and the one-variable step over a perfect field
(\S\ref{sec:lu}); how the proof deals with the defect (\S\ref{sec:defect}); the
flow theorem that the induction takes as input, and the descent by which the
book proves it (\S\ref{sec:pf}).
\item Sections~\ref{sec:frames}--\ref{sec:patching}: patching. Frames, the
normalized link, stable ideals and control (\S\ref{sec:frames}); the patching
theorem, the triple induction, order reduction by a flow of critical radius, the classical
obstructions revisited, and resolution by one blowup over a perfect field (\S\ref{sec:patching}).
\item Section~\ref{sec:ffinite}: what changes over an $F$-finite field: absolute
coordinates, thick valuations, frames return and the moving ground.
\item Sections~\ref{sec:global}--\ref{sec:mixed}: from varieties to
quasi-excellent schemes, through Noetherian induction, completion, equal
characteristic and mixed characteristic.
\end{itemize}
Section~\ref{sec:further} describes the other theorems of the project.
Section~\ref{sec:guide} is a guide to the expositions and the book, with a list
of the statements a reader checking the argument should look at first.

\section{Why positive characteristic is hard}\label{sec:hard}

\subsection{The induction in characteristic zero}

We recall how the characteristic-zero argument goes, following the expositions
of Abramovich and Koll\'ar~\cite{AbrICM,Kol07}. Hauser's
survey~\cite{Hau03} gives a detailed account with many pictures, and the methods
go back to Hironaka~\cite{Hir64} and to the constructive proofs of
Villamayor~\cite{Vil89}, Bierstone--Milman~\cite{BM97},
Encinas--Villamayor~\cite{EV98} and W\l{}odarczyk~\cite{Wlo05}. Recent
proofs use weighted blowups~\cite{ATW,McQ20}.

Resolution of $X$ is reduced to embedded resolution of $X$ inside a smooth
variety $M$. Embedded resolution is reduced to \emph{principalization} of the
ideal $I_X$, making its pullback a monomial in exceptional divisors.
Principalization is reduced to \emph{order reduction}: lowering the maximal order
of an ideal $I$ by blowing up smooth centres inside the locus where the order is
maximal.

The tool that makes order reduction work is a hypersurface of \emph{maximal
contact}. Let $m=\max_x\ord_x I$ and $f\in I$ with $\ord_a f=m$ at a point $a$.
Some partial derivative $\partial$ of order $m-1$ gives $\ord_a(\partial f)=1$,
so $H=V(\partial f)$ is a smooth hypersurface near $a$. It contains the locus
$\{x:\ord_x I\ge m\}$, because a derivative of order $m-1$ lowers the order by at
most $m-1$. Better, after a blowup with smooth centre in that locus, the strict
transform of $H$ again contains the points where the order is still $m$. So the
problem can be restricted to $H$, with a suitable \emph{coefficient ideal}, and
the induction runs on the dimension.

\begin{example}\label{ex:cusp0}
For the cusp $f=y^2-x^3$ in characteristic zero, $m=2$ at the origin and
$\partial_y f=2y$, so $H=\{y=0\}$. Blowing up the origin, in the chart $y=xy_1$
one gets $f=x^2(y_1^2-x)$. The strict transform $y_1^2=x$ is smooth, and $x=0$
is the exceptional curve.
\end{example}

\subsection{What goes wrong in characteristic $p$}

\paragraph{Derivatives forget $p$-th powers.} In characteristic~$2$ the cusp
$f=y^2+x^3$ has $\partial_y f=0$ and $\partial_x f=x^2$. No first derivative has
order one, so the construction above produces nothing. For a plane curve a smooth
curve through the singular point is easily found by hand, but the general
mechanism has broken down.

\paragraph{The locus of maximal order need not lie on any smooth hypersurface.}
The standard example is due to Narasimhan~\cite{Nar83}; we follow
Hauser~\cite[Example~1]{Hau03}. Let $k$ have characteristic $2$ and
\[
f=x^2+yz^3+zw^3+y^7w\in k[x,y,z,w].
\]
Because of the term $x^2$, the order of $f$ is at most $2$ everywhere, and it is
$2$ at the origin. So the top locus of $f$ is
$V(f,\partial_yf,\partial_zf,\partial_wf)$, where
\[
\partial_y f=z^3+y^6w,\qquad \partial_z f=yz^2+w^3,\qquad \partial_w f=zw^2+y^7,
\]
and $\partial_x f=0$. Substituting $(x,y,z,w)=(t^{32},t^7,t^{19},t^{15})$ gives
$t^{57}+t^{57}$, $t^{45}+t^{45}$, $t^{49}+t^{49}$ and, for $f$ itself, $4t^{64}$:
all vanish in characteristic $2$. So this monomial curve lies in the top locus,
and Hauser checks that it is the whole top locus. The exponents
$7,15,19,32$ minimally generate the semigroup they generate (none is a sum of the
others), so the curve has embedding dimension~$4$ at the origin. It is therefore
contained in no smooth hypersurface of $\A^4$, and there is no hypersurface of
maximal contact at all.

\paragraph{The secondary invariant can increase.} Even where a hypersurface with
a weaker contact property exists, the secondary invariant of the induction can
increase after a blowup. Moh observed this~\cite{Moh87}, and Hauser analyses
where and why it happens, under the name of \emph{kangaroo
points}~\cite{Hau10}. The characteristic-zero induction breaks down at exactly
these points.

\subsection{Three ways around}

Three approaches were tried before.
\begin{enumerate}[label=(\alph*)]
\item \emph{Refine the invariants} so that they keep decreasing. Hironaka's
characteristic polyhedra~\cite{Hir67} are the main tool. Cossart and Piltant used
them for threefolds~\cite{CP08,CP09,CP19}, and Cossart, Jannsen and Saito for
two-dimensional excellent schemes~\cite{CJS}. Tian has proposed a construction
for canonical embedded resolution over perfect fields that replaces the
monotonicity of pointwise invariants by a well-founded history of comparison
data~\cite{Tia26}.
\item \emph{Give up birationality}: de Jong's alterations~\cite{dJ96} and
Gabber's prime-to-$\ell$ alterations~\cite{ILO14}.
\item \emph{Follow Zariski}: first make each valuation regular on some model
(local uniformization), then patch finitely many such models into
one~\cite{Zar39,Zar40,Zar44}.
\begin{itemize}
\item Abhyankar carried this out for surfaces and threefolds~\cite{Abh56,Abh66}.
\item Knaf and Kuhlmann proved local uniformization for the Abhyankar
valuations of \S\ref{sec:valued}~\cite{KK05}, and for every valuation after a finite extension of the
function field~\cite{KK09}.
\item Temkin proved it after a purely inseparable extension~\cite{Tem13}.
\item Novacoski and Spivakovsky reduced it to valuations of rank
one~\cite{NS14}.
\item Teissier proposed an approach through overweight deformations of affine
toric varieties~\cite{Tei14}.
\end{itemize}
\end{enumerate}
The new proof takes route (c), in all dimensions~\cite[\S1.3]{P1a}. Its patching
takes place on a compact space of real seminorms, so it only ever needs
valuations of rank at most one.

\section{The strategy in one pass}\label{sec:onepass}

Figure~\ref{fig:map} shows how the pieces depend on one another. The steps below
run from the theorem down to its deepest inputs.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  box/.style={draw, rounded corners=2pt, align=center, font=\small, text width=#1, inner sep=4pt},
  box/.default=4.2cm,
  arr/.style={-{Stealth[length=2.2mm]}, thick}]
\node[box=12.6cm, fill=gray!12] (main) at (0,0) {\textbf{Theorem~\ref{thm:main}}: reduced quasi-excellent schemes\\ descent from completions, components, Noetherian induction (\S\ref{sec:descent})};
\node[box=4.3cm] (zero) at (-5.0,-2.1) {Residue characteristic $0$:\\ Temkin's theorems};
\node[box=4.3cm] (eq) at (0,-2.1) {Equal characteristic $p$:\\ Newton's method (\S\ref{sec:equal})};
\node[box=4.3cm] (mix) at (5.0,-2.1) {Mixed characteristic:\\ Witt vectors (\S\ref{sec:mixed})};
\node[box=7.6cm] (lf) at (0,-4.1) {Finite type over an $F$-finite field: one blowup (\S\ref{sec:oneblowup})};
\node[box=7.6cm] (frames) at (0,-5.8) {Frames: patching on the normalized link,\\ triple induction, frames return (\S\S\ref{sec:frames}, \ref{sec:patching}, \ref{sec:return})};
\node[box=4.7cm] (lu) at (-2.95,-7.75) {Local uniformization (\S\S\ref{sec:lu}, \ref{sec:movingground})};
\node[box=4.7cm] (sc) at (2.95,-7.75) {Stable charts\\ (Theorem SC, \S\ref{sec:inputs})};
\node[box=4.7cm] (pf) at (-2.95,-9.75) {Approximate additive flows (Theorem PF) and the slice (\S\S\ref{sec:flows}, \ref{sec:pf}, \ref{sec:movingground})};
\node[font=\footnotesize\itshape, align=center, text width=4.7cm] (note) at (2.95,-9.75) {PF and SC: left to the code in the expositions, proved in the book, Parts I--VI};
\draw[arr] (zero.north) -- (zero.north |- main.south);
\draw[arr] (eq) -- (main);
\draw[arr] (mix.north) -- (mix.north |- main.south);
\draw[arr] (lf) -- (eq);
\draw[arr] (frames) -- (lf);
\draw[arr] (frames.east) -| (mix.south);
\draw[arr] (lu.north) -- (lu.north |- frames.south);
\draw[arr] (sc.north) -- (sc.north |- frames.south);
\draw[arr] (pf) -- (lu);
\end{tikzpicture}
\caption{The structure of the proof. An arrow points from a result to the
results proved with it.}\label{fig:map}
\end{figure}

\begin{enumerate}[label=\textbf{Step \arabic*.},leftmargin=*,itemsep=4pt]
\item \emph{From schemes to complete local rings} (\S\ref{sec:descent};
\cite{P2a}; \cite[Ch.~215]{Book}). The problem is solved by Noetherian
induction, one bad point at a time. At a point $x$ of $B\setminus G$,
quasi-excellence makes $\mathcal O_{X,x}\to\widehat{\mathcal O}_{X,x}$ a regular
homomorphism. Regularity and snc can therefore be tested after completion, and
ideals that contain a power of the relevant maximal ideal descend. The completion
is replaced by the normalizations of its irreducible components, keeping track of
which branch came from where (Example~\ref{ex:node}). In residue characteristic
zero, Temkin's theorems apply. Otherwise each component either has
characteristic~$p$ or has mixed characteristic.
\item \emph{Equal characteristic} (\S\ref{sec:equal}). A complete local ring of
characteristic $p$ with $F$-finite residue field is algebraized along a
principal ideal: one finds a scheme of finite type over an $F$-finite field with
the same completion. The tool is Newton's method in the directions dual to a
finite absolute $p$-basis~\cite[\S6]{P2a}.
\item \emph{Finite type over an $F$-finite field} (\S\S\ref{sec:frames}--\ref{sec:ffinite}). Here the
proof follows Zariski's programme with new tools. Real seminorms on the function
field are organized into a compact space, the normalized link of a boundary.
Local solutions near its points are patched by an induction on \emph{frames}:
varieties with a torus action, a boundary and a chain of formal flows. The
relative statement carried through the induction is property~(R) of a
frame~\cite{P1a,P2b}.
\item \emph{Local uniformization} (\S\S\ref{sec:charts}--\ref{sec:pf}). The local solutions come from
local uniformization of \emph{thick} valuations, proved by induction on the
transcendence degree~\cite{P1b,P2b}. The key step finds a \emph{slice}: a
subfield of transcendence degree one less, over which the given field is
analytically a one-variable extension. The slice comes from an \emph{approximate
additive flow} (Theorem~PF). A second input, the stable-chart theorem SC, makes
the local charts invariant under the flows of a frame.
\item \emph{Mixed characteristic} (\S\ref{sec:mixed}). Complete local rings of
mixed characteristic are compared with rings of characteristic~$p$ through Witt
vectors and untilts. Ideal norms and local charts are transferred across, and the
pieces are patched on the analogue of the normalized link~\cite{P2c}.
\end{enumerate}

Two features run through all of it. First, everything is done with absolute
$p$-bases and derivations over $\F_p$, since regularity over an imperfect field
is not smoothness (Example~\ref{ex:regular}). This is one place where
$F$-finiteness enters: it makes these $p$-bases finite. Second, the only
valuations that occur are real (of rank at most one). The compactness argument
takes place on a space of real seminorms in the sense of
Thuillier~\cite{Thu07}, not on the Zariski--Riemann space.

\section{Valued function fields and monomial charts}\label{sec:charts}

This section and the next follow the exposition on local
uniformization~\cite{P1b}. Throughout both, $k$ is a perfect field of
characteristic $p>0$. Section~\ref{sec:ffinite} explains what changes over an
$F$-finite ground field.

Local uniformization is a statement about one valuation at a time. Given a
valuation $v$ of the function field and finitely many functions, it asks for a
model on which the centre of $v$ is a regular point and the given functions are
monomials times units. The proof is an induction on transcendence degree, in
which a function field of positive corank is presented as a one-variable
extension of a smaller one (\S\ref{sec:lu}). This section supplies the
language: the invariants that measure how far a valuation is from being
determined by its values and residues, the monomial charts in which the answer
is written, and a small library of moves between charts.

\subsection{Valued function fields}\label{sec:valued}

A \emph{valued function field} is a pair $(K,v)$ where $K/k$ is a finitely
generated field extension and $v$ is a real valuation of $K$ trivial on $k$. We
write valuations multiplicatively: $v(ab)=v(a)v(b)$ and
$v(a+b)\le\max(v(a),v(b))$. Its value group is $\Gamma_v=v(K^\times)\subset
\R_{>0}$ and its residue field is $\kappa_v$. Put
\[
\rr(v)=\dim_\Q(\Gamma_v\otimes\Q),\qquad s(v)=\trdeg_k\kappa_v,\qquad
\cork(v)=\trdeg_kK-\rr(v)-s(v)\ \ge0 .
\]
The inequality $\cork(v)\ge0$ is Abhyankar's~\cite{AbhVal},
\cite[Thm.~3.4.3]{EP05}. If $\cork(v)=0$, then $\Gamma_v\cong\Z^{\rr(v)}$ and
$\kappa_v$ is finitely generated over $k$~\cite[Cor.~3.4.4]{EP05}; such
valuations are called \emph{Abhyankar valuations}.

\paragraph{One ambient field.} By Chevalley's extension theorem, $v$ extends to an
algebraic closure of $K$~\cite[Thm.~3.1.1]{EP05}. The exposition therefore fixes
once and for all an algebraically closed field $\Omega\supseteq k$, complete for
a real valuation $|\cdot|$ trivial on $k$, and works with \emph{function fields
in $\Omega$}: subfields $F\supseteq k$, finitely generated over $k$, on which
$|\cdot|$ is nontrivial. Every valued function field with nontrivial valuation
is isometric to one, and every notion below transfers along the
isometry~\cite[Lemma~2.8]{P1b}. A fixed $\Omega$ contains many function fields
that are not contained in one another. The induction of \S\ref{sec:lu} needs to
compare such fields, and this is the reason for the convention.

For $U\in\Omega$ and a subfield $F$ put $\operatorname{dist}(U,F)=\inf_{c\in
F}|U-c|$. For a real valuation the henselization of $F$ may be taken to be
\[
F^h=\{a\in\Omega:\ a\text{ separable algebraic over }F,\ \operatorname{dist}(a,F)=0\},
\]
the relative separable algebraic closure of $F$ in its
completion~\cite[\S\S4.1, 5.2]{EP05}. It is immediate over $F$, and
$\operatorname{dist}(U,F^h)=\operatorname{dist}(U,F)$ for all $U$. Two facts
about henselian fields are used constantly~\cite[Fact~2.3]{P1b}:
\begin{itemize}
\item \emph{Krasner's lemma.} If $E$ is henselian, $a$ is separable over $E$ and
$|a-b|<|a-a'|$ for all $E$-conjugates $a'\neq a$, then $a\in E(b)$.
\item \emph{Newton--Hensel in several variables.} Let $E$ be henselian, $G_1,\dots,G_m\in
E[X_1,\dots,X_m]$ with coefficients of absolute value at most $1$, and $J$ the
Jacobian determinant. If $X_0\in E^m$, $|X_0|\le1$ and
$\max_i|G_i(X_0)|<|J(X_0)|^2$, then the system has a unique zero $X$ with
$|X-X_0|<|J(X_0)|$, and $X\in E^m$.
\end{itemize}

\paragraph{Zero counts on discs.} Let $L$ be a complete valued field and $r>0$.
For a power series $F=\sum_iF_iX^i$ over $L$ put $\|F\|_r=\sup_i|F_i|r^i$. If
$F$ converges at $r$, the supremum is attained, and $d_r(F)$ denotes the largest
index attaining it. The basic facts are~\cite[Fact~2.4]{P1b}:
\[
\|FG\|_r=\|F\|_r\|G\|_r,\qquad d_r(FG)=d_r(F)+d_r(G),
\]
and if $L$ is algebraically closed and $P$ is a polynomial, $d_r(P)$ is the
number of zeros of $P$ in the closed disc $D(0,r)$, counted with multiplicity.
After rescaling to $r=1$ and dividing by a coefficient of maximal size, $d_1$
becomes the degree of the reduction modulo the maximal ideal, and reduction is
multiplicative; a linear factor $X-\tau$ has $d_r=1$ exactly when
$|\tau|\le r$. For a disc $D=D(c,r)$ and $F$ convergent on it, $d_D(F)$ is $d_r$
of the expansion of $F$ at $c$. It is the number of zeros of $F$ in $D$, the
degree of $F$ on $D$ in the sense of the Berkovich line~\cite{Ber90}.

\paragraph{The Berkovich picture.} Let $C$ be complete and algebraically closed.
The points of the Berkovich affine line over $C$ are multiplicative seminorms on
$C[Y]$ extending $|\cdot|$. They are of four types~\cite{Ber90}: evaluation at a
point of $C$ (type~1); the Gauss norm of a disc $D(c,r)$ with $r\in|C^\times|$
(type~2) or $r\notin|C^\times|$ (type~3); and limits of decreasing sequences of
discs whose intersection contains no point of $C$ (type~4). An element
$U\in\Omega$ defines the seminorm $P\mapsto|P(U)|$. Let $U$ be transcendental
over $l$. Over the closure of an algebraic closure of $l$, the seminorm is of
type~1 or of type~4 whenever adjoining $U$ to $l$ raises neither the rational
rank nor the residue transcendence degree. In that case
$\operatorname{dist}(U,l^{\mathrm{alg}})$ is not
attained~\cite[Lemma~2.1, Rem.~4.2]{P1b}. In Kaplansky's terms, $U$ is a limit
of a pseudo-convergent sequence in $l^{\mathrm{alg}}$ that has no limit
there~\cite{Kap42}. Valuations of positive corank are built from such points.

\subsection{Monomial charts}

\begin{definition}[Monomial charts; {\cite[Def.~2.6]{P1b}}]\label{def:chart}
Let $(K,v)$ be a valued function field. An \emph{affine model} is a finitely
generated $k$-algebra $B\subseteq K$ with fraction field $K$ and $v(b)\le1$ for
$b\in B$. A \emph{monomial chart} is a tuple
\[
C=(R;\ x_1,\dots,x_r;\ y_1,\dots,y_c;\ W_1,\dots,W_s),
\]
where $R$ is the local ring at the centre of $v$ on some affine model,
$x_i,y_j$ lie in the maximal ideal $\mathfrak m_R$ and $W_l\in R$, such that:
\begin{enumerate}[label=(C\arabic*)]
\item $\mathfrak m_R=(x_1,\dots,x_r,y_1,\dots,y_c)$;
\item $v(x_1),\dots,v(x_r)$ are multiplicatively independent and $r=\rr(v)$;
\item the residues $\overline W_1,\dots,\overline W_s$ are algebraically independent
over $k$, $s=s(v)$, and the residue field of $R$ is separable algebraic over
$k(\overline W)$;
\item $r+c+s=\trdeg_kK$.
\end{enumerate}
A \emph{monomial} of $C$ is an element $e\,x^a$ with $e\in R^\times$ and
$a\in\Z^r$; the \emph{full monomial} is $x_1\cdots x_r$. A monomial $\psi$ is
\emph{adapted} if $\psi\in R$ when $v(\psi)\le1$, and $\psi$ is a multiple of the
full monomial when $v(\psi)<1$. The chart has \emph{monomial denominators} over
a subring $A\subseteq R$ if every $f\in R$ has a monomial $b\in A$ with $fb\in A$.

$(K,v)$ has \emph{local monomialization} if for every affine model $A$ and every
finite $\Psi\subset K^\times$ there is a monomial chart with monomial denominators
over $A$ in which every $\psi\in\Psi$ is an adapted monomial.
\end{definition}

\begin{lemma}[{\cite[Lemma~2.7]{P1b}}]\label{lem:chartregular}
In a monomial chart, $R$ is a regular local ring of dimension $r+c$ with regular
system of parameters $(x,y)$. Its maximal ideal is $\{f\in R:v(f)<1\}$ and its
units are $\{f\in R:v(f)=1\}$. In particular $R$ is factorial, the $x_i$ are
pairwise non-associate primes, and if $f,g\in R$ and $fg$ is a monomial, then $f$
and $g$ are monomials.
\end{lemma}

The dimension count is the dimension formula $\dim
R=\trdeg_kK-\trdeg_k\kappa(R)$~\cite[Thm.~15.6]{Mat86}: the residue field of $R$
has transcendence degree $s$ by (C3), so $\dim R=r+c$, the number of generators
of $\mathfrak m_R$.

Three remarks explain the definition.
\begin{enumerate}[label=(\alph*)]
\item \emph{Monomial denominators are a blowup.} If $C$ has monomial
denominators over $A$, then there are $a_1,\dots,a_q,b\in A$ with $b$ a monomial
such that $R$ is the localization of $A[a_1/b,\dots,a_q/b]$ at the centre of
$v$~\cite[proof of Cor.~B]{P1b}. So $R$ is the local ring at the centre of $v$
on the chart $\{b\neq0\}$ of the blowup of $\operatorname{Spec}A$ in the ideal
$(b,a_1,\dots,a_q)$, whose first generator is a monomial in the chart's own
coordinates. This ties the chart to the model $A$ one started with, and it is
what the patching of \S\S\ref{sec:frames}--\ref{sec:patching} uses.
\item \emph{The inclusion $A\subseteq R$ is a real condition.} Let $K=k(s,t)$ with
the monomial valuation $v(s)=e^{-1}$, $v(t)=e^{-\sqrt2}$, the chart
$k[s,t]_{(s,t)}$ and $A=k[s,t,t^2/s]$. Every element of the chart is a quotient
with a unit denominator, but $t^2/s$, of value $e^{1-2\sqrt2}<1$, is not in the
chart~\cite[after Def.~2.6]{P1b}.
\item \emph{Separability in (C3).} Dropping the separability of the residue
field over $k(\overline W)$ gives the weaker notion of a \emph{valuation
chart}~\cite[Def.~2.10]{P1b}. The difference is real: for $K=k(x,w)$ with the
Gauss extension of the $x$-adic valuation, the ring $k[x,w]_{(x)}$ with $x_1=x$
and $W=w^p$ is a valuation chart, and its residue field $k(\bar w)$ is purely
inseparable over $k(\overline W)$.
\end{enumerate}

\begin{example}[Zariski's cusp]\label{ex:cusp}
Let $A=k[x,y]/(y^2-x^3)$ and $K=k(t)$ with $x=t^2$, $y=t^3$, and let $v$ be the
$t$-adic valuation. The chart $A[y/x]$ is $k[t]$, since $y/x=t$. Its local ring
$R=k[t]_{(t)}$ at the centre is regular with parameter $x_1=t$. The functions
$x=t^2$ and $y=t^3$ are monomials, and the denominator $b=x$ is a monomial: $R$ is
a monomial chart for $\Psi=\{x,y\}$ with monomial denominators over $A$. Here
$\rr=1$, $s=0$ and $\trdeg=1$, so the corank is $0$.
\end{example}

\begin{example}[A valuation of positive corank]\label{ex:arc}
Let $K=k(x,y)$ and $\varphi\in k[[t]]$ a power series transcendental over
$k(t)$. Put $v(g)=e^{-\ord_tg(t,\varphi(t))}$. This is a real valuation, since
$g(t,\varphi(t))\neq0$ for $g\neq0$. Its value group is $e^{\Z}$ and its residue
field is $k$, so $\rr=1$, $s=0$ and $\cork=2-1-0=1$. The extension $K/k(x)$ adds
neither rational rank nor residue transcendence degree: the second variable is
invisible to values and residues. Making a given finite set of functions
monomial requires blowing up along the arc $t\mapsto(t,\varphi(t))$ to a depth
that depends on the functions.
\end{example}

\subsection{The chart library}\label{sec:library}

Local monomialization is proved by moving between charts of different fields.
Four kinds of moves are used~\cite[\S2.4]{P1b}.

\paragraph{Toric moves.} Let $\lambda\colon\Z^m\to\R_{>0}$ be a homomorphism
with kernel $N$ and image of rank $r'$, and $S\subset\Z^m$ a finite set with
$\lambda(a)<1$ for $a\in S$. Then $\Z^m$ has a basis $b_1,\dots,b_m$ such that
$b_{r'+1},\dots,b_m$ is a basis of $N$, $\lambda(b_j)<1$ for $j\le r'$, and every
$a\in S$ has positive coordinates on $b_1,\dots,b_{r'}$~\cite[Prop.~2.12(a)]{P1b}.
The proof chooses a rational simplicial cone around the linear form
$-\log\lambda$ and subdivides it regularly~\cite[Ch.~I, Thm.~11]{KKMS}. In
charts this gives \emph{toric refinements}~\cite[Prop.~2.12(b)]{P1b}: new
monomial coordinates $x'_j=x^{b_j}$ in which finitely many prescribed monomials,
and their quotients, become adapted; and \emph{toric adjunctions}: for an
element $U$ with $|U|<1$ that adds neither rank nor residue transcendence, a
chart of $K(U)$ whose monomial coordinates are Laurent monomials in $(U,x)$,
together with a unit monomial $\zeta=(U,x)^\nu$~\cite[Prop.~2.12(c)]{P1b}.

\begin{example}[Perron's algorithm]\label{ex:perron}
Let $K=k(x,y)$ with the monomial valuation $v(x)=e^{-1}$, $v(y)=e^{-\alpha}$,
where $\alpha>1$ is irrational: $v\big(\sum c_{ij}x^iy^j\big)=\max\{e^{-(i+j\alpha)}:
c_{ij}\neq0\}$. Then $\rr=2$ and $s=0$. The monomial $y/x$ has value
$e^{1-\alpha}<1$, so in the chart $k[x,y/x]$, with coordinates $x'=x$ and
$y'=y/x$, both coordinates still have value $<1$, and now $v(y')=e^{-(\alpha-1)}$.
Repeating this step, always dividing the coordinate of smaller value by the
other, runs the Euclidean algorithm on the pair $(1,\alpha)$, that is, the
continued fraction expansion of $\alpha$. Since $\alpha$ is irrational the
algorithm never stops. After finitely many steps any given Laurent monomial of
value $<1$ becomes a monomial with positive exponents in the current
coordinates. This is Zariski's form of Perron's algorithm~\cite{Zar40}.
\end{example}

\paragraph{\'Etale moves.} The coordinates $z=(x,y,W)$ of a monomial chart form a
separating transcendence basis of $K/k$, and $R$ is the local ring at the centre
of $k[z,\theta]$ for one element $\theta\in R$ whose monic minimal polynomial $G$
over $k[z]$ has $|G'(\theta)|=1$~\cite[Prop.~2.13(a)]{P1b}. This \emph{standard
\'etale presentation} uses the separability in (C3), via the local structure of
\'etale algebras~\cite[18.4.6]{EGA4}. An element $\theta$ is a \emph{Hensel
root} over a ring $A$ if $G(\theta)=0$ for a monic $G\in A[X]$ with
$|G'(\theta)|=1$, and $|\theta-\theta_0|<1$ for some $\theta_0\in A$. Charts
ascend along Hensel roots, keeping their coordinates, and descend along them: in
the descent, Newton's iterates $\theta_{n+1}=\theta_n-G(\theta_n)/G'(\theta_n)$
lie in the smaller field and converge quadratically, so coordinates and
denominators can be approximated there~\cite[Prop.~2.13(b), (c)]{P1b}. A variant
descends along a rescaled root, controlled by the \emph{Hasse ratios}
$(\tau-c)^{i-1}f^{[i]}(c)/f'(c)$, where $f^{[i]}$ is the $i$-th Hasse derivative;
this is the form used in the one-variable step~\cite[Prop.~2.13(d)]{P1b}.

\paragraph{Gauss moves.} If $a\in\Omega^\times$ satisfies
$\big|\sum_iG_ia^i\big|=\max_i|G_i||a|^i$ for all $G_i\in K$, that is, if $a$
is a Gauss point over $K$, then local monomialization passes from $K$ to
$K(a)$~\cite[Prop.~2.14(c)]{P1b}. Either no power of $|a|$ lies in $|K^\times|$,
and the rational rank goes up by one, or the residue of a suitable unit monomial
in $a$ and $x$ is a new transcendental residue.

\paragraph{Log-dual derivations.} For a standard \'etale presentation put
$\nu_j=x_j$ if $z_j=x_j$ is a monomial coordinate and $\nu_j=1$ otherwise. There
are unique $k$-derivations $d_j$ of $K$ with $d_j(z_i)=\delta_{ij}\nu_i$; they
preserve $R$, and every $k$-derivation is
$\sum_jD(z_j)\nu_j^{-1}d_j$~\cite[Prop.~2.14(a)]{P1b}. They are used in
\S\ref{sec:exchange} to detect $p$-th powers.

\begin{proposition}[Henselization invariance; {\cite[Prop.~2.15]{P1b}}]\label{prop:henselinv}
Let $K,K'\subseteq\Omega$ be finitely generated over $k$ with $K^h=K'^h$. If $K$
has local monomialization, so has $K'$.
\end{proposition}

Every finite subset of a henselization lies in $F(\theta)$ for a Hensel root
$\theta$ over a finitely generated subalgebra of $F$~\cite[18.6.6]{EGA4},
\cite[Fact~2.3(vi)]{P1b}. So $K\subseteq K'(\theta_2)$ and $K'(\theta_2)\subseteq
K(\theta_3)$ for suitable Hensel roots, and the proposition follows by one
ascent and two descents. This is why the proof may replace a field by any other
with the same henselization: local monomialization does not see the difference.

\section{Local uniformization over a perfect field}\label{sec:lu}

\begin{theorem}[Local uniformization; {\cite[Thm.~A, Cor.~B, Thm.~9.1]{P1b}}]\label{thm:lu}
Let $k$ be a perfect field of characteristic $p$ and $(K,v)$ a valued function
field over $k$. Then $(K,v)$ has local monomialization. In particular, for every
affine model $A$ and every finite $\Psi\subset K^\times$ there are
$a_1,\dots,a_q,b\in A$, with $b$ a monomial, such that the local ring $R$ of
$A[a_1/b,\dots,a_q/b]$ at the centre of $v$ is regular, with a regular system of
parameters $(x,y)$ of which $r=\rr(v)$ elements have independent values, and
every $\psi\in\Psi$ is a unit of $R$ times a Laurent monomial in $x$.
\end{theorem}

The exposition~\cite{P1b} proves Theorem~\ref{thm:lu} from Theorem~PF, the
existence of approximate additive flows (\S\ref{sec:pf}), which it states and
does not prove. The book proves Theorem~PF~\cite[Thm.~169.1,
Cor.~169.2]{Book}; its own account of local uniformization, over $F$-finite
fields, is in Chapters~183--185 (\S\ref{sec:movingground}). Theorem PF is used
in exactly one place, the construction of
terminal pairs when all derivations are bounded (Theorem~\ref{thm:terminal}).

For valuations of rank one this is local uniformization in Zariski's sense, in
the original function field and in every dimension. Earlier results in
characteristic $p$ obtained it for Abhyankar valuations~\cite{KK05}, after a
finite extension of the function field~\cite{KK09}, after a purely inseparable
extension~\cite{Tem13}, or in dimension at most three~\cite{CP08,CP09,Cut09}.
The reduction from arbitrary rank to rank one is due to Novacoski and
Spivakovsky~\cite{NS14}.

\subsection{The induction}\label{sec:induction}

\begin{definition}[Terminal pairs; {\cite[Def.~3.1]{P1b}}]\label{def:terminal}
Let $K$ be a function field in $\Omega$. A \emph{terminal pair} for $K$ is a pair
$(l,T)$, with $l\subseteq\Omega$ finitely generated over $k$ and $T\in\Omega$,
such that
\[
\trdeg_kl+1=\trdeg_kK,\qquad (l(T))^h=K^h,\qquad \rr(l)=\rr(K),\qquad s(l)=s(K).
\]
\end{definition}

So $K$ is, up to henselization, a one-variable extension of a smaller field,
and the extra variable adds neither rational rank nor residue transcendence.
This forces positive corank, since $\rr(K)+s(K)=\rr(l)+s(l)\le\trdeg l<\trdeg
K$. Neither $l\subseteq K$ nor $T\in K$ is required. In
Example~\ref{ex:arc}, $(k(x),y)$ is a terminal pair.

The proof rests on three statements~\cite[\S3.1]{P1b}.
\begin{enumerate}[label=(\arabic*)]
\item \emph{One-variable step}~\cite[Thm.~3.2]{P1b}. If $K$ has a terminal pair
$(l,T)$ and every function field in $\Omega$ of transcendence degree $\trdeg l$
has local monomialization, then $K$ has local monomialization.
\item \emph{Terminal pairs}~\cite[Thm.~3.3]{P1b}. Assuming Theorem~PF, every
function field in $\Omega$ of positive corank has a terminal pair.
\item \emph{Abhyankar case}~\cite[Prop.~3.4]{P1b}. Every function field in
$\Omega$ of corank zero has local monomialization.
\end{enumerate}
Theorem~\ref{thm:lu} follows by induction on $n=\trdeg_kK\ge1$: corank zero is
(3); otherwise (2) gives a terminal pair with $\trdeg l=n-1$, and (1) applies by
induction~\cite[Thm.~3.5]{P1b}. A trivial valuation is handled directly: $K$ has
a separating transcendence basis $W$ over the perfect field $k$, and
$(K;\emptyset;\emptyset;W)$ is a chart~\cite[Lemma~2.9]{P1b}.

\begin{remark}[Why all function fields of $\Omega$]\label{rem:allsubfields}
The hypothesis of (1) is used for fields that do not lie in $K$: finite
extensions $l(a)$ of $l$, and the \emph{exchanged fields} of the wild step
(\S\S\ref{sec:outside}--\ref{sec:exchange}), which in general neither contain $l$
nor lie in $K$ and depend on the chart chosen~\cite[Rem.~3.6,
Exs.~5.25--5.26]{P1b}. The induction is therefore formulated for all function
fields of one fixed $\Omega$.
\end{remark}

\subsection{The Abhyankar case}

A valued field $(F,v)$ is \emph{defectless} if every finite extension $L/F$
satisfies $[L:F]=\sum_ie_if_i$, the sum running over the extensions of $v$ to $L$.
The one external theorem used is Kuhlmann's generalized stability theorem.

\begin{theorem}[Kuhlmann~{\cite[Thm.~1.1]{Kuh10}}]\label{thm:kuhlmann}
Let $(F_0,v)$ be defectless and $(F,v)$ a finitely generated valued field
extension without transcendence defect, that is,
\[
\trdeg(F/F_0)=\dim_\Q\big(v(F^\times)/v(F_0^\times)\otimes\Q\big)+\trdeg(\kappa_F/\kappa_{F_0}).
\]
Then $(F,v)$ is defectless.
\end{theorem}

Applied to $\kappa_0(x_1,\dots,x_r)$ over a trivially valued field $\kappa_0$,
with $|x_1|,\dots,|x_r|$ independent, it shows that
$\kappa_0(x_1,\dots,x_r)^h$ has no proper immediate algebraic
extension~\cite[Cor.~3.8]{P1b}. Now let $\cork(K)=0$. Choose $x_1,\dots,x_r\in K$
whose values form a basis of $|K^\times|\cong\Z^r$, and units $W_1,\dots,W_s$
whose residues form a separating transcendence basis of $\kappa_K/k$. Lift a
primitive element of the separable extension $\kappa_K/k(\overline W)$ by Hensel's
lemma to $\theta\in K^h$, and put $\kappa_0=k(W,\theta)$; the valuation is
trivial on $\kappa_0$, which maps isomorphically to $\kappa_K$. Every $a\in K^h$
has a leading term $c\,x^\alpha$ with $c\in\kappa_0$ and $|a-cx^\alpha|<|a|$. So
$K^h$ is immediate and algebraic over $K_0=\kappa_0(x)$, and therefore
$K^h=K_0^h$. The field $K_0$ has local monomialization by repeated Gauss moves,
and $K$ by henselization invariance~\cite[proof of Prop.~3.4]{P1b}. Knaf and
Kuhlmann had proved local uniformization of Abhyankar valuations~\cite{KK05}; the
exposition does not use it, because it needs charts with monomial denominators
over a prescribed model~\cite[Rem.~3.9]{P1b}.

\subsection{States, discs and the potential}\label{sec:onevar}

The one-variable step concerns a function field $l$ in $\Omega$ and one more
element.

\begin{definition}[States and potential; {\cite[Def.~4.1]{P1b}}]\label{def:state}
A \emph{state} is a pair $(l,U)$ with $l$ a function field in $\Omega$ and
$U\in\Omega$ transcendental over $l$, such that $l(U)$ has the same rational rank
and residue transcendence degree as $l$, and either $|U|<1$, or $|U|=1$ and
$|U-c|\ge1$ for all $c\in l$. Put $\delta=\operatorname{dist}(U,l)$ and
\[
B_l(U)=\{z\in\Omega:\ |U-z|<|U-c|\ \text{for all }c\in l\},
\]
the largest disc around $U$ that contains no point of $l$. For a nonzero
$\psi\in l[Y]$, the \emph{potential} $\operatorname{pot}(l,U,\psi)$ is the number
of zeros of $\psi$ in $B_l(U)$, counted with multiplicity. Let
$\operatorname{rds}(l,\psi)=\sum_\tau[l^h(\tau):l^h]$, summed over the zeros
$\tau$ of $\psi$ with multiplicity. The \emph{measure} is
\[
\mu(l,U,\psi)=\big(2\operatorname{pot}(l,U,\psi)+[\,|U|=1\,],\ \operatorname{rds}(l,\psi)\big)\in\N\times\N,
\]
ordered lexicographically; $[\,|U|=1\,]$ is $1$ if $|U|=1$ and $0$ otherwise.
\end{definition}

The disc $B_l(U)$ is the open disc of radius $\delta$ if $\delta$ is attained by
some $c\in l$, and the closed disc of radius $\delta$ otherwise. It does not
change if $l$ is replaced by $l^h$. In the Berkovich picture, $U$ defines a point
of type~4 or type~1, and the potential is the degree of $\psi$ on the largest
disc around that point containing no point of $l$~\cite[Rem.~4.2]{P1b}. It is not
a multiplicity at the point. It counts how much of the behaviour of $\psi$ near
$U$ is invisible from $l$. When the potential is zero, $|\psi(U)|$ is determined
by approximations of $U$ from $l$, and $\psi(U)$ can be made monomial by toric
moves alone~\cite[Lemma~4.10]{P1b}. This is Zariski's treatment of a
one-variable extension by Perron's algorithm~\cite{Zar40}.

A \emph{good chart} for $(l,U,\psi)$ and data $(A,\Psi)$ is a monomial chart of
$l(U)$ with monomial denominators over $A[U]$, in which $\Psi$ is adapted,
$\psi(U)$ is a monomial, and $U$ is a monomial when $|U|<1$. The precise
inductive statement~\cite[Thm.~4.4]{P1b} asks for good charts that are moreover
small for a given small integral polynomial $h$ (that is, $h(U)$ is a multiple of
the full monomial). The proof is an induction on $\mu$ over all states with
$\trdeg l$ fixed, assuming local monomialization for all function fields of that
transcendence degree. Given $(l,U,\psi)$ of positive measure, one picks a zero
$\tau$ of $\psi$ in $B_l(U)$, approximates $U$ from an algebraic extension of
$l$, and moves to a state of smaller measure. What \emph{approximates} means is
the heart of the matter.

\subsection{Frobenius replaces the barycentre}

In characteristic zero, a disc without points of $E$ that is stable under the
Galois group of $E$ has a barycentre in $E$: the average of a Galois orbit. In
characteristic $p$ the average of an orbit of degree divisible by $p$ does not
exist. Frobenius takes its place.

\begin{lemma}[Frobenius barycentre; {\cite[Lemma~4.5]{P1b}}]\label{lem:barycentre}
Let $E$ be a subfield, $U\in\Omega$, $\rho=\operatorname{dist}(U,E)$, and $\tau$
algebraic over $E$ of degree $m=p^jm'$ with $p\nmid m'$, all of whose
$E$-conjugates lie in the open disc $D^-(U,\rho)$. Then $j>0$, and some $b\in E$
satisfies $|U^{p^j}-b|<\rho^{p^j}$.
\end{lemma}

\begin{proof}[Sketch]
Let $\tau_1,\dots,\tau_m$ be the conjugates and $\rho'=\max_i|U-\tau_i|<\rho$;
put $q=p^j$. Choose $c\in E$ with $R=|U-c|$ so close to $\rho$ that
$\rho'R^{q-1}<\rho^q$, and put $y=U-c$, $t_i=\tau_i-c$. The elementary symmetric
function $e_q(t)$ is a coefficient of the minimal polynomial of $\tau-c$, so it
lies in $E$. It differs from $\binom mq y^q$ by a sum of terms
$\prod_{i\in I}t_i-y^q$ with $|I|=q$, each of size at most $\rho'R^{q-1}$. By
Lucas' theorem $\binom mq\equiv m'\not\equiv0\pmod p$, so $\binom mq$ is a unit
and $b'=e_q(t)/\binom mq\in E$ satisfies $|y^q-b'|<\rho^q$. Then
$b=b'+c^q$ works, because Frobenius is additive. If $j=0$ this would give an
element of $E$ closer to $U$ than $\rho$.
\end{proof}

The exposition stresses that this is the only way defect enters the one-variable
step~\cite[after Lemma~4.5]{P1b}. A pair $(a,j)$ with $a\in E$ and $q=p^j$ is a
\emph{minimal power approximation} of $U$ at radius $\rho$ if $|U^q-a|<\rho^q$
while no smaller power $U^{p^i}$ is that close to $E$~\cite[Def.~4.6]{P1b}. Then
every zero of a polynomial over $E$ of degree $<q$ is at distance $\ge\rho$
from $U$, and if $j\ge1$, then $a$ is at distance $\ge\rho^q$ from all $p$-th
powers of $E$~\cite[Lemma~4.7]{P1b}.

\begin{example}\label{ex:barycentre}
Let $l=k(x)$ inside $\Omega=$ an algebraic closure of the Hahn series field
$k((x^\Q))$, and let $U=x^{1/p}+s$ with $|s|<|x|^{1/p}$ and $s$ transcendental
over $k(x)$. The polynomial $\psi=Y^p-x$ has the single zero $x^{1/p}$, of
multiplicity $p$, inside $B_l(U)$. No element of $l$ is closer to $U$ than
$|x|^{1/p}$, but $U^p=x+s^p$ is within $|s|^p$ of $x\in l$. The barycentre of the
orbit is missing; its $p$-th power is not.
\end{example}

\subsection{Krasner approximation and the tame step}

\begin{lemma}[Krasner approximation; {\cite[Lemma~4.9]{P1b}}]\label{lem:krasner}
Let $(l,U)$ be a state, $\delta=\operatorname{dist}(U,l)$, and $\tau$ algebraic
over $l$ with $|U-\tau|<\delta$. There are $j\ge0$, $q=p^j$ and $a$ separable
algebraic over $l$, with the same minimal polynomial $f$ over $l$ and over $l^h$,
such that $a$ is an isolated simple root of $f$ at radius $\delta^q$, $(a,j)$ is a
minimal power approximation of $U$ over $l(a)$ at radius $\delta$, and $a\in
l^h(\tau')$ for every $\tau'$ algebraic over $l$ with $|U-\tau'|<\delta$.
\end{lemma}

The proof takes the subgroup $H$ of the Galois group that stabilizes the small
disc around $\tau$ (a subgroup because the base is henselian, so Galois elements
are isometries) and its fixed field $E'$. Either the disc contains a point of
$E'$, and then $j=0$ and adjoining $a$ shrinks the disc; or the orbit has no
barycentre, and $Y\mapsto Y^{p^j}$ maps the disc into one that contains a point
of $l(a)$~\cite[after Lemma~4.9]{P1b}.

\emph{The tame step} is $j=0$. Then $|U-a|<\delta$, and $(l(a),U-a)$ is a state.
Adjoining $a$ does not raise the potential, and if the potential does not drop,
then $\operatorname{rds}$ drops strictly, because $a$ lies in $l^h(\tau)$ for
every zero $\tau$ in the disc but not in $l^h$~\cite[Lemma~4.8]{P1b}. So $\mu$
drops. To return from $l(a)$ to $l$, note that $a$ is the Hensel root of $f$ near
$U^q$: the fields $l(a)(U)$ and $l(U)$ have the same henselization at the centre,
and charts descend along the rescaled root with control of the Hasse
ratios~\cite[Lemma~4.13]{P1b}.

\emph{The wild step} is $j>0$. Two cases are distinguished: some translate
$U-c$, $c\in l$, has a value outside $|l^\times|$, or none does. They are treated
in the next two subsections. In both, the new state $(l'',U'')$ produced has
$p\cdot\operatorname{pot}(l'',U'',\psi'')\le\operatorname{pot}(l,U,\psi)$, so the
potential drops by a factor of at least $p$. The bookkeeping that makes $\mu$
drop is~\cite[proof of Thm.~4.4]{P1b}: outside the group $|U|<1$, so the first
entry is $n=2\pi$ with $\pi=\operatorname{pot}\ge1$, and the new first entry
satisfies
\[
n''\le2d''+1\le pd''+1\le\pi+1\le2\pi=n,
\]
with equality only if $\pi=1$ and $d''=0$, in which case $n''\le1<2$. Inside the
group the new states have $|U''|<1$, and $n''=2d''\le pd''\le\pi<n$ unless
$\pi=0$; then $n=1$ and $n''=0$. The flag $[\,|U|=1\,]$ is needed because a state
with $|U|=1$ and potential $0$ is not finished: the residue of $U$ may be
inseparable over the residue field of $l$~\cite[Rem.~4.16]{P1b}.

\subsection{The wild step when the value leaves the group}\label{sec:outside}

Suppose $|U-c_0|\notin|l^\times|$ for some $c_0\in l$. Then $\delta$ is
attained, $|U|<1$, and after translating, $u=U-c$ has $|u|=\delta$ and
$U^q-a=u^q-a_0$ with $|a_0|=|u|^q$~\cite[Lemma~5.4]{P1b}. The kernel of
$(\alpha,n)\mapsto|x^\alpha u^n|$ on $\Z^{r+1}$ is generated by one vector
$(-\nu,e)$, and $e=p^i$ with $1\le i\le j$~\cite[Lemma~5.5]{P1b}. So $|u|$ is a
$p^i$-th root of a value of $l$: here \emph{outside the group} meets
\emph{wild}. The element $\zeta=u^e/x^\nu$ is a unit monomial, and a toric move
makes $\zeta$ the new variable.

\paragraph{The residue curve.} The boundary point of $B_l(U)$ is a point of type
2. On its residue curve, with coordinate $t$ the residue of $(Y-c)/\varpi$ for
$|\varpi|=\delta$, the unit monomial $\zeta$ reduces to $\lambda t^e$: a purely
inseparable map of degree $e=p^i$. The reduction of $\psi$ at this point is
pulled back along it. Concretely, there is a polynomial $\psi'$ in $\zeta$, with
coefficients in a residue section of the chart, such that $\psi(U)$ is a
monomial times $\psi'(\zeta)$ up to a negligible error, and
\[
e\cdot\#\{\text{zeros of }\psi'\text{ in }D^-(\zeta,1)\}\ \le\ \#\{\text{zeros of }\psi\text{ in }B_l(U)\}
\]
\cite[Prop.~5.7]{P1b}. The proof reduces both sides and uses
$X^e-1=(X-1)^e$, which holds because $e$ is a power of $p$. The residue section
comes from Hensel lifting the \'etale generator of the chart to $x=0$: it is
$S_0\cong R/(x)$, embedded in $R^h$, and elements of $R$ expand along
$x_1\cdots x_r=0$ with coefficients in it, as for a Cohen coefficient
ring~\cite[Lemma~5.6]{P1b}.

\paragraph{The exchanged field.} The new base is the field
$l'=k(\theta_1,x'_1,\dots,x'_r,y,W)$, where $x'$ are the new toric coordinates
and $\theta_1$ is the specialization of the \'etale generator to $x=0$. Then
$(l',\zeta)$ has the same rank invariants and $l(U)^h=l'(\zeta)^h$~\cite[Def.~5.8,
Lemma~5.9]{P1b}. The toric modification is a chart of the weighted blowup of the
$(x,u)$-plane, and $\zeta$ is the coordinate on its exceptional divisor. Base and
variable are redistributed: $\zeta$ becomes the variable, and the base is
generated by the remaining coordinates together with $\theta_1$. Because
$\theta_1$ specializes $\theta$, which depends on $x$, the field $l'$ need not lie
in $l(U)$.

\begin{example}[{\cite[Ex.~5.24]{P1b}}]\label{ex:outside}
Let $\Omega$ be an algebraic closure of $k((x^\Q))$ with $|x|=\epsilon<1$, put
$s=\sum_{m\ge1}x^{m!}$, $l=k(x)$, $U=x^{1/p}+s$ and $\psi=Y^p-x$. Then
$\delta=|U|=\epsilon^{1/p}\notin|l^\times|$, attained at $0$. The zero $x^{1/p}$
has multiplicity $p$ and $|U-x^{1/p}|=\epsilon<\delta$, so the potential is $p$
and $\mu=(2p,p^2)$. The Krasner step gives $j=1$ and $a=x$. Here $e=p$,
$\zeta=U^p/x$, the new monomial coordinate is $x'=U$, and $\psi'=1-Z$. The
exchanged field is $l'=k(U)$: the roles of $x$ and $U$ are exchanged.
Recentred at $1$, the new variable is $U'=\zeta-1=s^p/x$; since $x=U^p-s^p$, one
has $|U'-U^{p^2-p}|<|U'|$, so the new potential is $0$.
\end{example}

\subsection{The wild step when the value stays in the group: the exchange}\label{sec:exchange}

Now suppose every $|U-c|$, $c\in l$, is a value of $l$. After an affine change
of variable one reaches a normalized situation~\cite[Lemma~5.12,
Prop.~5.13]{P1b}: $|T|=1$, $a\in l$ with $|a|\le1$, $q=p^j$ with $j\ge1$,
\[
\sigma=|T^q-a|<\omega^2,\qquad |a-g^p|\ge\omega\ \text{for all }g\in l,
\]
and at most $d$ zeros $\tau$ of $\psi$ satisfy $|T-\tau|^q\le\sigma$.

\paragraph{Zeros come in packets of $q$.} Write $\psi=\sum_kP_kG^k$ with
$G=X^q-a$ and $\deg P_k<q$. Since Frobenius is additive,
$P_k^q=P_k^{(q)}(X^q)$, where $P^{(q)}$ raises the coefficients to the $q$-th
power, and expanding at $a$ gives $\psi^q=\Phi(G)$ for a polynomial
$\Phi$~\cite[(1)]{P1b}. The integer $m$ that governs the count is the degree of
$\psi$ for MacLane's augmented valuation $[\,\cdot\,;G\mapsto\sigma]$~\cite{Mac36}.
On the $T$-line, $G$ maps the disc $D(T,\sigma^{1/q})$ onto $D(0,\sigma)$ with
degree $q$, purely inseparably, and $\psi$ has exactly $qm$ zeros in that disc:
they come in packets of $q$~\cite[Prop.~5.15, Cor.~5.16]{P1b}.

\paragraph{Derivations detect $p$-th powers.} Let $S$ be a chart of $l$ with
log-dual derivations $d_j$. Then
\[
\operatorname{dist}(a,l^p)\ \le\ \max_j|d_j(a)|\qquad(a\in R_S)
\]
\cite[Prop.~5.2]{P1b}. This is a quantitative form of $da\neq0$ in
$\Omega^1_{l/k}$. The bound is one-sided, and perfectness of $k$ is needed: for
$k=\F_p(\lambda)$, trivially valued, every $k$-derivation of $k(x)$ kills
$\lambda$, yet $\operatorname{dist}(\lambda,k(x)^p)=1$~\cite[Rem.~5.3]{P1b}. Since
$a$ is far from $p$-th powers, some index $i$ has $|d_i(a)|\ge\omega$, hence
$\sigma<|d_i(a)|^2$.

\paragraph{The exchange point.} Let $F=k(z(T))$ be the field generated by the
chart coordinates with $z_i$ replaced by $T$. Write $a=P(z,\theta)/Q_0(z,\theta)$
and consider the square system in two unknowns $(X_0,X_1)$:
\[
G_S(z_{\neq i},X_0;X_1)=0,\qquad P(z_{\neq i},X_0;X_1)-T^qQ_0(z_{\neq i},X_0;X_1)=0 .
\]
At $(z_i,\theta)$ its values are $0$ and $Q_0(a-T^q)$, of size $\sigma$, and its
Jacobian $J$ satisfies $|\nu_iJ|=|d_i(a)|$. Since $\sigma<|d_i(a)|^2$, Newton--Hensel
gives a unique nearby zero $(w_0,\theta_0)$, separable algebraic over
$F$~\cite[Prop.~5.17]{P1b}. The exchanged field is $l'=F(w_0,\theta_0)$ and the new
variable is $U'=(z_i-w_0)/\varpi$, with $\varpi=w_0$ if $z_i$ is a monomial
coordinate and $\varpi=1$ otherwise~\cite[Def.~5.19]{P1b}. A primitive element
$c'$ of $F(w_0,\theta_0)/F$ that is isolated at the right radius is supplied by a
separating polynomial; over a finite field $k$ its existence uses B.~H.~Neumann's
lemma that a group is not a finite union of cosets of subgroups of infinite
index~\cite[Lemma~5.18]{P1b}, \cite{Neu54}.

\paragraph{What the exchange is.} Let $X$ be the chart, \'etale over affine
space, and $Y=X\times\A^1_T$. The hypersurface $H=\{T^q=a\}\subset Y$ satisfies
$d(T^q-a)=-da$. It is never transverse to the $T$-lines, which it meets with
multiplicity $q$. It is transverse to the $z_i$-lines wherever $\partial a/\partial
z_i\neq0$, and the inequality above is a quantitative form of this. The point
$(z_{\neq i},w_0,\theta_0,T)$ is the point of $H$ on the $z_i$-line through our
point; its residue field is $l'$, and $U'$ is the coordinate along that line
measured from it. So $l(T)$ is presented twice as a one-variable extension: over
$l$ by $T$, where $G$ has degree $q$, and over $l'$ by $U'$, where $G$ has degree
$1$~\cite[\S5.3]{P1b}.

\paragraph{The count.} A Taylor map along the $z_i$-line expands every function of
the chart in powers of $U'$~\cite[Lemma~5.20]{P1b}. The resulting polynomial
$\psi'$ over $l'$ has exactly $m$ zeros in $D(0,|U'|)$, and
\[
p\cdot\operatorname{pot}(l',U',\psi')\ \le\ q\,m\ \le\ d
\]
\cite[Prop.~5.21]{P1b}. Along the $T$-line $\psi$ has $qm$ zeros near $T$; along
the $z_i$-line through the same point it has $m$ zeros near the exchange point.
Of the factor $q$ only $p$ is used. Finally $l(T)^h=l'(U')^h$, and charts go up and
down between the two presentations~\cite[Lemmas~5.22--5.23]{P1b}.

\begin{example}[The exchange in its simplest form]\label{ex:exchange}
Take $l=k(z)$ and $a=z$. The hypersurface $T^p=z$ in the $(z,T)$-plane has
$\partial_T(T^p-z)=0$ and $\partial_z(T^p-z)=-1$. It is the graph of $z=T^p$ over
the $T$-line, so $T$ can replace $z$ as a coordinate. This is the phenomenon of
Example~\ref{ex:regular}: an inseparable equation is regular because one
differentiates in the right direction.
\end{example}

\begin{example}[The exchanged field can leave $K$; {\cite[Ex.~5.25]{P1b}}]\label{ex:leaves}
Let $p$ be odd, $z$ transcendental over $k$, and $\Omega$ an algebraic closure of
the Hahn series field $k(z)((x^\Q))$, so that $|z|=1$ and the residue of $z$ is
transcendental over $k$. With $s$ as in Example~\ref{ex:outside}, put
$l=k(x,z)$, $U=z^{2/p}+s$,
$K=l(U)$ and $\psi=Y^p-z^2$. The residue of $U$ is not in $k(\bar z)$, so every
$|U-c|$ is $1$ or $|c|$: the value stays in the group, and $\delta=|U|=1$. The
zero $z^{2/p}$ has multiplicity $p$ and $|U-z^{2/p}|=\epsilon$, so the potential
is $p$. Here $a=z^2$, $\sigma=\epsilon^p$, $\omega=1$, and in the chart
$k[x,z]_{(x)}$ one has $d_z(z^2)=2z$, so the exchange happens along the
$z$-line. The exchange point is the root $w_0$ of $X^2=U^p$ near $z$, with
$|z-w_0|=\epsilon^p$; the exchanged field is $l'=k(x,U,w_0)$ and $U'=z-w_0$. The
Taylor map gives $\psi'(Y)=-Y(Y+2w_0)$, with $m=1$, and the new potential is $0$.
The field $F=k(x,U)$ is algebraically closed in $K=F(z)$, and $w_0\notin F$ since
its residue $\bar z$ is not in the residue field of $F$. So $l'\not\subseteq K$.
\end{example}

The exchanged field also depends on the chart: for $l=k(x,\theta)$ with
$\theta^2=W+x$, the chart with \'etale generator $\theta$ produces an exchanged
field not contained in $K$, while the chart with coordinate $\theta$ produces
one inside $K$~\cite[Ex.~5.26]{P1b}. This is Remark~\ref{rem:allsubfields} in
action.

\subsection{Derivations: the dichotomy}\label{sec:dichotomy}

Terminal pairs remain to be found.

\begin{definition}[Bounded derivations; {\cite[Def.~6.1]{P1b}}]\label{def:bounded}
A valued function field $(K,v)$ has \emph{bounded derivations} if for every
$D\in\operatorname{Der}_k(K)$ there is $C\ge0$ with $v(Dg)\le C\,v(g)$ for all
$g\in K$.
\end{definition}

Since $k$ is perfect, $\operatorname{Der}_k(K)$ has the basis
$\partial/\partial t_i$ for any separating transcendence basis $t$, so the
condition concerns finitely many derivations. For example, $k(x)$ with the
$x$-adic valuation satisfies $|\partial_xg|\le|x|^{-1}|g|$.

Fix a function field $L$ in $\Omega$ and a separating transcendence basis
$t_1,\dots,t_n$. Let $C_i$ be the algebraic closure in $\Omega$ of
$k(t_j:j\neq i)$ and $\varrho_i=\operatorname{dist}(t_i,C_i)$.
\begin{itemize}
\item If $\varrho_i>0$ for all $i$, then $L$ has bounded
derivations~\cite[Prop.~6.4]{P1b}. On $C_i(t_i)$ the derivation $d/dt_i$ is bounded
by $\varrho_i^{-1}$, by logarithmic derivatives, and on a finite separable
extension of a henselian field the norm is equivalent to a coefficient norm, even
in the presence of defect~\cite[Lemmas~6.2--6.3]{P1b}.
\item If $\varrho_i=0$ for some $i$, then $(l,t_i)$ is a terminal pair for a
suitable $l$ with $k(t_j:j\neq i)\subseteq l$, separable algebraic over it and
contained in $L^h$~\cite[Prop.~6.6]{P1b}.
\end{itemize}
So if $L$ does not have bounded derivations, it has a terminal
pair~\cite[Thm.~6.7]{P1b}. The dichotomy is geometric. Either some coordinate is
a limit of algebraic functions of the others, and a terminal pair is found
directly; or every coordinate keeps a positive distance from them, and all
derivations are bounded. Abhyankar valuations have bounded derivations, since
terminal pairs force positive corank.

\begin{example}[Unbounded derivations]\label{ex:nonthick}
Take $k=\F_p$ and the valuation of Example~\ref{ex:arc} on $K=\F_p(x,y)$. Its
completion is $\F_p((t))$, with $x=t$ and $y=\varphi(t)$. In $\F_p((t))$ every
element is a combination $\sum_{i<p}c_i^pt^i$, so $y=\sum_{i<p}c_i^px^i$ with
$c_i\in\F_p((t))$. Approximate the $c_i$ by elements $a_i\in K$ and put
$h=y-\sum_{i<p}a_i^px^i\in K$. As the approximation improves, $|h|\to0$, while
$\partial_yh=1$, because $\partial_y$ kills $x$ and $K^p$. So $\partial_y$ is
unbounded. This is the first case of the dichotomy: $y$ is a limit of polynomials
in $x$, and $(\F_p(x),y)$ is a terminal pair at once.
\end{example}

\paragraph{Almost orthogonal $p$-bases.} Bounded derivations have a useful
consequence. Elements $\tau_1,\dots,\tau_n$ form an \emph{almost orthogonal
$p$-basis with constant $c\ge1$} if the monomials $\tau^I$,
$I\in\{0,\dots,p-1\}^n$, form a basis of $K$ over $K^p$ and every
$g=\sum_I\tau^Ia_I^p$ satisfies $v(\tau^Ia_I^p)\le c\,v(g)$ for all
$I$~\cite[Def.~6.8]{P1b}. If $(K,v)$ has bounded derivations, then for every
$c>1$ there is a separating transcendence basis that is an almost orthogonal
$p$-basis with constant $c$~\cite[Prop.~6.9]{P1b}. Bounded derivations are used
only to get $\operatorname{dist}(\sigma_i,K^p(\sigma_1,\dots,\sigma_{i-1}))>0$;
the rest is a barycentre estimate for $p$-th roots. The payoff is the
\emph{Hasse bound}~\cite[Prop.~6.10]{P1b}: if $T\colon K\to K[[X_1,\dots,X_n]]$ is
the Taylor map with $T(\tau_i)=\tau_i+X_i$, whose coefficients $T_I$ are the
Hasse--Schmidt partial derivatives~\cite{HS37}, then
\[
v(T_Ig)\,v(\tau)^I\ \le\ c^{2|I|}\,v(g)\qquad\text{for all }g\text{ and }I.
\]
So the polydisc of radii $v(\tau_i)$ around the point is, up to the factor
$c^{2|I|}$, a polydisc of invariance.

\subsection{From a flow to a terminal pair}\label{sec:flows}

When all derivations are bounded a terminal pair must be found intrinsically.
This is what approximate additive flows do.

\begin{definition}[Approximate flows; {\cite[Def.~7.1]{P1b}}]\label{def:flow}
Let $(K,v)$ be a valued function field. A $k$-algebra map
$\theta\colon K\to K[[t]]$, $\theta(g)=\sum_m\theta_m(g)t^m$, with
$\theta_0=\mathrm{id}$, is an \emph{approximate flow of radius $\Lambda>0$} if
\begin{enumerate}[label=(F\arabic*)]
\item $v(\theta_mg)\Lambda^m<v(g)$ for all $g\neq0$ and $m>0$;
\item there is $c_0<1$ with
$v\big(\theta_m\theta_lg-\binom{m+l}{l}\theta_{m+l}g\big)\Lambda^{m+l}\le
c_0\,v(g)$ for all $g,l,m$;
\item for every $\Lambda_1>\Lambda$ there are $g\neq0$ and $m>0$ with
$v(g)\le v(\theta_mg)\Lambda_1^m$.
\end{enumerate}
It is an \emph{approximate additive flow} if moreover
$v(\theta_mg)\Lambda^m\to0$ for each $g$, and $\theta(\tau_i)\in K[t]$ for the
elements of some separating transcendence basis $\tau$.
\end{definition}

If the error in (F2) were zero, $(\theta_m)$ would be an iterative
Hasse--Schmidt derivation~\cite{HS37}, obeying the divided-power rule
$\theta_m\theta_l=\binom{m+l}{l}\theta_{m+l}$. In characteristic zero such a
family is $\theta_m=D^m/m!$ for one derivation $D$, and $\theta$ is the flow
$g\mapsto\exp(tD)g$. In characteristic $p$ the divided powers replace $D^m/m!$,
and $\theta$ is a coaction of the additive group. In the Berkovich reading,
$\theta$ maps the functions converging at radius $r$ to the Tate algebra of the
disc of radius $r$ over the completion; (F1) says the whole disc $D(\Lambda)$ is
sent to $v$, and (F3) says that for $r>\Lambda$ the Gauss point of $D(r)$ is not.
So $\Lambda$ is the radius of the largest flow disc fixing $v$, a limit radius
that no single function attains: the type-4 phenomenon again, now as a
symmetry~\cite[after Def.~7.1]{P1b}.

\begin{example}[An exact flow]\label{ex:gauss}
Let $(E,|\cdot|)$ be a valued field of characteristic $p$, $c\in E$ and
$\rho>0$, and give $K=E(y)$ the Gauss valuation of the disc of radius $\rho$
about $c$: $\big|\sum_ia_i(y-c)^i\big|=\max_i|a_i|\rho^i$. The translation
$\theta(g)=g(y+t)$ is a ring homomorphism $K\to K[[t]]$, and $\theta_m$ is the
$m$-th Hasse derivative: $\partial_y^{[m]}(y-c)^i=\binom im(y-c)^{i-m}$. The
divided-power rule holds exactly. Since binomial coefficients have absolute
value at most $1$, $|\partial_y^{[m]}g|\rho^m\le|g|$ for every polynomial $g$, and
$(y-c)^m$ shows that no radius above $\rho$ works. Gauss points have a visible
coordinate and do not raise the corank: either $\rho$ is outside the divisible
hull of $|E^\times|$ and the rational rank goes up, or the residue transcendence
degree goes up. Positive corank means, heuristically, a hidden variable, as in
Example~\ref{ex:arc}. Example~\ref{ex:hidden} below shows a flow along a hidden
variable.
\end{example}

The passage from a flow to a terminal pair has four steps~\cite[\S7]{P1b}.

\paragraph{1. An honest flow at an irrational radius.} Polynomiality on a
separating basis makes the flow overconvergent on a finitely generated algebra
$A_0$~\cite[Prop.~7.3]{P1b}. With bounded derivations, one chooses a radius $\rho$
slightly above $\Lambda$, with no positive power of $\rho$ in $v(K^\times)$, and
works on the ring $A_\rho$ of functions regular on the flow disc of radius $\rho$
(the localization of $A_0$ at the elements without zeros there). On $A_\rho$ the
flow is a group law up to a contraction~\cite[Prop.~7.4]{P1b}. The key estimate
has a geometric form: composing two flows is flowing by the sum and then
translating the transverse coordinates $\tau$ by a small $\varepsilon(s,t)$. The
Jacobian of the flow on the almost orthogonal basis is a unit on the flow disc,
and $\varepsilon$ is found as the fixed point of a contraction. Because $\rho$ is
irrational, every function has a well-defined number of zeros on the flow disc
and none on its boundary.

\paragraph{2. Weierstrass division.} Let $q$ be the least positive number of zeros
of an element of $A_\rho$ on the flow disc. Then $q$ is a power of $p$: if
$q=p^ar$ with $r>1$ prime to $p$, Lucas' theorem gives $\binom
q{p^a}\not\equiv0$, and $\theta_{p^a}W$ would have $q-p^a$ zeros, strictly
between $0$ and $q$~\cite[Lemma~7.6]{P1b}. An element $W$ with $q$ zeros admits
division: for every $g$ there is $x$ with $g-Wx$ either arbitrarily small or
without zeros on the disc~\cite[Thm.~7.8]{P1b}. This is an analogue of Weierstrass
division~\cite[5.2.1]{BGR} for a variable that is not available in $A_\rho$. If
$q=1$, the slice $\{W=0\}$ meets the flow disc in one simple point; if $q>1$ it
is a multisection. The exposition does not know whether $q>1$ occurs, and the
argument does not need to know.

\paragraph{3. The slice and its coefficient field.} The quotient seminorm on
$A_\rho/WA_\rho$ is a valuation, and its kernel is a maximal ideal: the residue
ring $\kappa_W$ is the function field of the slice $\{W=0\}$, valued at the
point where the slice meets the flow disc~\cite[Prop.~7.10]{P1b}. Shrinking the
disc slightly contracts the ideal of the slice and fixes the functions without
zeros~\cite[Lemma~7.11]{P1b}; this replaces the adic topology of a complete
local ring. A coefficient field is then built as Cohen built coefficient fields of
complete local rings with imperfect residue field~\cite{Coh46},
\cite[Thm.~28.3]{Mat86}: choose an almost orthogonal $p$-basis $u$ of $\kappa_W$
and lifts, and iterate
\[
\ell_{N+1}(y)=\sum_I\ell(u)^I\,\ell_N(e_Iy)^p ,
\]
where $y=\sum_Iu^Ie_I(y)^p$. The errors are raised to the $p$-th power at each
step, the limit $j$ is an isometric ring homomorphism, and $j$ is the identity on
$k$ because $k$ is perfect~\cite[Prop.~7.12]{P1b}. The image $l=j(\kappa_W)$ is
not a field of invariants of the flow; the flow is not even defined on it.

\paragraph{4. The terminal pair.} The field $l$ is finitely generated over $k$,
contained in $L^h$, $W$ is transcendental over $l$, $l(W)$ is dense in $L$, $L$
is separable algebraic over $l(W)$, and
\[
(l(W))^h=L^h,\qquad \trdeg l+1=\trdeg L
\]
\cite[Thm.~7.14]{P1b}. Values and residues of chosen elements are approximated
from $l$, so the rank invariants agree~\cite[Prop.~7.15]{P1b}: $(l,W)$ is a
terminal pair~\cite[Thm.~7.16]{P1b}. The equality of henselizations is a relative
form of henselian rationality, proved by density and separability; Kuhlmann's
henselian rationality theorem is not used~\cite[after Thm.~7.14]{P1b}.

\begin{theorem}[Terminal pairs; {\cite[Thm.~3.3, \S7.6]{P1b}}]\label{thm:terminal}
Assume Theorem~PF. Every function field in $\Omega$ of positive corank has a
terminal pair.
\end{theorem}

If its derivations are unbounded, \S\ref{sec:dichotomy} gives the pair.
Otherwise Theorem~PF gives an approximate additive flow, and the four steps give
the pair.

\subsection{An example: a hidden variable}\label{sec:hiddenexample}

The following example, from~\cite[\S7.7]{P1b}, shows every object of this section
in one field.

\begin{example}[{\cite[\S7.7, Lemma~7.17]{P1b}}]\label{ex:hidden}
Let $k$ be algebraically closed, $\ell_1<\ell_2<\cdots$ the primes different from
$p$, $\Omega=k((x^\Q))$ the Hahn series field, and $L=k(x,y)$ with
\[
y=\sum_{m\ge1}x^{1-1/\ell_m}.
\]
Put $y_N=\sum_{m\le N}x^{1-1/\ell_m}$ and $r_N=|y-y_N|=|x|^{1-1/\ell_{N+1}}$,
which decreases to $|x|$.
\begin{enumerate}[label=(\alph*)]
\item \emph{$y$ is a type-4 point over $k(x)$.} Every $z$ in the closure $C_x$ of
the algebraic closure of $k(x)$ has $|y-z|>|x|$, while $\inf_{z}|y-z|=|x|$. The
point is that the support of a Hahn series algebraic over $k(x)$ lies in
$\frac1M\Z[\frac1p]$ for some $M$~\cite[Def.~6.3(a), Thm.~10.4]{Ked17}; the
support of $y$ involves infinitely many primes. The exposition cites Kedlaya's
earlier description of the algebraic closure~\cite[Thm.~8]{Ked01} for this.
Kedlaya later showed that theorem to be false as stated for general $k$ and
corrected its condition on coefficients; the restriction on supports is
unchanged~\cite[\S1, Ex.~2.6]{Ked17}.
\item \emph{Rank invariants.} Every element of $L$ is $f(y_N)$ times a $1$-unit for
large $N$, and $f(y_N)\in k(x^{1/M})$ with $M$ prime to $p$. So
$|L^\times|\subseteq|x|^{\Z_{(p)}}$ and the residue field is $k$: $\rr=1$, $s=0$
and $\cork=1$.
\item \emph{Bounded derivations.} The completion $\widehat L$ satisfies
$x\notin\widehat L^p$ and $y\notin\widehat L^p(x)$, so
$\widehat L=\bigoplus_I x^{I_1}y^{I_2}\widehat L^p$ over
$I\in\{0,\dots,p-1\}^2$. All norms on a finite-dimensional space over the complete
field $\widehat L^p$ are equivalent~\cite[2.3.3]{BGR}, and this bounds $\partial_x$
and $\partial_y$.
\item \emph{The flow.} $\theta(g)=g(x,y+t)$, the Hasse derivatives in $y$ over
$k(x)$, is an approximate additive flow of radius $\Lambda=|x|$, with an exact
group law. For (F1), every zero and pole over $C_x$ is farther than $|x|$ from $y$,
by (a). For (F3), take $g=f_N(y)$, where $f_N$ is the minimal polynomial of $y_N$
over $k(x)$: then $v(g)/v(\theta_1g)=r_N\to|x|$.
\item \emph{The slice.} Take $\rho=|x|^\alpha$ with $\alpha<1$ irrational and $N$
with $r_N<\rho<r_{N-1}$. The other conjugates of $y_N$ are farther than $\rho$
from $y$, so $W=f_N(y)$ has exactly one zero on the flow disc: $q=1$. The slice
is $\{y=y_N\}$, its residue field is $\kappa_W\cong k(x,y_N)$, and the
coefficient field is $l=k(x,\sigma y_N)$ for a conjugate $\sigma y_N$. The
terminal pair is $(l,f_N(y))$, with $l\not\subseteq L$.
\end{enumerate}
The simpler terminal pair $(k(x),y)$ also exists; the construction does not look
for it. The example shows that the hypotheses of Theorem~PF are not vacuous: $L$
has bounded derivations and positive corank.
\end{example}

\subsection{Where perfectness and characteristic $p$ enter}

Perfectness of $k$ is used for separating transcendence bases of function fields
and their residue fields, for $\operatorname{Der}_k(K)=\operatorname{Der}_{K^p}(K)$
and $[K:K^p]=p^{\trdeg K}$, for standard \'etale presentations, for the
detection of $p$-th powers by derivations, and to show that the Teichm\"uller
section is the identity on $k$~\cite[Rem.~9.2]{P1b}. Characteristic $p$ is used
through additivity of Frobenius (the barycentre lemma, power approximations, the
packets of $q$ zeros, $X^e-1=(X-1)^e$), through $d(T^q-a)=-da$ in the exchange,
through Lucas' theorem in the Weierstrass division, and in the Teichm\"uller
recursion~\cite[Rem.~9.2]{P1b}. Over an $F$-finite field almost every one of these
steps has to be redone, and \S\ref{sec:ffinite} explains how.

\section{How the proof deals with the defect}\label{sec:defect}

Every earlier attempt at local uniformization in positive characteristic in
all dimensions ran into one phenomenon, the defect of a valued field
extension. A reader who knows that literature will first ask how the new
proof gets past it. The short answer is that the proof does not remove the
defect. It shows that a valuation of positive corank with bounded derivations
carries an approximate symmetry, and it uses that symmetry to remove a
variable. This section explains the answer; Section~\ref{sec:pf} explains
how the symmetry is produced.

\subsection{The defect}

Let $(F,v)$ be a henselian valued field whose residue field has
characteristic $p>0$, and let $L/F$ be a finite extension. Then
\[
[L:F]=e\,f\,d,\qquad e=(vL:vF),\qquad f=[Lv:Fv],
\]
where $d$ is a power of $p$, the \emph{defect} of $L/F$. This is
Ostrowski's lemma; Kuhlmann's survey~\cite{KuhDefect} explains its role in
local uniformization. When $d>1$ the extension adds degree without adding
values or residues, so the invariants that a blowup can see do not detect it.
The transcendental counterpart is the corank
$\cork(v)=\trdeg_kK-\rr(v)-s(v)$ of \S\ref{sec:valued}, Kuhlmann's
\emph{transcendence defect}: the directions of $K$ that neither values nor
residues account for.

\begin{example}[An Artin--Schreier defect extension]\label{ex:asdefect}
Let $K$ be the perfect hull of $\F_p((t))$, with $|t|<1$, and let
$L=K(\vartheta)$ with $\vartheta^p-\vartheta=t^{-1}$. In the field of
generalized power series over $\F_p$ with rational exponents one root is
\[
\vartheta=\sum_{i\ge1}t^{-1/p^i},\qquad\text{since}\qquad
\vartheta^p=\sum_{i\ge1}t^{-1/p^{i-1}}=t^{-1}+\vartheta .
\]
The exponents $-1/p<-1/p^2<\cdots$ increase, so the support is well ordered.
The partial sums $\vartheta_n$ lie in $K$, and
$|\vartheta-\vartheta_n|=|t|^{-1/p^{n+1}}$ decreases strictly with $n$:
$\vartheta$ is approximated better and better from $K$. The extension $L/K$
has degree $p$ and is immediate, so $e=f=1$ and $d=p$~\cite{KuhDefect}.
\end{example}

\subsection{Where the defect enters the argument}

Recall the three statements behind Theorem~\ref{thm:lu}
(\S\ref{sec:induction}). Abhyankar valuations, those of corank zero, cause no
difficulty: Kuhlmann's stability theorem (Theorem~\ref{thm:kuhlmann}) makes
the relevant fields defectless, and the Abhyankar case is handled directly.
For positive corank the induction looks for a terminal pair $(l,T)$
(Definition~\ref{def:terminal}): a field $l$ of transcendence degree one less,
over which $K$ becomes, after henselization, the field of one more element $T$
that adds neither rational rank nor residue transcendence. Such a $T$ is
approximated ever better by elements algebraic over $l$, without the distance
to them being attained (\S\ref{sec:valued}), much as $\vartheta$ above is
approximated ever better from $K$ without lying in $K$;
Example~\ref{ex:exactflow} below is a case.

The defect therefore enters in two places.
\begin{enumerate}
\item \emph{Inside the one-variable step.} Given a terminal pair, the step of
\S\ref{sec:onevar} compares $T$ with the elements of the smaller field through
a measure of progress. In characteristic zero, if all conjugates of an
algebraic element lie closer to $T$ than any element of the smaller field does,
their barycentre is such an element, which is absurd. In characteristic $p$ the
barycentre is not available when $p$ divides the degree; instead a power $T^q$,
$q=p^j$, is approximated better than $T$ itself (Lemma~\ref{lem:barycentre}). The
exposition stresses that this is the only way defect enters the one-variable
step~\cite[after Lemma~4.5]{P1b}. Such a minimal power approximation leads to
the wild steps of \S\S\ref{sec:outside}--\ref{sec:exchange}, which make
progress with MacLane's key polynomials and Newton--Hensel approximation.
\item \emph{In finding the terminal pair.} This is the transcendental form of
the problem, and it is where the derivations decide (\S\ref{sec:dichotomy}).
If some derivation of $K$ is unbounded, a terminal pair is found directly.
If all are bounded, the valuation is thick (Definition~\ref{def:thick}), and
the proof needs Theorem~PF.
\end{enumerate}

\subsection{The defect as a source of symmetry}

Theorem~PF (Theorem~\ref{thm:pfperfect}) says that a valuation of positive
corank whose derivations are all bounded carries an approximate additive flow
(Definition~\ref{def:flow}): a ring map $\theta\colon K\to K[[T]]$ that moves
every element by less than its size up to a sharp radius $\Lambda$, obeys the
additive group law up to a uniformly small error, and is polynomial on a
separating transcendence basis. Two results of the book show that positive
corank is exactly the right hypothesis.

\begin{itemize}
\item \emph{The Gauss obstruction}~\cite[Prop.~169.5]{Book}. Give
$k(t_1,\dots,t_n)$, over a perfect field $k$, a Gauss valuation of positive
polyradius. All derivations are bounded and the corank is zero. There is no
such flow, even without the group law: a flow would give a specialization of
transcendence degree $n-1$ whose rational rank and residue transcendence
degree add up to $n$, against Abhyankar's inequality.
\item \emph{The exit condition}~\cite[Prop.~169.7]{Book}. If a flow of this
kind has a sharp radius, then the completion $\widehat K$ satisfies
\[
[\widehat K:\widehat K^p]>[\,|K^\times|:|K^\times|^p\,]\,[\widetilde K:\widetilde K^p],
\]
where $\widetilde K$ is the residue field.
The completion has more $p$-independent directions than its values and
residues account for. At corank zero the equality case of Abhyankar's
inequality makes $[K:K^p]$ equal to the right-hand side, and the completed
degree cannot be larger. So, given the other hypotheses, positive corank is
necessary and sufficient for a flow.
\end{itemize}

The inequality is a defect statement for the Frobenius degree. The flow moves
$K$ in exactly the directions that values and residues cannot see. The
simplest example shows the flow and its radius explicitly.

\begin{example}[An exact flow at the critical radius;
{\cite[Prop.~169.3]{Book}}]\label{ex:exactflow}
Let $\kappa$ be a field of characteristic $p$ with $[\kappa:\kappa^p]<\infty$,
fix $0<\rho<1$, and take positive rationals $\gamma_1<\gamma_2<\cdots$ with
irrational limit $\alpha$ whose reduced denominators $\ell_i$ are distinct
primes different from $p$. In the Hahn field $\kappa((t^{\Q}))$ with
$|t^a|=\rho^a$ put
\[
x=\sum_{i\ge1}t^{\gamma_i},\qquad K=\kappa(t,x).
\]
The rational rank is one and the residue field is $\kappa$, so the corank is
$2-1-0=1$. All absolute derivations of $K$ are bounded. The map that fixes
$\kappa(t)$ and sends $x$ to $x+T$ is a flow with radius $\Lambda=\rho^\alpha$
and an exact group law.

To see the radius, let $x_i$ be the partial sums, $u_i=x-x_i$ and
$r_i=|u_i|=\rho^{\gamma_{i+1}}$, which decreases to $\Lambda$. For a
polynomial $f$ over $\kappa(t)$ choose $i$ with $\ell_{i+1}>\deg f$ and expand
$f(x_i+U)=\sum_ja_jU^j$ with $a_j\in\kappa(t^{1/\ell_1\cdots\ell_i})$. At
$U=u_i$ the nonzero terms have distinct values, because these lie in the
distinct cosets $j\gamma_{i+1}+(\ell_1\cdots\ell_i)^{-1}\Z$. Hence
$|f(x)|=\max_j|a_j|\,r_i^j$, and
\[
\bigl|[T^m]f(x+T)\bigr|\,\Lambda^m\le|f(x)|\,(\Lambda/r_i)^m<|f(x)|
\qquad(m>0).
\]
At any larger radius the estimate fails in degree one: if $P_i$ is the minimal
polynomial of $x_i$ over $\kappa(t)$, the logarithmic derivative
$P_i'(x)/P_i(x)=\sum_{P_i(b)=0}(x-b)^{-1}$ has norm $r_i^{-1}$, which tends
to $\Lambda^{-1}$. The radius $\Lambda$ is also the distance from $x$ to the
series algebraic over $\overline\kappa(t)$, and this distance is not attained,
by the support argument of Example~\ref{ex:hidden}(a)~\cite[Ch.~169]{Book}.
Example~\ref{ex:hidden} is the same construction with $\gamma_m=1-1/\ell_m$,
whose limit $1$ is rational; there the translation $g\mapsto g(x,y+t)$ is a
flow of radius $|x|$, by the same estimates.
\end{example}

Section~\ref{sec:flows} turns a flow into a terminal pair: the flow at an
irrational radius gives a Weierstrass division, the division gives a slice,
and the coefficient field of the slice is the field $l$ of the pair. So the
defect is handled in two ways. Algebraic defect inside the one-variable step
is absorbed by the wild steps of \S\S\ref{sec:outside}--\ref{sec:exchange}.
Transcendence defect, positive corank,
is turned into a flow, and the flow yields the terminal pair. The flow
theorem carries the second and harder half. The book proves it in Parts
I--VI; the next section explains how.

\section{The flow theorem}\label{sec:pf}

\subsection{Statements}

\begin{theorem}[Theorem PF; {\cite[\S8.1]{P1b}}, {\cite[Cor.~169.2]{Book}}]\label{thm:pfperfect}
Let $k$ be a perfect field of characteristic $p$, $K/k$ finitely generated, and
$v$ a nontrivial real valuation of $K$, trivial on $k$, with bounded derivations
and $\rr(v)+s(v)<\trdeg_kK$. Then $(K,v)$ carries an approximate additive flow
(Definition~\ref{def:flow}).
\end{theorem}

Here $K$ is an abstract valued field; no ambient field is involved. A valuation
of a field of transcendence degree one has corank zero, so the theorem concerns
transcendence degree at least two, and Example~\ref{ex:hidden} shows that its
hypotheses can be met. The book proves a version over $F$-finite ground fields,
in which the flow is not required to fix the ground field.

\begin{theorem}[The normalized family; {\cite[Thm.~169.1]{Book}}]\label{thm:pf}
Let $\kappa\subset L\subset\Omega$, where $\Omega$ is complete and algebraically
closed with a real valuation of characteristic $p$. Assume that $\kappa$ is
$F$-finite, that $L/\kappa$ is finitely generated with a nontrivial valuation
trivial on $\kappa$, with value group $\Gamma$ and residue field $\widetilde L$,
that $L$ is thick (Definition~\ref{def:thick}), that a normalized datum exists,
and that $\rr(\Gamma)+\trdeg_\kappa\widetilde L<\trdeg_\kappa L$. Then there are a ring
homomorphism $\theta\colon L\to L[[T]]$, a radius $\Lambda>0$, a constant
$0\le c_0<1$ and an absolute $p$-basis $t$ of $L$ such that each $\theta(t_i)$
is a polynomial in $T$, $\theta_0=\mathrm{id}$, and for $g\neq0$, $m>0$ and
$l\ge0$:
\[
|\theta_m(g)|\Lambda^m<|g|,\qquad |\theta_m(g)|\Lambda^m\to0,\qquad
\Big|\theta_m(\theta_l(g))-\tbinom{m+l}{l}\theta_{m+l}(g)\Big|\Lambda^{m+l}\le c_0|g|,
\]
and for each $\Lambda_1>\Lambda$ some $m>0$ and $g\neq0$ have
$|\theta_m(g)|\Lambda_1^m\ge|g|$.
\end{theorem}

A \emph{normalized datum} consists of finite tuples $s_I,s'$ in $\kappa$ and
$W,x,t''$ in $L$ such that $(s_I,W,x,s',t'')$ is an absolute $p$-basis of $L$
and $(s_I,s')$ one of $\kappa$; the entries of $(s_I,W)$ are units whose
residues form a $p$-basis of the residue field of $L$; the values of the $x_i$
form a basis of $\Gamma/\Gamma^p$; and the residues of $W$ are algebraically
independent over the image of $\kappa$~\cite[Ch.~169]{Book}. The difference
between the two theorems is visible already on the affine line over
$\kappa=\F_p(s)$ at the point $x^p=s$~\cite[Ch.~169]{Book},
\cite[Ex.~2.12]{P2b}. There $s-x^p$ generates the maximal ideal, and the change
of coordinates $(s,x)\mapsto(s-x^p,x)$ preserves the absolute differential basis,
since $d(s-x^p)=ds$, although the same differential is zero over $\kappa$.
Absolute coordinates allow a direction of motion that a Taylor map fixing
$\kappa$ would miss. The perfect-ground statement follows from the normalized
one with $\kappa=k$~\cite[proof of Cor.~169.2]{Book}: bounded derivations give
thickness~\cite[Lemma~147.2]{Book}; lifting a residue $p$-basis and
representatives of a basis of the value group modulo $p$-th powers gives the
normalized datum~\cite[Lemma~147.3]{Book}; and since $k$ is perfect, the
resulting map fixes $k$ and its polynomial basis is
separating~\cite[Thm.~147.5]{Book}.

\subsection{What the theorem says}

By (F1), translating along the flow by any amount of size at most $\Lambda$
changes no value. By (F2) the flow is a group law up to a contraction. By (F3)
the radius is critical. So the theorem asserts that, under bounded derivations,
the transcendence defect of a valuation that is not Abhyankar is always
witnessed by an
approximate one-parameter additive group of symmetries of the
valuation~\cite[\S8.2]{P1b}. An exact locally finite iterative Hasse--Schmidt
derivation of an affine $k$-algebra is the same as an action of the additive
group $\mathbb G_a$. Approximate flows are the valued, approximate analogue. They
are not actions of any group, and in general no exact flow fixes $v$.

\paragraph{The invisible directions.} Let $\operatorname{gr}_vK$ be the graded
ring of $v$. A separating transcendence basis $t_1,\dots,t_n$ has its first $g$
elements a \emph{graded $p$-basis} if their initial forms form a $p$-basis of the
graded fraction field over its $p$-th powers. Then
\[
p^g=[\Gamma_v:\Gamma_v^p]\cdot[\kappa_v:\kappa_v^p],
\]
so $g\le\rr(v)+s(v)$, with equality for Abhyankar valuations~\cite[\S8.3]{P1b}.
The remaining $n-g$ directions are invisible to the graded ring: they are the
directions of defect of $K/K^p$. Under the hypotheses of Theorem~PF, $g<n$. The
proof produces the flow in one of these directions.

\paragraph{Examples and limits.} Example~\ref{ex:exactflow} is a flow with an
exact group law, at a radius equal to the distance from $x$ to the algebraic
elements. In general the theorem gives only the approximate law (F2). The Gauss
obstruction of \S\ref{sec:defect} shows that positive corank cannot be
dropped. Neither can polynomiality. On $k(t)$ with $|t|=\rho<1$, a valuation of
corank zero, the substitution fixing $k$ with
\[
t\longmapsto t+\sum_{m\ge1}t^{1+\lceil\sqrt m\rceil}T^m
\]
satisfies every analytic condition at $\Lambda=1$, sharpness included, because
$\rho^{\lceil\sqrt m\rceil}R^m$ is unbounded for every $R>1$; but it is not
polynomial, and by the Gauss obstruction no polynomial flow
exists~\cite[Ex.~169.6]{Book}. Polynomiality on a separating basis is what ties
the flow to the geometry.

\subsection{The architecture of the proof}

The exposition~\cite[\S8]{P1b} states Theorem PF and describes the architecture
of the formal proof as far as its authors read it. It labels the steps it took
without proof as inputs; nothing in that section is a proof~\cite[\S8,
Rem.~8.11]{P1b}. The book writes the argument out in Parts I--VI. The account
below follows~\cite[\S8]{P1b}; \S\ref{sec:bookpf} gives the book's route.

\paragraph{A large field.} The proof works in a valued field $P\supseteq k$
that is algebraically closed, spherically complete, has every positive real
number as an absolute value, and contains an uncountable family of elements with
algebraically independent residues; Hahn fields over a large algebraically
closed residue field qualify. Isometries between small subfields of $P$ extend
to automorphisms of $P$~\cite[\S8.4]{P1b}. Compare Kaplansky's theory of maximal
fields~\cite{Kap42}.

\paragraph{Models at level $j$.} Fix an isometric embedding $\eta\colon K\to P$
and a separating transcendence basis $t$. A \emph{power-series model at level
$j$} is a subfield $M\subseteq K$ containing $K^{p^a}$ for some $a$ and
$t_1,\dots,t_j$, with a $k$-algebra map $\Phi\colon M\to P[[X_1,\dots,X_n]]$
(the \emph{virtual coordinates}) such that $\Phi(h)$ has constant term $\eta(h)$
and coefficients of size at most $|\eta(h)|$, the $X_m$ are approximately in the
span of $\Phi(M)$, and $\Phi(t_m)$ involves only $X_1,\dots,X_j$ for
$m\le j$~\cite[Def.~8.1]{P1b}. So $\Phi$ is a Taylor expansion at the Gauss
point of the largest unit polydisc over $P$ on which no function moves by more
than its own size. At level $j$ the polydisc fibres over a $j$-dimensional base
polydisc, with $n-j$ fibre directions. At level $n$ everything is base, and a
model is given by an almost orthogonal $p$-basis and its Taylor map. The proof
lowers the level from $n$ to $g$.

\paragraph{Deck transformations.} A \emph{deck transformation} of a model at
level $j$ is an automorphism of the base polydisc that commutes with the base map
and preserves all sup norms of combinations of the functions of
$M$~\cite[Def.~8.2]{P1b}: an automorphism that no function of $M$ can detect.
Finite deck groups come from Artin--Schreier extensions. For $K=k(t,y)$ with
$y^p-t^{p-1}y=f(t)$, the substitutions $y\mapsto y+ct$, $c\in\F_p$, are
automorphisms of $K$ over $k(t)$ that move $y$ by $|t|$: exact symmetries inside
the translation disc of radius $|t|$. Quotients of a disc by such translations
are described by Artin--Schreier substitutions $X\mapsto X^p-\pi^{p-1}X$, since
$(X+c\pi)^p-\pi^{p-1}(X+c\pi)=X^p-\pi^{p-1}X$ for $c\in\F_p$.

\paragraph{Frames and woundness.} At each level the proof fixes a spherically
complete coefficient field $K'\subseteq P$ of the base, whose residue field is
imperfect and has the base coordinates as an orthonormal $p$-basis, and a
restricted-series presentation of $K$ along the fibre directions. An
\emph{orthonormal flag frame} is a finite family $1=h_1,\dots,h_M$ in $K$ and a
triangular change of basis making the resulting vectors orthonormal over $K'$, so
that they present the closed algebra generated by $\eta(K)$ as an affinoid
algebra with relations of bounded degree~\cite[\S8.5]{P1b}.

\begin{definition}[Wound; {\cite[Def.~8.3]{P1b}}]\label{def:wound}
Let $\kappa$ be a field of characteristic $p$ and $J$ a finite-dimensional space
of polynomials in $M$ variables over $\kappa$. Then $J$ is \emph{wound} if every
polynomial curve $\gamma(t)$ of unitriangular matrices over
$\kappa^{\mathrm{sep}}[t]$ with $\gamma(0)=1$ that stabilizes $J$ under
$X\mapsto\gamma X$ is constant. A frame is wound if the reductions of its
relations of bounded degree span a wound space.
\end{definition}

This is a scheme-theoretic variant of Tits' notion of a wound unipotent
group~\cite{Oes84}, \cite[App.~B]{CGP15}: the stabilizer of $J$ admits no
nonconstant map from the affine line through $1$. Over a perfect field every
smooth connected unipotent group is split, so wound groups of positive
dimension exist only over imperfect fields. The basic example is the group $\{(x,y):y^p-y=ux^p\}$ with
$u\notin\kappa^p$, which is wound.

\paragraph{The descent.} The proof assembles a descent over levels from thirteen
inputs~\cite[\S8.6]{P1b}: constructions (an initial model at level $n$ with
a graded $p$-basis of length $g$; level data of three kinds, \emph{top},
\emph{inv} and \emph{flat}, recording quotient coordinates by the identity, by
the deck group, and by the base value; frames; the deck properties) and four
inputs that produce flows:
\begin{enumerate}[label=(\roman*)]
\item an infinite deck group gives a flow;
\item a frame that is not wound gives a flow;
\item for a wound frame at a flat level $j+1\ge g+1$, either there is a flow or
there is a model at level $j$;
\item at level $g<n$, no frame is wound.
\end{enumerate}
Suppose there is no flow. Then every frame is wound, by (ii). From a model at
level $j+1$ one gets a top datum with the deck properties; its deck group is
finite, by (i); passing to the deck quotient gives an inv datum, whose frames are
wound, so the fibres of the base map are finite; passing to the base-value
quotient gives a flat datum with a wound frame; and (iii) gives a model at level
$j$. Descending from level $n$ reaches level $g$, where (iv) contradicts
woundness. Read forwards, the flow comes from (ii) at level $g$, unless the
descent stops earlier with a flow from (i), (ii) or (iii).

\subsection{The three mechanisms}

\paragraph{Unwinding.} An infinite group of unitriangular matrices over a field of
characteristic $p$ contains a finite subgroup $G_0$ such that every polynomial
representation trivial on $G_0$, with finite kernel, whose image stabilizes $J$,
forces $J$ not to be wound~\cite[Input~8.8]{P1b}. The proof parametrizes an
infinite commuting subgroup of elements of order $p$ by a truncated exponential,
an injective additive polynomial map $E\colon\kappa^N\to U_M(\kappa)$, and then
finds additive polynomials $\chi$ that vanish on a finite subgroup and through
which every periodic polynomial function factors. In group language: a smooth
commutative $p$-torsion unipotent group projects \'etale onto a vector group, so
wound groups become split after a finite quotient. For example $\{y^p-y=ux^p\}$
maps onto $\mathbb G_a$ by $(x,y)\mapsto x$, with kernel $\F_p$. This is how an
infinite deck group produces a non-wound frame, and so a flow.

\paragraph{Not wound at the last level.} Two facts collide~\cite[\S8.7(2)]{P1b}. On
one side, wound transporters are bounded: a unitriangular matrix over a valued
field carrying one embedding of a wound space onto another has entries of
absolute value at most $1$ (Input~8.9). This is the valued-field form of the
theorem that the rational points of a wound unipotent group over a local field
form a bounded group; the principal part of the relevant additive polynomial is
anisotropic, as $x^p+uy^p$ is for $u\notin\kappa^p$. Hence orbits under wound
stabilizers have finitely many residues. On the other side, the polydisc hull is
homogeneous: automorphisms of $P$ move the point $\eta$ to any point of the closed
fibre polydisc. A function whose hull expansion is integral with a nonconstant
coefficient of absolute value $1$ therefore has infinitely many residues in its
orbit. Such a function exists because $g<n$: a fibre coordinate has a unit linear
coefficient. So at level $g$ the frame cannot be wound.

The book shows that both halves of this sketch need
repair~\cite[Ch.~167, section `The last coordinate']{Book}. First, Input~8.9 is
false as stated. Let $\kappa$ be the perfect closure of $\F_p(t)$ with the
valuation at infinity, so that $|t|>1$, and take $E=\kappa$ with two
embeddings, the identity and Frobenius; the $p$-bases are empty. The line
spanned by $X_2-tX_1$ is wound, because the substitution $X_2\mapsto
X_2+aX_1$ preserves it only for $a=0$. But $a=t-t^p$ carries it to the line
spanned by $X_2-t^pX_1$, its image under Frobenius, and $|a|=|t|^p>1$. The
bound does hold when both coefficient embeddings are trivially normed, which is
the case the argument needs~\cite[Thm.~136.1 and its proof]{Book}. Second, the
exposition's derivation of finite orbits constructs a ``generic point'' in a
complete algebraically closed valued field with residue field $\kappa$. Such a
field has an algebraically closed residue field, so the construction cannot be
made when $\kappa$ is imperfect. The book proves terminal non-woundness by
another route (\S\ref{sec:bookdescent}). We checked the counterexample by
hand; the other statements in this paragraph are the book's.

\paragraph{The dichotomy.} At a flat level $j+1$ the last base coordinate can be
translated along the coefficient field of the base by a \emph{line flow}, an
iterative Hasse--Schmidt derivation of maximal radius~\cite[Def.~8.10]{P1b}. If
the line flow is visible in the residue field, $t_{j+1}$ can be moved into the
fibre, which gives a model at level $j$. If it is invisible, it induces a formal
$\mathbb G_a$-flow on the affinoid algebra of the frame that moves no residue,
hence an approximate symmetry of $v$. Maximality of the radius makes the two
cases exhaustive.

\paragraph{The common pipeline.} The three mechanisms end in the same
chain~\cite[\S8.8]{P1b}.
\begin{enumerate}[label=(\arabic*)]
\item A nonconstant $\mathbb G_a$-curve in the stabilizer of the reduced relations
gives an action of $\mathbb G_a$ on the special fibre of an affinoid algebra
containing $\eta(K)$, equivariantly for the automorphisms of $P$ that fix
$\eta(K)$.
\item The action is lifted to an arc $\varphi\colon K\to P\langle t\rangle$ by
Teichm\"uller lifting along an orthonormal $p$-basis: first an approximate
homomorphism by Tate division with bounds, then a correction by the recursion
$\phi\big(\sum_Iz^Ia_I^p\big)=\sum_I\phi(z)^I\phi(a_I)^p$, whose error is raised
to the $p$-th power at each step.
\item A uniform stabilization and a statement of Ax--Sen--Tate type~\cite{Ax70}
(elements almost invariant under the automorphisms fixing a subfield are close to
its perfect closure) move the coefficients of the arc close to $\eta(K)$.
\item Taylor expansion along an almost orthogonal $p$-basis, with the Hasse bound
of \S\ref{sec:dichotomy}, turns the arc into an approximate additive flow.
\end{enumerate}
Only step (4) uses the tools of \S\ref{sec:lu}; it is where bounded derivations
enter Theorem PF.

\begin{example}[The architecture on Example~\ref{ex:hidden}; {\cite[\S8.9]{P1b}}]
For $L=k(x,y)$ with $y=\sum_mx^{1-1/\ell_m}$, the value group modulo $p$-th
powers is generated by $|x|$ and the residue field is perfect, so $p^g=p$: $g=1<2=n$,
and $x$ alone is a graded $p$-basis. The descent has one step, from level $2$ to
level $1$, where the base is the $x$-direction and the fibre the $y$-direction.
Deck groups are trivial, since no Artin--Schreier extension intervenes. The
automorphisms of $P$ fixing $x$ and sending $y\mapsto y+b$ with $|b|\le|x|$
preserve all values, by part~(a) of Example~\ref{ex:hidden}. The fibre coordinate
of the hull takes the values $b/\lambda$ with $|\lambda|=|x|$, which have all
residues, so the frame at level $1$ is not wound: the second mechanism above,
seen directly.
The curve is the translation $y\mapsto y+bt$, the arc is $g\mapsto g(x,y+bt)$,
and step (4) of the pipeline returns the flow $g\mapsto g(x,y+t)$ of radius
$|x|$.
\end{example}

\subsection{The descent in the book}\label{sec:bookdescent}

The exposition's account above is an outline: it names its steps as inputs and
proves none of them~\cite[Rem.~8.11]{P1b}. The book proves them. Its version of
the descent is Theorem~168.3, which derives the flow from thirteen hypotheses,
each proved elsewhere in Parts~I--VI. This subsection explains its objects and
its proof. The definitions and the descent argument come from the anonymous
formal development; the book's written version of the argument was
reconstructed by GPT-6 Astra (ChatGPT Pro mode)~\cite[Ch.~168]{Book}.

\paragraph{What is proved.} The book's target is a \emph{polynomial
family}~\cite[Def.~168.1]{Book}. This is the map $\theta$ of
Theorem~\ref{thm:pf}: a ring map $K\to K[[T]]$ with $\theta_0=\mathrm{id}$,
strict bounds $|\theta_m(g)|\Lambda^m<|g|$ for $m>0$ that tend to zero, the
composition law with one constant $c<1$ for the whole field, a sharp radius,
and polynomial images on a finite absolute $p$-basis. The ground is a subfield
$\kappa$ with a finite $p$-basis over which $K$ is finitely generated; $v$ is
trivial on $\kappa$, thick, of positive corank, and has a normalized datum.

\paragraph{Frames.} The proof fixes an ordered absolute $p$-basis
$t_1,\dots,t_n$ of $K$ with two indices $s$ and $e'$. The first $s$ entries form
a graded $p$-basis: they are ground entries, units with independent residues
(the $W$ of the normalized datum), and elements whose values are independent
modulo $p$-th powers (the $x$). Then come $e'$ further ground entries. The
condition $s+e'<n$ says that some directions are left over; it is the frame's
form of positive corank. The frame never changes during the descent.

\paragraph{States.} Fix a large target field $P$ as in the exposition's
outline, and an isometric embedding $\eta\colon K\to P$ whose image is small
compared with the residue field of $P$. A \emph{state} $\mathrm{St}(j)$ is a
tangent model at level $j$: a subfield $M\subseteq K$ containing some
$K^{p^a}$ and $t_1,\dots,t_j$, with a Taylor map
$\Phi\colon M\to P[[X_1,\dots,X_n]]$ at $\eta$ in which $t_1,\dots,t_j$ involve
only the base variables $X_1,\dots,X_j$. Two conditions make the model useful.
On the fibre over the origin, $n-j$ functions from $\Phi(M)$ detect the norms
of all polynomial coefficients; and the ground entries move by less than a
fixed $\rho<1$ on that fibre~\cite[Ch.~168]{Book}. The picture behind the
Taylor map is Theorem~140.1: the embeddings of $K$ that stay uniformly close to
$\eta$ are exactly the points of an open polydisc, and $\Phi$ is evaluation at
these points~\cite[Thm.~140.1]{Book}. A flow is then a one-parameter additive
family of such points, defined over $K$. The initial state $\mathrm{St}(n)$,
at the full level, is Theorem~140.8.

\paragraph{Blocks and deck transformations.} The base variables define a map
$\beta_S$ on the open unit polydisc of dimension $j$. Two points of the base
lie in the same \emph{block} if they have the same image under $\beta_S$ and
give the same norms to every finite combination of fibre Taylor series. A
\emph{deck transformation} is an automorphism of the base polydisc that fixes
$\beta_S$ and preserves all these norms. It is a symmetry that no function of
$M$ can detect. The key fact is that such symmetries exist whenever they could:
if two points give the same quotient coordinates, a single change of variables
carries evaluation at the one to evaluation at the other, for every bounded
test series at once, and it is defined over the initial
field~\cite[Thm.~159.9]{Book}. The Artin--Schreier substitutions
$y\mapsto y+ct$ above are the model case.

\paragraph{Three quotients.} The proof compares points of the base by three
equivalence relations: equality (\emph{top}), lying in the same block
(\emph{invariant}), and having the same image under $\beta_S$ (\emph{flat}).
For each, \emph{quotient coordinates} separate exactly the classes. They are
built from a finite tower of Artin--Schreier substitutions $w$ and a bounded map
$\beta'$ with $\beta_S=\beta'\circ w$, and they survive extension of the large
field and base change. Normalizing quotient coordinates gives a \emph{descent
level}: a base model with a model above it~\cite[Thm.~164.25]{Book}.

\paragraph{Frames of relations and woundness.} At a descent level the proof
chooses an orthonormal flag frame (a finite family $1=h_1,\dots,h_M$ of
elements of $K$, made orthonormal by a lower triangular change of basis) and
the bounded relations among its Taylor series. Reducing the relations gives a
\emph{Frobenius-finite datum}, a finite-dimensional space of polynomials over
the residue field of the coefficients. The datum is \emph{wound} in the sense
of Definition~\ref{def:wound}: every polynomial curve of lower unitriangular
matrices through the identity that preserves the span of the reduced
relations is constant. No group law is imposed on the curve.

\paragraph{Where the flow comes from.} Two hypotheses produce the flow.
\begin{itemize}
\item \emph{An unwound datum gives a family}~\cite[Thm.~165.44]{Book}. A
nonconstant unitriangular curve preserving the relations moves points of the
reduced space. Its orbit through the reduction of $\eta$ is dense in a space on
which a triangular group acts, and such a space is an affine
space~\cite[Thm.~141.4]{Book}: if a group of unitriangular automorphisms of a
finitely generated domain over an algebraically closed field has a Zariski
dense orbit, the domain is a polynomial ring. This is where the polynomial
images of the flow come from. The book then lifts the action from the
reduction to $K$, as in steps (2)--(4) of the pipeline above.
\item \emph{Infinitely many deck transformations give a
family}~\cite[Thm.~165.58]{Book}. An infinite additive subgroup $A$ of
$\kappa^n$, over an algebraically closed field of characteristic $p$, contains
a nonconstant curve of additive polynomials in its Zariski
closure~\cite[Thm.~141.1]{Book}. Applied to the displacements of infinitely
many deck transformations, this yields an additive one-parameter family of
symmetries, which commutes with the triangular group; it becomes the flow.
\end{itemize}

\paragraph{The alternative at a flat level.} Two hypotheses carry most of the length
of Part~VI. The first is Theorem~165.134: at a flat level $j+1$ with $s\le j<n$
and a wound datum, either $K$ has a polynomial family or there is a state
$\mathrm{St}(j)$ one level lower. Its proof, at the end of Chapter~165, the
longest chapter of the book, runs as follows~\cite[proof of
Thm.~165.134]{Book}.
\begin{enumerate}[label=(\alph*)]
\item \emph{A maximal line flow.} Let $J$ be the coefficient field of the base,
with its orthonormal $p$-basis $u$. A \emph{line flow} is an iterative
Hasse--Schmidt map $\psi(a)=\sum_mD_m(a)T^m$ on $J$, with $D_0(a)=a$ and
$|D_ma|\le|a|$, that moves the base in the direction of the last coordinate.
One of maximal radius exists~\cite[Thm.~165.73]{Book}; the exposition takes
this as an input~\cite[Def.~8.10]{P1b}. At the maximal radius the
displacements of the members of $u$ have supremum one~\cite[Lemma~165.125]{Book}.
The flow is \emph{visible} if this supremum is attained, that is, if some
positive coefficient of some $\psi(u_i)$ has norm one, so that the flow moves a
residue; otherwise it is \emph{invisible}.
\item \emph{A fibre system along the flow.} The flat quotient is a tower of
Artin--Schreier substitutions. Following the lifted line through it, one
equation at a time, gives a single parameter for the line, the universal leaf
disc~\cite[Thm.~165.98]{Book}. From it comes a fibre system over
$k(t_0,\dots,t_{j-1})$ whose normalized last displacement has a coefficient of
norm one~\cite[Thm.~165.100]{Book}. One radius $\rho<1$ bounds the
displacement of all the ground entries, and $n-j$ integral series detect every
polynomial coefficient~\cite[Thm.~165.124]{Book}. This last step needs the
frame to descend with norm bound one; its proof is the longest section of the
chapter.
\item \emph{Visible case.} The kernels of truncated translations along the line
supply coordinates in which the last base coordinate
separates~\cite[Thm.~165.131]{Book}, and the tangent model descends to level
$j$ with norm-detecting fibres~\cite[Thm.~165.133]{Book}. This is a state
$\mathrm{St}(j)$.
\item \emph{Invisible case.} The flow moves no residue. On the framed algebra at
the start of the flow it gives formal flow data: the map that fixes the
original Taylor field and translates the new coordinate $b$ to
$b+H$~\cite[Thm.~165.128]{Book}. The pipeline of the exposition turns these
into curve data, a stable action, an arc, and finally a polynomial
family~\cite[Thm.~165.65 and proof of Thm.~165.134]{Book}.
\end{enumerate}

\paragraph{Terminal non-woundness.} The second is Theorem~167.69: at a top
level with $j=s<n$, every datum is unwound. It replaces the exposition's
sketch, which needs the repairs described above. There are two cases.
\begin{itemize}
\item If $e'>0$, a ground entry was removed from the frame. Its variable can be
moved by its full radius while a prescribed finite extension stays fixed. But a
pair of embeddings that agrees on the relation rows and satisfies the weighted
transition bounds can move it only by a strictly smaller
radius~\cite[Thm.~167.19]{Book}. Comparing the two gives the contradiction.
\item If $e'=0$, approximation by the Gauss coordinates of Chapter~166 gives
triangular transitions between two descriptions of the frame at every radius
above one. Woundness is what lets the proof reach radius one, with both the
matrix and its inverse integral~\cite[Thm.~167.48]{Book}. The reduction of the
frame then has a vertical coordinate, which a rank bound on Taylor expansions
excludes~\cite[Thm.~167.68]{Book}. The argument concerns the actual reduced
space, not a space isomorphic to it.
\end{itemize}

\paragraph{The descent.} The thirteen hypotheses are listed in
Table~\ref{tab:thirteen}.

\begin{table}[ht]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
&Hypothesis&Proved in~\cite{Book}\\
\midrule
$H_0$&an initial state $\mathrm{St}(n)$ exists&Thm.~140.8\\
$H_T$&top quotient coordinates exist&the identity (Ch.~169)\\
$H_S$&quotient coordinates normalize, with deck comparison&Thm.~164.25\\
$H_A$&flag frames extend to orthonormal ones&Thm.~16.1\\
$H_D$&frames enlarge to Frobenius-finite data&Thm.~13.1\\
$H_F$&wound at an invariant level $\Rightarrow$ finite origin fibre&Thm.~156.2\\
$H_I$&finite deck set $\Rightarrow$ invariant coordinates&Thm.~125.2\\
$H_{\rm fl}$&finite origin fibre $\Rightarrow$ flat coordinates&Thm.~158.1\\
$H_G$&unwound datum $\Rightarrow$ family&Thm.~165.44\\
$H_{\rm dk}$&top levels carry the deck properties&Thm.~159.8\\
$H_{\rm al}$&infinite deck set $\Rightarrow$ family&Thm.~165.58\\
$H_{\rm ax}$&wound flat level $j+1$ $\Rightarrow$ family or $\mathrm{St}(j)$&Thms.~165.133--134\\
$H_E$&at a top level with $j=s<n$ every datum is unwound&Thm.~167.69\\
\bottomrule
\end{tabular}
\caption{The thirteen hypotheses of the descent~\cite[Thm.~168.3]{Book} and
where the book proves them for a perfect auxiliary ground~\cite[proof of
Thm.~169.1]{Book}.}\label{tab:thirteen}
\end{table}

\begin{theorem}[{\cite[Thm.~168.3]{Book}}]\label{thm:descent}
If the thirteen hypotheses hold, every thick valuation of positive corank with
a normalized ground datum has a polynomial family.
\end{theorem}

\begin{proof}[Sketch]
Suppose there is no family. By $H_G$ every datum at every level is wound. By
$H_0$ there are states; let $j$ be the least level with a state
$\mathrm{St}(j)$, so $s\le j\le n$. Normalize top quotient coordinates twice
($H_T$, $H_S$); the result carries the deck properties ($H_{\rm dk}$). If
$j=s$, $H_E$ says that the datum at this level is unwound, a contradiction. So
$j>s$. An infinite deck set would give a family ($H_{\rm al}$), so the deck set
is finite. Passing to the invariant quotient ($H_I$) gives an invariant level.
Its datum is wound, so the fibre over the origin is finite ($H_F$). Passing to
the flat quotient ($H_{\rm fl}$) gives a flat level at $j=q+1$, again with a
wound datum. By $H_{\rm ax}$ there is a state $\mathrm{St}(q)$ with $q<j$,
against the minimality of $j$.
\end{proof}

One subtlety is in the order of the quotients. Normalizing the invariant
quotient needs the deck properties \emph{before} the quotient is taken. The
proof of Theorem~169.1 obtains them on the first top normalization, uses
$H_{\rm al}$ to make its deck set finite, and then carries the deck properties
to the original base of the invariant level, where $H_F$ needs
them~\cite[proof of Thm.~169.1]{Book}. The flat quotient needs no deck
hypothesis.

Theorem~\ref{thm:pf} follows by running the descent with the prime field as
auxiliary ground: $\F_p$ is perfect, so the perfect-ground versions of the
hypotheses apply, while $K$ remains finitely generated over the given
$F$-finite field $\kappa$. Passing back from the prime field to $\kappa$
changes neither $\theta$, $\Lambda$, $c_0$ nor the polynomial
basis~\cite[proof of Thm.~169.1]{Book}. Over a perfect field $k$, taking $\kappa=k$ gives a family that fixes
$k$ and is polynomial on a separating transcendence basis
(Theorem~\ref{thm:pfperfect}).

\subsection{The proof in the book}\label{sec:bookpf}

The exposition estimates that a human proof along this route, citing standard
material, would take 175 to 275 pages~\cite[\S8.10]{P1b}. The book's Parts I--VI,
pages 35--1562, contain it together with the stable charts of
\S\ref{sec:inputs}~\cite[Reader's Guide]{Book}. The route, by part:
\begin{description}
\item[Part I (Chs.~1--23).] The ambient field. Spherical completeness supplies a
point in every nested family of balls, the value group supplies the scale, and
independent residues leave room to extend isometries~\cite[Thm.~1.10]{Book}. If
the residues of units $z_i$ are algebraically independent, a polynomial in the
$z_i$ has norm equal to its largest coefficient norm~\cite[Lemma~1.3]{Book}.
Nearly orthogonal families let one estimate a sum by the sizes of its terms;
frames extend~\cite[Thm.~11.1]{Book}; changes of Taylor coordinates are realized
as maps of valued fields~\cite[Thm.~23.1]{Book}.
\item[Part II (Chs.~24--46).] Changing the ground field: a point is followed
through a product of Gauss charts, and a Henselian evaluation is transported so
that its monomials can still be read after a change of
ground~\cite[Thm.~35.30]{Book}. The thickness criterion is
Lemma~42.16; Chapter~46 collects the characteristic-zero inputs from
Temkin~\cite{Tem12,Tem18}.
\item[Part III (Chs.~47--67).] Finite words of coordinate moves, and a single word
that works on a whole family of points~\cite[Thm.~65.2, Thm.~67.12]{Book};
additive polynomials enter here.
\item[Part IV (Chs.~68--110).] Descent of charts and of the maps describing the
allowed coordinate changes to a finite free chart over a prescribed ground. At
corank zero one stable chart suffices~\cite[Thm.~92.3]{Book}. The chart steps
(ramification and exchange) are~\cite[Thm.~110.26]{Book}, and a chain of
exchanges with initial potential $n_0>0$ has at most $1+\lfloor\log_2n_0\rfloor$
steps~\cite[Thm.~110.22]{Book}, a bound attained for $p=2,3$~\cite[Prop.~110.23]{Book}.
\item[Part V (Chs.~111--137).] From stable charts to towers of ordinary blowups:
fibres, Artin--Schreier towers and quotient polydiscs; invariant
flattening~\cite[Thm.~125.3]{Book}, in the spirit of Raynaud and
Gruson~\cite{RG71}; and the
comparison of models across a wall.
\item[Part VI (Chs.~138--175).] The descent of \S\ref{sec:bookdescent}
(Chapters~138--169), with the examples of Chapter~169, and the stable charts of
\S\ref{sec:inputs} (Chapters~170--175).
\end{description}

\begin{remark}[A shorter route?]
By the critical-radius description, Theorem PF says that the type-4 phenomenon of
a valuation of positive corank with bounded derivations is always witnessed by an
approximate additive symmetry. The exposition notes that a substantially shorter
route may exist and that its authors know no direct argument for this
statement~\cite[Rem.~8.11]{P1b}. A direct proof would shorten the whole proof of
resolution considerably.
\end{remark}

\section{Frames, the link and stable ideals}\label{sec:frames}

This section and the next follow the exposition on varieties~\cite{P1a}. The
ground field $k$ is perfect of characteristic $p$; varieties are integral,
separated and of finite type over $k$. The exposition writes $\pi$ for the
boundary ideal; we write $\beta$, to keep $\pi$ for blowup maps.

Local uniformization gives, for each valuation, a model that is good near its
centre; resolution needs one model that is good everywhere. These two sections
explain how the expositions pass from the first to the second. The valuations
still to be treated are those centred on the boundary, and after rescaling they
form a compact space, the normalized link. A model is good at a point of the
link when the ideals that matter are controlled there, and compactness reduces
the problem to finitely many local models, which must then be joined. The
joining is done by a general patching theorem, which contains no algebraic
geometry (\S\ref{sec:patching}). The objects to which it is applied are
frames: varieties with a torus action, a boundary and a chain of formal flows.
The flows record the symmetries that every local model must respect. They are
exact coactions of formal groups, not the approximate flows of \S\ref{sec:pf};
the flow theorem enters the global argument only through the two inputs, local
uniformization and stable charts (\S\ref{sec:inputs}).

\subsection{The patching problem}

The valuations of $K$ centred on a variety $X$ form a quasi-compact space, the
Zariski--Riemann space, so finitely many local uniformizations cover all of them.
The difficulty is to make them agree: a blowup that is good for one valuation can
destroy what was achieved for another. Zariski solved this patching problem in
characteristic zero for surfaces and threefolds~\cite{Zar39,Zar44}, and
Abhyankar used his programme for surfaces and threefolds in positive
characteristic (\S\ref{sec:hard}). In higher dimension patching was the missing
half of Zariski's programme. The exposition describes its own
contribution as the patching step for property (R), defined
below~\cite[\S1.3]{P1a}.

The idea is to replace valuations one at a time by a compact space of seminorms,
the normalized link, on which a local condition (control) can be patched by a
topological argument. The local inputs are Theorem~\ref{thm:lu} and the stable
chart theorem (\S\ref{sec:inputs}).

\subsection{Models, normalized blowups and the link}

Normal varieties with function field $K$ are identified with sets of local
subrings of $K$, as in Zariski's theory of models~\cite[Lemma~2.1]{P1a}; all
morphisms between them are birational and induce the identity on $K$. For a
coherent ideal $J$ on a normal variety $X$, the \emph{normalized blowup}
$X_J=\Bl^\nu_JX$ is the normalization of $\Bl_JX$. It is normal, proper over $X$,
an isomorphism off $V(J)$, and $J\mathcal O_{X_J}$ is
invertible~\cite[Prop.~2.6]{P1a}.

Let $\beta$ be an invertible ideal on $X$ with $X\setminus V(\beta)$ regular: the
\emph{boundary}. Thuillier's space $X^\beth$~\cite{Thu07} consists of the real
seminorms $w$ on $X$, trivial on $k$: a point $x\in X$, the \emph{support} of
$w$, with a real absolute value on $\kappa(x)$, such that the map from the
spectrum of $\kappa(x)$ to $X$ extends to the spectrum of the valuation ring of
$w$; the image of the closed point is the \emph{centre} of $w$. For a coherent ideal $J$
generated near the centre by $f_1,\dots,f_m$, the ideal norm is
$|J|_w=\max_i|f_i|_w$. A normalized blowup of an ideal that is invertible off
$V(\beta)$ changes $X$ only over $V(\beta)$, so the relevant seminorms are those
centred in $V(\beta)$ that do not vanish on $\beta$. Rescaling such a seminorm
so that $|\beta|_w=e^{-1}$ gives the \emph{normalized link}
\[
L=\{w\in X^\beth:\ \text{centre in }V(\beta),\ |\beta|_w=e^{-1}\}.
\]
It meets every orbit of the rescaling action once, so it is the punctured tube of
$V(\beta)$ modulo rescaling~\cite[Prop.~2.7]{P1a}. It is compact Hausdorff and the
same for all normalized-blowup models; the norms of coherent ideals are
continuous on it; and two points of the tube with the same norms on all coherent
ideals cosupported in $\beta$ are equal~\cite[Thm.~2.8]{P1a}.

\begin{example}[The link of two coordinate axes; {\cite[Ex.~2.9]{P1a}}]\label{ex:link}
Let $X=\A^2=\operatorname{Spec}k[x,y]$ and $\beta=(xy)$. For $a\in[0,1]$ the
monomial seminorm
\[
w_a\Big(\sum c_{ij}x^iy^j\Big)=\max_{c_{ij}\neq0}e^{-(ai+(1-a)j)}
\]
has $|xy|_{w_a}=e^{-1}$. These points form a segment, the \emph{skeleton} of
$(\A^2,V(xy))$, and $w\mapsto(-\log|x|_w,-\log|y|_w)$ retracts the link onto it
(Figure~\ref{fig:link}). The midpoint $w_{1/2}$ is, up to scaling, the order of
vanishing at the origin. Points with $|y-cx|_w<|x|_w$ for some $c\in k^\times$
are centred at the origin and retract to $w_{1/2}$. At the end $a=1$, for each
$c\in k^\times$, there is a further segment of points monomial in $(x,y-c)$ with
$|x|=e^{-1}$ and $|y-c|=e^{-s}$, $s\in(0,\infty]$, centred at $(0,c)$; for
$s=\infty$ the seminorm vanishes on $y-c$: its support is the curve $y=c$, which
is not contained in the boundary. Every
point $w$ of the link satisfies $|g|_w\le|g|_{r(w)}$ for polynomials $g$, where
$r(w)$ is its retraction, with equality for monomials. For $g=x-y$ the inequality
is strict at the points with $|x-y|_w<|x|_w$: they see a direction that the
skeleton of this model does not.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\draw[very thick] (0,0) -- (8,0);
\fill (0,0) circle (2pt);
\fill (8,0) circle (2pt);
\fill (4,0) circle (2pt);
\node[below=4pt, align=center] at (0,0) {$a=0$\\ $|x|=1,\ |y|=e^{-1}$};
\node[below=4pt, align=center] at (8,0) {$a=1$\\ $|x|=e^{-1},\ |y|=1$};
\node[below=4pt] at (4,0) {$a=\tfrac12$};
\draw (4,0) -- (3.2,1.7);
\draw (4,0) -- (4,1.9);
\draw (4,0) -- (4.8,1.7);
\draw (3.2,1.7) -- (2.9,2.3);
\draw (3.2,1.7) -- (3.4,2.35);
\node[align=center] at (4,2.75) {points with $|y-cx|<|x|$ for some $c\in k^\times$};
\draw (8,0) -- (8.6,1.5);
\draw (8,0) -- (7.6,1.6);
\node[align=center] at (8.6,2.05) {points monomial in $(x,y-c)$};
\draw[-{Stealth[length=2mm]}, dashed] (2.85,1.2) to[bend right=25] node[left]{$r$} (3.8,0.12);
\end{tikzpicture}
\caption{A schematic picture of part of the normalized link of $(\A^2,V(xy))$:
the skeleton of monomial points $w_a$, branches at the midpoint and at an end, and
the retraction $r$.}\label{fig:link}
\end{figure}

\subsection{Log regularity and log Taylor maps}

A \emph{boundary section} at a point $x$ is a nonzero $m\in\mathcal O_{X,x}$
whose divisor is supported in the boundary. A point $x$ is \emph{log regular}, in
Kato's sense~\cite{Kat94} and in the Zariski topology, if there are a sharp
toric monoid $P$ and a map $a\mapsto e_a$ from $P$ to boundary sections such that
the boundary near $x$ is the zero set of $e_{a_0}$ for an interior $a_0$, the quotient of
$\mathcal O_{X,x}$ by the ideal $I_P$ generated by the $e_a$, $a\neq0$, is
regular, and $\dim\mathcal O_{X,x}=\dim\mathcal O_{X,x}/I_P+\operatorname{rk}P^{\mathrm{gp}}$~\cite[Def.~3.1]{P1a}.
It is a condition on the local ring, not on its completion. For example,
$f=xy+x^3+y^3$ is irreducible in $k[x,y]_{(x,y)}$, so $(\A^2,V(f))$ is not log
regular at the origin, although its completion is a pair of transverse
branches~\cite[Ex.~3.2]{P1a}; compare Example~\ref{ex:node}. A point is
\emph{snc} if it is regular and the boundary is defined by a product of part of a
regular system of parameters; for a log regular point this means $P\cong\N^r$. Log regular points are toric singularities, and
they are resolved by monomial ideals: there is a coherent ideal, monomial at every
point, whose normalized blowup is snc and changes nothing at the snc
points~\cite[Thm.~3.15]{P1a}, as in~\cite{KKMS,Kat94}.

At a log regular point with boundary coordinates $e_1,\dots,e_r$, parameters $y$
and residue coordinates $W$, the \emph{log Taylor map} $\tau$ is the formal
action of $\mathbb G_m^r\times\mathbb G_a^{c+d}$ in these coordinates:
$\tau(e_i)=e_i(1+X_i)$ and $\tau(y_j)=y_j+Y_j$~\cite[\S3]{P1a}. Boundary sections
are multiplied by unit series, and everything else is translated.

\subsection{Frames}\label{sec:framesdef}

Let a split torus $T$ act on the normal variety $X$. The weights of $T$ on $K$
span a lattice of rank $j(X)$, the \emph{torus rank}, and
$K=K^T(t_1,\dots,t_j)$ is purely transcendental over the invariant field, so
$\trdeg_kK=n(X)+j(X)$ with $n(X)=\trdeg_kK^T$, the \emph{effective
dimension}~\cite[Def.~2.2, Lemma~2.3]{P1a}. A \emph{formal flow of radius
$T_0\in K$} in $N$ variables is a coaction of the formal group law
\[
F_{T_0}(X,Y)_i=X_i+Y_i+\varepsilon_iT_0X_iY_i,\qquad \varepsilon_i\in\{0,1\},
\]
that is, a ring map $\tau\colon K\to K[[X]]$ with $(\tau\circ\tau)(f)=
\tau(f)(F_{T_0}(X,Y))$~\cite[Def.~4.1]{P1a}. For $T_0=1$ it is an action of the
formal group $\widehat{\mathbb G}_a^a\times\widehat{\mathbb G}_m^b$, for $T_0=0$
of $\widehat{\mathbb G}_a^N$, and in general of this formal group rescaled by
$T_0$.

\begin{definition}[Frames; {\cite[Def.~4.6]{P1a}}]\label{def:frame}
A \emph{frame} $A=(X,\beta,c)$ consists of a normal variety $X$ with an action of
a split torus $T$, a $T$-stable invertible ideal $\beta$ with $X\setminus V(\beta)$
regular, and a \emph{chain} $c$: a finite sequence of families of formal flows on
$K$, beginning with the torus flow, compatible with $\beta$, whose radii are
boundary sections, each family normalizing the later ones, and log submersive
where its radius is a unit. Its invariants are $n(A)$, $j(A)$ and a codimension
$\operatorname{cod}(A)$ (\S\ref{sec:codim}); its link is $L(A)$.
\end{definition}

\begin{example}[A ball flow; {\cite[Ex.~4.7]{P1a}}]\label{ex:ballflow}
Let $K=k(x,y,\mu)$, with $T=\mathbb G_m$ acting by weight $1$ on $\mu$ and $0$ on
$x,y$, $X=\A^3$ and $\beta=(x\mu)$; so $n=2$ and $j=1$. The \emph{ball flow of
radius $\mu$},
\[
p(x)=x(1+\mu X_1),\qquad p(y)=y+\mu X_2,\qquad p(\mu)=\mu,
\]
is a formal flow of radius $\mu$, multiplicative in the first variable and
additive in the second. With the torus flow it forms a chain: $p$ preserves
$(x\mu)$, $\mu$ is a boundary section, the torus rescales $\mu$ and so normalizes
$p$, and where $\mu$ is a unit the two together are log submersive. The flow
translates the point by amounts of size $|\mu|$: it is the formal ball of radius
$|\mu|$ around it.
\end{example}

The torus records directions that are already monomial, and the flows record
symmetries that the construction must respect. For the trivial torus and the
trivial chain, property (R) below amounts, up to a toroidal step, to log
resolution of the pair $(X,V(\beta))$.
Frames with nontrivial tori and chains appear inside the induction, through
cubes (adjoining variables with a torus) and ball families (adjoining flows of a
given radius)~\cite[\S\S6, 10]{P1a}.

\subsection{Stable ideals, Gauss points and level classes}

A coherent ideal $J$, equal to $\mathcal O$ off $V(\beta)$, is \emph{stable} if
every member of the chain maps $J_R$ into $\overline{J_R}[[X]]$ at every point
$R$; equivalently, its integral closure is invariant under the
chain~\cite[Def.~4.10]{P1a}. Products, sums, powers and integral closures of
stable ideals are stable, monomial ideals are stable, and normalized blowups of
stable ideals carry the chain along~\cite[Prop.~4.22, Thm.~4.21]{P1a}.

\paragraph{Gauss points.} Let $w$ be a point of the tube with centre $z$, and let
$\tau_l$ be the composite of the members of the chain at $z$ (a \emph{word}).
The coefficients of $\tau_l(f)$ have $w$-norm at most $1$, so $\tau_l(f)$
converges on the open unit polydisc over the completed residue field of $w$. The
\emph{Gauss point} $\eta_c(w)$ is the seminorm
\[
|f|_{\eta_c(w)}=\|\tau_l(f)\|_w=\max\{|g|_w:\ g\in\operatorname{Sat}_z(f)\},
\]
where $\operatorname{Sat}_z(f)$ is the smallest submodule containing $f$ and
preserved by the chain~\cite[Def.~4.14, Thm.~4.15]{P1a}. In Berkovich terms it
is the pull-back of the Gauss norm along the formal orbit map: the supremum of
the orbit of $w$ over the open unit polydisc~\cite[Rem.~4.16]{P1a}. It is fixed
by the chain, its centre is the generic translate of $z$, and
$\eta_c(\eta_c(w))=\eta_c(w)$.

Stable ideals cannot tell $w$ from its Gauss point: $|J|_w=|J|_{\eta_c(w)}$ for
stable $J$. Conversely, two link points have the same Gauss point if and only if
all stable ideals have the same norms at them~\cite[Thms.~4.17,
4.18]{P1a}. The fibres of $w\mapsto\eta_c(w)$ are the \emph{level classes};
they are compact.

\begin{example}[{\cite[Ex.~4.24(1)]{P1a}}]\label{ex:stable}
On $\A^2$ with trivial torus and $\beta=(x)$, let the chain consist of the one flow
$y\mapsto y+xY$, of radius $0$. Then $J=(x^2,y^2)$ is stable, since
$\tau(y^2)=y^2+2xyY+x^2Y^2$ and $xy$ lies in the integral closure
$(x,y)^2$ of $J$; it is preserved by the flow itself only in characteristic $2$.
The ideal $(y,x^2)$ is not stable, and its stable hull is $(x,y)$. For the
monomial point $w$ with $|x|=e^{-1}$, $|y|=e^{-a}$, the Gauss point is $w$ itself
if $a\le1$; for $a>1$ it is the monomial point $|x|=|y|=e^{-1}$, the supremum
over the disc $|y'-y|<|x|$ swept by the flow. So all the points with $a\ge1$ lie
in one level class.
\end{example}

\subsection{Control}\label{sec:control}

\begin{definition}[Control; {\cite[Def.~5.2]{P1a}}]\label{def:control}
Let $I,J$ be stable and $w$ a point of the tube. Then $I$ \emph{controls} $J$ at
$w$, written $I\rhd_wJ$, if the centre $R$ of $w$ on $X_I$ is log regular and
$\|\tau(f)\|_w\le|J|_w$ for every $f\in J\mathcal O_R$, where $\tau$ is a log
Taylor map at $R$. Two stable ideals are \emph{equivalent} at $w$ if each
controls the other.
\end{definition}

So $J$ is controlled if moving $w$ along the log coordinates of the centre does
not increase the norm of $J$. Equivalently, $|J|$ takes the same value at $w$ and
at its image under Thuillier's retraction of the tube of $R$ onto the skeleton of
$(X_I,\beta)$ at $R$~\cite[Prop.~5.6, Rem.~5.5]{P1a}. Roughly, $J$ is a monomial
along the boundary as far as $w$ can see. In Example~\ref{ex:link}, the identity
model does not control $(x-y)$ at the points above $w_{1/2}$. Control is implied
by principality: if $J\mathcal O_R$ is generated by boundary sections at a log
regular centre, then $I\rhd_wJ$; and if $I\rhd_wJ$, then $|J|_w=|m|_w$ for a
boundary section $m$~\cite[Prop.~5.8]{P1a}. Neither converse holds.

\begin{example}[{\cite[Ex.~5.9]{P1a}}]\label{ex:control}
Take $X=\A^2$ with trivial torus and chain, and $I=\mathcal O$.
\begin{enumerate}[label=(\alph*)]
\item Let $\beta=(x)$, $J=(x,y)$ and $w$ the monomial point $|x|=|y|=e^{-1}$. Then
$|J|_w=|x|_w$, but $\tau(y)=y+Y$ has Gauss norm $1>|J|_w$: the norm of $J$ is
that of a boundary section, and yet $J$ is not controlled.
\item Let $\beta=(xy)$ and $J=(x^2,y^2)$. Then $\tau(x^2)=x^2(1+X_1)^2$ and
$\tau(y^2)=y^2(1+X_2)^2$, so $\mathcal O$ controls $J$ at every point centred at
the origin, although $J$ is not principal there.
\item With $\beta=(xy)$ and $J=(x+y)+(x,y)^2$ there are two points with the same
centre, at one of which $\mathcal O$ controls $J$ and at the other not. Control is
a condition on the seminorm, not on the centre.
\end{enumerate}
\end{example}

The basic move turns control into principality. For stable $s$ and $J$ there is
a stable log refinement $s'=\operatorname{step}(s,J)$ which, over the log regular
locus of $X_s$, is the normalized blowup of the \emph{Taylor coefficient ideal}
of $J$ (generated by all coefficients of the $\tau(f)$, $f\in J$), and for which
$s\rhd_wJ$ holds exactly when the centre of $w$ on $X_s$ is log regular and $J$
is principal at the centre on $X_{s'}$~\cite[Prop.~5.10]{P1a}. Control is
transitive, and compatible with sums, products and powers~\cite[Lemma~5.7,
Prop.~5.12]{P1a}.

\subsection{Codimension}\label{sec:codim}

The chain moves the centre $z$ of a point along an orbit. Its
\emph{codimension} at $z$ is $\trdeg_kK$ minus the transcendence degree of the
field generated by the orbit of $z$, including the motion of the boundary through
the characters: the dimension of the log orbit of $z$, measured by transcendence
degree, subtracted from $\trdeg_kK$~\cite[Def.~5.15, Rem.~5.16]{P1a}. A frame
has codimension at most $m$ if this holds at every point. Always
$\operatorname{cod}(A)\le n(A)+j(A)$; codimension does not increase under normalized
blowups of stable ideals; and where some family of the chain has a unit radius,
the codimension is $0$ and every stable ideal is monomial~\cite[Prop.~5.18]{P1a}.
In codimension zero everything is controlled: if $\operatorname{cod}(A)=0$, every
stable $s$ controls every stable $J$ at every point with log regular centre, and
$J\mathcal O_R$ is a monomial ideal~\cite[Prop.~5.20]{P1a}. The codimension
depends on the model~\cite[Ex.~5.19]{P1a}.

\subsection{Property (R)}

\begin{definition}[Property (R); {\cite[Def.~5.21]{P1a}}]\label{def:R}
A frame $A$ has \emph{property (R)} if the following holds for all stable
$J,a,b,I_0$ and reals $0<x'<x$. Suppose every $w\in L(A)$ with $|a|_w\le x|b|_w$
has a neighbourhood on which $I_0$ controls $J$, $a$ and $b$. Then there is a
stable $I$ that controls $J$ at every point of $L(A)$ and is equivalent to $I_0$
near every $w\in L(A)$ with $|a|_w\le x'|b|_w$.
\end{definition}

For $a=b=I_0=\mathcal O$ and $x'=\frac14<x=\frac12$ the hypothesis is empty, and
(R) says: for every stable $J$ there is a stable $I$ controlling it on the whole
link. With $J=\mathcal O$, the centres on $X_I$ of all points of the link are log
regular. This is a resolution statement, up to the toroidal step. The relative
form, with a prescribed model kept near a smaller region, is what an induction
can carry.

\begin{theorem}[Theorem $\mathrm R_n$; {\cite[Thm.~1.6]{P1a}}]\label{thm:Rn}
Assume Theorem~\ref{thm:lu} for function fields of transcendence degree at most
$n$, and Theorem~SC. Then every frame $A$ over $k$ with $n(A)\le n$ has property
\textup{(R)}.
\end{theorem}

\section{Patching and the triple induction}\label{sec:patching}

This section assembles one model from local ones. The patching theorem reduces
the existence of a good model to eight properties of a patching system, most of
them local (Theorem~\ref{thm:patching}). The triple induction verifies them for
frames, by induction on effective dimension, codimension and torus rank. Four
mechanisms supply the properties: order reduction by a flow of critical radius,
closure frames, slicing, and the two inputs, local uniformization and stable
charts. The section ends with the passage from the conclusion of the induction
to resolution by one blowup over a perfect field.

\subsection{The patching theorem}

The patching theorem is ``pure topology and bookkeeping''~\cite[\S8]{P1a}: it
contains no algebraic geometry. It axiomatizes what the link carries. A
\emph{patching system}~\cite[Def.~8.1]{P1a} consists of compact Hausdorff spaces
$L_S$, indexed by finite sets $S$ of auxiliary variables, with projections; for
each $S$ a set of \emph{log functions} $L_S\to\R_{\le0}$, closed under sums,
maxima, positive rational multiples and pullback, containing $0$, $-1$ and a
coordinate for each variable; a set of \emph{models}; and for a model $s$ and a
log function $\lambda$ a set $\Sigma_s(\lambda)$ of points where $s$ \emph{sees}
$\lambda$. For frames, the spaces are links of cubes over the frame, the log
functions are logarithms of norms of stable ideals, the models are stable ideals,
and $s$ sees $\log|J|$ where $s$ controls $J$. Two models are equivalent where
each sees the other's log function. Differences of log functions are the
\emph{PL functions}, and a \emph{level class} is a set on which all log functions
are constant. A set has $k$ \emph{independent levels} if $k$ PL functions are
constant on it with values $c_1,\dots,c_k$ such that $1,c_1,\dots,c_k$ are
linearly independent over $\Q$.

The eight hypotheses are~\cite[Def.~8.3]{P1a}:
\begin{description}
\item[(P1) Gluing.] Models that see a PL function $\psi$ on $\{\psi\le y\}$ and
on $\{\psi\ge x\}$ and are equivalent on $\{x\le\psi\le y\}$ glue to one model.
\item[(P2) Slice gluing.] A model on a one-variable cube descends to its base along
the slices $\{\ell_v=\psi\}$.
\item[(P3) Rational rank.] At every point the values of all PL functions span a
$\Q$-space of dimension at most $D$.
\item[(P4) Local cube condition.] Near a level class, models on cubes can be
extended by auxiliary variables; this produces a transfer relation.
\item[(P5) Extension by a variable.] The transfer relation can be realized by a
model on a larger cube.
\item[(P6) Independent values.] Where a model sees $|S|+1$ log functions with
$\Q$-independent values, what it sees extends to a neighbourhood.
\item[(P7) Principalization of families.] Finitely many models can be refined
simultaneously to see a given function, staying equivalent where they were.
\item[(P8) Local charts.] For every point $w$ and log function $\lambda$, some
model sees $\lambda$ on a neighbourhood of the level class of $w$.
\end{description}

\begin{theorem}[Patching theorem; {\cite[Thm.~8.4]{P1a}}]\label{thm:patching}
Let a patching system satisfy \textup{(P1)--(P8)}. Let $\lambda,\alpha,\beta'$ be
log functions, $x'<x$ reals and $s_0$ a model that sees $\lambda$, $\alpha$ and
$\beta'$ on a neighbourhood of $\{\alpha-\beta'\le x\}$. Then some model sees
$\lambda$ everywhere and is equivalent to $s_0$ near $\{\alpha-\beta'\le x'\}$.
\end{theorem}

The proof is a descending induction on the number of independent levels, whose
depth is bounded by (P3): a set with $D$ or more independent levels is
empty~\cite[Lemma~8.5]{P1a}. Choosing a level outside the countable $\Q$-span
of the values already used adds an independent level. The induction runs through
four statements~\cite[Def.~8.10, Props.~8.11--8.14]{P1a}: \emph{Ext} (extend a
model given on the boundary of a cube to the cube), \emph{Join} (connect models
across a PL hypersurface), \emph{Fill} (fill a cube over a level class) and
\emph{Glob} (a global model on a set with $k$ independent levels). The exposition
offers a reading as an obstruction theory~\cite[Rem.~8.15]{P1a}. The level
classes are the fibres of the evaluation map to $\R^{\Phi}$, whose image carries a
rational piecewise linear structure of dimension at most $D-1$; for frames this
image is the set of Gauss points, a skeleton-like quotient of the link. Models
behave like sections of a sheaf of spaces, with equivalence as the path relation,
and a model on a cube is a family of models. Then Ext is the vanishing of a
homotopy group over sets with $k$ independent levels.

\begin{example}[Rational rank one; {\cite[Ex.~8.16]{P1a}}]
If $D=1$, every PL function takes rational values. Given $\psi$ and $x<y$, choose
an irrational $c$ between them. Then $\{\psi=c\}$ is empty, so by compactness the
set splits into the clopen pieces $\{\psi\le c-d\}$ and $\{\psi\ge c+d\}$, and
(P1) glues across an empty overlap. The cube machinery is vacuous, and the
theorem reduces to (P8), (P7) and gluing along clopen pieces. For frames $D=n+j$,
so $D=1$ means a normal curve with trivial torus, whose link is the finite set of
normalized discrete valuations at the points of $V(\beta)$, or a toric curve
such as the line with $\mathbb G_m$ acting with weight one and $\beta=(t)$, whose
link is one point.
\end{example}

\subsection{The triple induction}

A frame with $j$-dimensional torus has \emph{cubes}: frames obtained by adjoining
auxiliary variables with their own torus directions, so that the effective
dimension stays the same and the torus rank grows by the number of variables.
The cubes over a frame form a patching system, whose conclusion is property
(R)~\cite[Prop.~9.4, Lemma~9.5]{P1a}.

\begin{theorem}[Triple induction; {\cite[Thm.~9.2]{P1a}}]\label{thm:triple}
Suppose that every frame satisfies \textup{(P1)}, \textup{(P2)}, \textup{(P4)},
and \textup{(P3)} with $D=n+j$; that a frame of codimension at most $m$
satisfies \textup{(P7)} and \textup{(P5)} once all frames with the same $n$ and
codimension at most $m-1$ have \textup{(R)}; and that it satisfies \textup{(P8)}
and \textup{(P6)} once all frames with smaller $n$, or with the same $n$, smaller
$j$ and codimension at most $m$, have \textup{(R)}. Then every frame has
\textup{(R)}.
\end{theorem}

So the induction is on the effective dimension $n$, inside it on the codimension,
and inside that on the torus rank $j$. The hypotheses are supplied as
follows~\cite[\S15]{P1a}: gluing (P1), slicing (P2) and the rank bound (P3)
hold for all frames~\cite[Props.~9.6, 9.8, 9.18]{P1a}; (P7) and (P5) come from
order reduction; (P6) from closure frames; and (P8) and (P4) from the two inputs,
local uniformization and the stable chart theorem~\cite[\S\S13--14]{P1a}. The
rest of this section describes these mechanisms.

\subsection{Order reduction: a flow of critical radius}

Order reduction lowers the codimension. The exposition puts it this way: the
mechanism replaces the hypersurface of maximal contact by a flow of critical
radius~\cite[\S10]{P1a}.

Fix a stable $s$ and a point $w$ at which the centre on $X_s$ is log regular.
For a stable $J$ let $\mathrm{Dn}(J,n)(w)$ be the largest $w$-norm of a Taylor
coefficient of degree at most $n$ of the $\tau(f)$, $f\in J$, and
$\mathrm{Bs}(J,1)(w)$ the largest norm of all of them. Then $J$ has \emph{order
at most $\nu$} at $w$ if $\mathrm{Dn}(J,\nu)=\mathrm{Bs}(J,1)$, and the
\emph{critical radius} of order $\nu$ is
\[
\Gamma_\nu(w)=\max_{0\le n<\nu}\Big(\frac{\mathrm{Dn}(J,n)(w)}{\mathrm{Bs}(J,1)(w)}\Big)^{1/(\nu-n)}\in(0,1],
\]
a slope of the Newton polygon of the log Taylor expansion~\cite[Def.~10.1]{P1a}.
At a point where $J$ has order $\nu+1$, the critical radius is realized by stable
ideals. Adjoin a cube variable $T$ with $|T|$ equal to the critical radius, and
append to the chain the translation flow of radius $T$. The resulting
\emph{round frame} has codimension one less~\cite[Prop.~10.5]{P1a}. Resolving it
by (R) in lower codimension and extending to the cube makes the order drop;
induction on the order and slicing back give (P7)~\cite[Props.~10.8,
10.9]{P1a}. (P5) is the same mechanism, with the radius at which a given model
becomes the right one~\cite[Prop.~10.11]{P1a}.

\begin{example}[A critical radius; {\cite[Ex.~10.12]{P1a}}]\label{ex:critical}
Let $X=\A^2$, $p\neq2$, $\beta=(x)$, trivial torus and chain, $s=\mathcal O$, with
log Taylor map $\tau(x)=x(1+X)$, $\tau(y)=y+Y$, and $J=(f,x^4)$ with
$f=y^2-x^3$. At the monomial point $w_r$ with $|x|=e^{-1}$ and $|y|=r\in(0,1]$,
\[
\tau(f)=f+2yY+Y^2-x^3(3X+3X^2+X^3),
\]
so $\mathrm{Dn}(J,0)=\max(r^2,e^{-3})$, $\mathrm{Dn}(J,1)=\max(r,e^{-3})$ and
$\mathrm{Dn}(J,2)=\mathrm{Bs}(J,1)=1$. Thus $J$ has order at most $2$
everywhere, order at most $1$ only where $r=1$, and $\mathcal O$ controls $J$
only where $r=1$. The critical radius is
$\Gamma_2(w_r)=\max(r,e^{-3/2})$: the radius above which the term $Y^2$ dominates
in $\max(|f|,r\varrho,\varrho^2)$. In characteristic zero the hypersurface
$\{y=0\}$, where $\partial_yf$ vanishes, would be a hypersurface of maximal
contact. Here the translation $y\mapsto y+TY$ with $|T|=\Gamma_2$ plays its part,
and it makes sense in every characteristic.
\end{example}

\subsection{The classical obstructions, revisited}\label{sec:revisited}

Section~\ref{sec:hard} described three ways in which Hironaka's
characteristic-zero induction breaks down in characteristic $p$. It is worth
asking what becomes of each in the new proof. The comparison in this subsection
is ours, not the expositions'.

\paragraph{Derivatives forget $p$-th powers.} For the cusp $y^2+x^3$ in
characteristic $2$, the derivative $\partial_y$ vanishes identically. The new
proof never differentiates with respect to a single coordinate to find a
smooth hypersurface. It measures an ideal by its \emph{log Taylor expansion}
along all coordinates of a chart at a point $w$ of the Thuillier space, and by
the function $r\mapsto\mathrm{Bs}(J,r)(w)$ that records how large the ideal is
on the polydisc of radius $r$ about $w$. The Taylor expansion is a ring map, so
$p$-th powers cause no loss there: in the expansion of
$f(x+X,y+Y)=(y+Y)^2+(x+X)^3$ the term $Y^2$ keeps its coefficient $1$, although
$\partial_y$ kills it. Higher derivatives in the sense of Hasse and Schmidt are
the coefficients of this expansion.

\paragraph{No hypersurface of maximal contact.} In Narasimhan's example the top
locus is a monomial curve of embedding dimension four, contained in no smooth
hypersurface. The new order reduction does not look for one. At each point $w$
where a stable ideal has order $\nu+1$, it reads off the critical radius
$\Gamma_\nu(w)$, the radius above which the terms of degree $\nu$ dominate: a
slope of a Newton polygon, defined at every point whatever the shape of the
top locus. A new variable $T$ with $|T|$ equal to the critical radius, and the
translation flow of radius $T$ added to the chain, give a frame of
codimension one less~\cite[\S10]{P1a}. The flow plays the part of the
hypersurface: it is a direction along which the order can be lowered. But it is
attached to a point of the Thuillier space, not to a subvariety, so the global
position of the top locus does not matter. Global consistency is the business
of the patching theorem (Theorem~\ref{thm:patching}). Narasimhan's
example therefore says nothing against this route: what it rules out, a smooth
hypersurface containing the top locus, is never used.

\paragraph{Invariants that increase.} Moh's examples and Hauser's kangaroo
points concern a secondary invariant: the order of a coefficient ideal on a
hypersurface of maximal contact, which can increase under a permissible
blowup. The new proof has no such invariant. Its global induction is on the
effective dimension of frames, inside it on the codimension and inside that on
the torus rank (Theorem~\ref{thm:triple}). Within order reduction there is a
further induction on the order of stable ideals, and the order is lowered by a
construction that uses property (R) in lower codimension, the round frame, not
by watching an invariant along a sequence of blowups. In local uniformization
the measures of progress are attached to the valuation: the quality of an
approximation to the terminal element and the potential of a chain of
exchanges. The latter decreases fast: a chain of exchanges of initial potential
$n_0>0$ has at most $1+\lfloor\log_2n_0\rfloor$ steps~\cite[Thm.~110.22]{Book}.
The difficulty that Moh's examples display has not disappeared. It has moved
into the one-variable step, where the defect enters (\S\ref{sec:defect}), and
into the flow theorem.

\subsection{Closure frames and weighted blowups}

(P6) lowers $n+j$~\cite[\S11]{P1a}. Its mechanism is the anticontinuity of
reduction: the set of link points whose centre lies in a closed subset of a model
is open. Control is not a condition on the centre, but after a preliminary
modification it is certified by principality at an snc centre, which is. The
closure $Z$ of the boundary stratum through such a centre is invariant under the
chain, and it carries a frame of its own, the \emph{closure frame}, whose
invariant $n+j$ is smaller by the codimension of $Z$ and whose codimension is
smaller by the number of non-boundary parameters cut out~\cite[Thms.~11.6,
11.9]{P1a}. This is where the torus rank drops in the triple induction. The
resolution of the closure frame is lifted to the ambient variety by a weighted
blowup, after which the strict transform of $Z$ is a transverse
cut~\cite[Thm.~11.12]{P1a}. Neither local uniformization nor the stable chart
theorem is used here.

\begin{example}[The cusp as a closure; {\cite[Ex.~11.18]{P1a}}]
Let $X=\A^2$, $\beta=(x)$, trivial torus and chain, $f=y^2-x^3$ and $Z=V(f)$, in
any characteristic. Off $V(x)$ the cusp is smooth and $f$ is a coordinate. The
normalization of $Z$ is $\operatorname{Spec}k[t]$ with $x=t^2$, $y=t^3$, and the
boundary $(t^2)$ is already snc there. The exposition's
construction starts from $J_0=(x^2,xy,y^2)$. In the chart $y=xy_1$ of the blowup of the origin, $J_0=(x^2)$
and $f=x^2(y_1^2-x)$. The blowup of a suitable ideal built from $J_0$ and $f$ then
makes the strict transform regular and transverse to the boundary.
\end{example}

Along the way, (R) for a frame yields a stable snc model: a stable $a$ with $X_a$
snc and a given stable $J$ principal~\cite[Thm.~11.19]{P1a}. The exposition
expects this form to be used for weak factorization and semistable reduction.

\subsection{Slicing and torification}

(P2) descends a model from a one-variable cube to its base. A \emph{wall} is a set
$\{|\mu|^M|b|=|a|\}$ in the link of the cube, the graph of $\psi/M$ in the annulus
bundle over the base~\cite[Def.~9.9]{P1a}. A model on the cube is cut along a
wall and its quotient by the torus of the cube is taken. For the quotient to be a
model one first makes the cube model \emph{torific}, generated in each weight
modulo $M$ by elements of single weight~\cite[Def.~9.11, Prop.~9.13]{P1a}. The
invariant ring at a wall point can be singular even when the wall point is log
regular, as in an example where it is an $A_1$
singularity~\cite[Ex.~9.19]{P1a}. This is where the cube torus and torification,
an idea from weak factorization in characteristic zero~\cite{AKMW02}, enter.

\subsection{The two inputs}\label{sec:inputs}

Local uniformization is applied only to the invariant field $K^T$, in
transcendence degree at most $n(A)$; the rest of the field is a Gauss extension,
along which local monomialization ascends~\cite[Prop.~12.3]{P1a}. The second
input concerns charts preserved by the flows of the chain. It is formulated over
the Hahn field $\Omega=\kappa((t^{\R}))$, with $\kappa$ algebraically closed of
infinite transcendence degree over $k$, where formal group actions at a point
become automorphisms of $\Omega$~\cite[Def.~12.4, Prop.~12.9]{P1a}.

\begin{theorem}[Theorem SC, in words; {\cite[\S12.2]{P1a}}, {\cite[Thm.~175.59]{Book}}]\label{thm:sc}
Consider a point of $\Omega$ invariant under finitely many formal group actions,
among them the torus of the frame, given with finitely many coordinate
translations, an affine model and a finite set of functions. After a Gauss
extension by finitely many new variables $u_b$ of suitable radii $c_b<1$, there
is a monomial chart on a modification of the affine model with monomial
denominators which is invariant under all the actions and under the tori of the
new variables. In it the given functions are monomials, and each coordinate
translation, rescaled by its variable $u_b$, is integral and visible, unless its
radius was cut off by a prescribed cap. Up to an arbitrary factor $\gamma>1$, the
radius $c_b$ is the exact radius at which the translation stops fixing the point.
\end{theorem}

The exposition on varieties states Theorem SC precisely and does not prove
it~\cite[Rem.~12.6]{P1a}. The book proves it in Chapters~170--175, which close
Part~VI. It passes from the action to a chart through an inverse
pair of changes of coordinates~\cite[Thm.~175.52]{Book}; the version over a
perfect ground, with charts adapted to ordinary axes,
is~\cite[Thm.~175.59]{Book}, and the $F$-finite version is
\cite[Cor.~175.53]{Book}. The hypothesis on the base field
in Theorem SC is an instance of local uniformization~\cite[Rem.~12.6(3)]{P1a}.

\paragraph{What the book's statement adds.} The book's form of Theorem SC makes
each clause quantitative~\cite[Thm.~175.59]{Book}. The field is $K=K_0(T)$ for
a finitely generated $K_0$ with local monomialization at every embedding, and
the point is a finite tuple $a$ of Gauss elements over $K$. The automorphisms
are given only with their group law up to uniform nearness, and they include,
for each $T_i$, a torus multiplying $T_i$ by $1+a_d$. The output consists of
Gauss variables $u$ with radii $c_i\in(0,1)$ and a monomial chart $C$ of
$K(u)$ with monomial denominators over $A[u]$. Every given automorphism
extends, fixing $u$, to one that preserves the henselization of $C.R[a]$ and
multiplies each boundary parameter of $C$ by a unit of it. This is the sense of
\emph{stable}. For every translation $\tau_l$ and every extension $\tau'_l$ to
$K(u)$ fixing $u$, the rescaled coefficients
\[
u_{j(l)}^e\,[X^e]\,\tau'_l(f)\qquad\text{and}\qquad
u_{j(l)}^e\,[X^e]\,\tau'_l(x_i)/x_i
\]
lie in $C.R$ for all $e\ge0$, $f\in C.R$ and boundary parameters $x_i$. Some
of them has norm one in positive degree unless the radius was cut off by its
cap, and, for the given factor $g>1$ (the $\gamma$ above), the radius
$c_{j(l)}$ is below $tg$ whenever $\tau_l$ fails the
coefficient bound at $t$. So the chart sees each translation at its critical
radius, up to the factor $g$, with integral coefficients.

\paragraph{How the book proves it.} Chapters~170--175 build the chart from the
flows of \S\ref{sec:pf}, in six steps~\cite[Chs.~170--175]{Book}.
\begin{enumerate}[label=(\arabic*)]
\item Chapter~170 replaces the trivially valued ground of the flow theorem by a
valued one: an approximate flow over valued constants, with strict
approximation.
\item Chapter~171 makes the flow move points. A power-series motion carries a
point of $\Omega$ to a nearby point, two moves compose, and monomialization
and additivity hold on the complete image.
\item Chapter~172 extends families of automorphisms to the field pushed by a
move, with uniform group laws.
\item Chapter~173 lifts moves that are close to each other.
\item Chapter~174 treats corank zero. There one stable chart keeps the old
axes, and the field need not be enlarged.
\item Chapter~175 treats positive corank. A first translation that distinguishes
two points passes to a pushed valuation of smaller corank. The construction
then returns to the original ground with the prescribed monomial denominators,
stable actions on the henselization, and the scaled translation estimates on
every axis. The inverse pair of Theorem~175.52 gives changes of coordinates
that are exact inverses on the closed unit polydisc, with a common degree
bound for all the given families. Corollary~175.53 removes the auxiliary
hypotheses, so that the conclusions hold over every ground of finite
$p$-degree.
\end{enumerate}
Stability is the property the patching needs. A chart that is merely monomial
for the point need not be preserved by the symmetries of the Gauss point, and
then the local models chosen near different level classes cannot be compared.
A stable chart is preserved, on the henselization, by all of them at once.

\begin{example}[Corank one; {\cite[Ex.~12.7]{P1a}}]
Let $K=k(x,y)$ inside $\Omega$, with $x=t$ and $y=\sum_mt^{q_m}$,
$q_m=1-1/\ell_m$, as in Example~\ref{ex:hidden}. Take the translation along $y$.
Its radius is $|x|$: the infimum of the radii $|x|^{q_m}$ of the nested discs
around $y$, attained by none of them. The key polynomials of the point are $y$,
$y^{\ell_1}-x^{\ell_1-1}$, and so on, with $|P_m/\partial_yP_m|=|x|^{q_{m+1}}$
decreasing to $|x|$. Theorem SC asks for a new variable $u$ of radius between
$|x|$ and $\gamma|x|$; integrality comes from choosing the level $m$ with
$|x|^{q_{m+1}}$ below that radius.
\end{example}

Near a single level class, (P8) is proved from these inputs, and on cubes over it
(P4)~\cite[\S\S13--14]{P1a}. This is the only place where the flows of the chain
are essential: they record the symmetries of the Gauss point that any local model
near its level class must respect~\cite[\S1.4]{P1a}.

\subsection{From property (R) to one blowup}\label{sec:oneblowupperfect}

For the trivial frame of a pair $(X,\beta)$, with trivial torus and chain, only
the absolute case of (R) is needed. It gives a coherent $I$, cosupported in
$\beta$, such that the centre on $X_I$ of every link point is log regular. Every
point of $V(\beta\mathcal O_{X_I})$ is such a centre, so $X_I$ is log regular, and
toric resolution by a monomial ideal finishes~\cite[Prop.~16.1]{P1a}. In
Thuillier's space: the reduction map of $X_I$ sends the whole punctured tube into
the log regular locus.

\begin{theorem}[Theorem L; {\cite[Thm.~1.2]{P1a}}]\label{thm:L}
Assume Theorem~\ref{thm:lu} in transcendence degree at most $\dim X_0$, and
Theorem SC. Let $X_0$ be a variety over the perfect field $k$, $\nu\colon\widetilde
X_0\to X_0$ its normalization, and $I_0$ an ideal sheaf with $\Sing
X_0\subseteq V(I_0)\neq X_0$. There is a coherent ideal $J$ on $\widetilde X_0$,
equal to $\mathcal O$ wherever $I_0\mathcal O$ is, such that
$Y=\Bl^\nu_J\widetilde X_0$ is regular, $I_0\mathcal O_Y$ is invertible, and $Y$ is
snc for $I_0\mathcal O_Y$.
\end{theorem}

To get there, normalize, take the normalized blowup of $I_0$, and apply
Theorem~\ref{thm:Rn} to its trivial frame~\cite[Lemma~16.2, proof of
Thm.~1.2]{P1a}. A regular normalized blowup of the normalization is an honest
blowup of $X_0$. Three standard facts give this~\cite[Lemma~16.3]{P1a}: blowing
up an ideal that is a module over the normalization is the same on $X_0$ and on
$\widetilde X_0$ (the conductor); $\Bl_{J^d}=\Bl^\nu_J$ for large $d$ on a normal
variety (Rees); and $\Bl_{PQ}=\Bl_Q$ when $P$ becomes invertible on $\Bl_Q$.
Hence for $s,d\gg0$ the ideal
\[
\mathfrak a=\nu_*\big((I_0\mathcal O_{\widetilde X_0})^sJ^d\big)
\]
is an ideal of $\mathcal O_{X_0}$ with $V(\mathfrak a)\subseteq V(I_0)$, and
$\Bl_{\mathfrak a}X_0\cong Y$~\cite[Prop.~16.4]{P1a}. This gives resolution by
one blowup, with centre exactly $\Sing X_0$, principalization of an ideal by one
blowup, and embedded resolution by one blowup~\cite[Thms.~1.1,
1.3--1.5]{P1a}. For embedded resolution each component of the subvariety is
resolved intrinsically, by (R) for the frame on its normalization, and lifted by a
weighted blowup that makes the strict transform a transverse
cut~\cite[\S17]{P1a}.

The centres are not reduced in general: each theorem produces a single blowup,
not a sequence of blowups in smooth centres.

\begin{example}[{\cite[Ex.~16.6]{P1a}}]\label{ex:An}
(1) Let $X=\operatorname{Spec}k[x,y,z]/(xy-z^{n+1})$ with $n\ge3$, and
$I_0=\mathfrak m$. The blowup $X_1=\Bl_{\mathfrak m}X$ is already normal. In the
chart $x=zx'$, $y=zy'$ it is $x'y'=z^{n-1}$, with boundary $V(z)=V(x'y')$: log
regular but not snc at the origin of the chart, and snc elsewhere. So one may take
$I=\mathcal O$, and the toric step does the rest; the minimal subdivision of the
cone gives the minimal resolution, whose exceptional locus is a chain of $n$
smooth rational curves.

(2) For the plane cusp $f=y^2-x^3$ and $I_0=(f)$, the pair $(\A^2,V(f))$ is not log
regular at the origin, so a nontrivial $I$ is needed; the three point blowups of
the classical resolution give one, with total transform $2E_1+3E_2+6E_3+C'$. The
resulting centre $\mathfrak a$ is supported on the whole curve $V(f)$, although
the blowup modifies only the origin.
\end{example}

\section{Resolution over $F$-finite fields}\label{sec:ffinite}

A field $k$ of characteristic $p$ is \emph{$F$-finite} if $[k:k^p]<\infty$; its
$p$-degree is $\delta=\log_p[k:k^p]$. Function fields over $F$-finite fields are
$F$-finite, and residue fields of points of varieties over them are too. This
section follows the exposition on $F$-finite fields~\cite{P2b}, which is written
as a list of changes against the expositions on perfect
fields~\cite{P1a,P1b}, and the book, which proves $\mathrm{PF}_F$ and
$\mathrm{SC}_F$ in Parts~I--VI and treats Sections~9--15 of the exposition in
Chapter~185~\cite[App.~D]{Book}.

Over a perfect field the argument uses coordinates relative to the ground:
differentials, derivations and Taylor maps are taken over $k$. Over an
imperfect field this is the wrong notion. Regular points need not be smooth,
residue fields can be inseparable over $k$, and derivations over $k$ miss
directions that the absolute Frobenius sees. Three changes repair this. The
coordinates become absolute, built from $p$-bases of the fields themselves;
local uniformization is proved only for thick valuations, and a separate
argument, frames return, reduces the patching to frames at whose points charts
are available; and in the induction on
transcendence degree the ground field is allowed to move, because the
completion of a valued field need not contain a coefficient field containing
$k$. This section explains the three changes and why each is needed.

\subsection{The theorem}

For a closed subset $D$ of a scheme $X$ of finite type over $k$, $D$ is \emph{snc
at} $x\in X$ if $\mathcal O_{X,x}$ is regular with a regular system of parameters
$z_1,\dots,z_m$ and a subset $S\subseteq\{1,\dots,m\}$ such that a generization
$x'$ of $x$ lies outside $D$ exactly when $\prod_{i\in S}z_i$ is a unit at $x'$.
Here $x\notin D$ is allowed, with $S=\emptyset$. Let $G_D$ be the set of these
points; it contains $\Reg X\setminus D$.

\begin{theorem}[Log resolution by one blowup; {\cite[Thm.~1.1]{P2b}}, {\cite[Thm.~185.1]{Book}}]\label{thm:lf}
Let $k$ be $F$-finite, $X$ an integral scheme separated and of finite type over
$k$, and $D\subsetneq X$ closed. Then $\Reg X\setminus D$ and $G_D$ are open, and
there is a blowup $\pi\colon W=\Bl_{\mathfrak a}X\to X$ with
$V(\mathfrak a)\subseteq D\cup\Sing X$ such that $W$ is integral and regular,
$\pi$ is proper, and $\pi^{-1}(D\cup\Sing X)$ is a strict normal crossings
divisor. Moreover $\pi$ is an isomorphism over an open $V\subseteq X$ if and only
if $V\subseteq G_D$, and $G_D$ is the open set where $\mathfrak a$ is invertible.
\end{theorem}

For a reduced scheme separated and of finite type over $k$, not necessarily
integral, there is a single blowup with centre in $\Sing X$ whose source is
regular, which is an isomorphism over $\Reg X$, and whose exceptional set is a
strict normal crossings divisor~\cite[Thm.~1.2]{P2b}. The centre $\mathfrak a$ is
not reduced in general. For $D=\emptyset$ one gets
$V(\mathfrak a)=\Sing X$~\cite[Rem.~10.9]{P2b}.

Over a perfect field, Theorem~\ref{thm:lf} with $D=\emptyset$ contains the log
resolution and one-blowup theorems of \S\ref{sec:oneblowupperfect} clause by
clause. So these hold over perfect fields assuming only the $F$-finite inputs
$\mathrm{PF}_F$ and $\mathrm{SC}_F$, without Theorem~SC~\cite[\S1.3,
Rem.~10.9]{P2b}. The other theorems of the perfect case (Theorem~L,
principalization, embedded resolution and Theorem~$\mathrm R_n$) are not
consequences: the frames of the $F$-finite theory are not known to contain those
of the perfect one.

\subsection{Regular is not smooth}

Over an imperfect field, regularity is absolute and differs from smoothness, and
the residue fields of closed points may be inseparable over the ground. Both
already happen on curves.

\begin{example}[{\cite[Ex.~2.12]{P2b}}]\label{ex:regnotsmooth}
Let $k=\F_p(s)$, so $\delta=1$.
\begin{enumerate}[label=(\alph*)]
\item On the affine line, the closed point $P\colon x^p=s$ has residue field
$k(s^{1/p})$, purely inseparable over $k$. A relative chart that made $P$ a
coordinate divisor would make $P$ smooth over $k$, so the relative residue
coordinates of the perfect case fail at $P$.
\item Let $p$ be odd and $X=\operatorname{Spec}A$ with
$A=k[x,y]/(y^2-x^p+s)$, the curve of Example~\ref{ex:regular}, which is regular
at $P$. In fact it is regular everywhere. Since $s=x^p-y^2$, the field $k=k^p[s]$ lies in
$A^p[x,y]$, so $A=A^p[x,y]$: the ring is generated over its $p$-th powers by $x$
and $y$. The $p^2$ monomials $x^iy^j$, $0\le i,j<p$, therefore span $A$ over
$A^p$, and they are a basis of the fraction field over its $p$-th powers, which has
degree $p^2$. So $A$ is free over $A^p$, and Kunz's theorem~\cite{Kun69} gives
that $A$ is regular; this is the case of empty boundary
of~\cite[Thm.~2.7(a)]{P2b}. But the relative Jacobian
$(\partial_x,\partial_y)(y^2-x^p+s)=(0,2y)$ vanishes at $P=(y,x^p-s)$, so $X$ is
not smooth over $k$ at $P$. The absolute Jacobian, with a column for the
derivation $\partial_s$ of the coefficients, is $(0,2y,1)$, of full rank.
\end{enumerate}
\end{example}

The exposition therefore uses \emph{absolute} coordinates, which count a
$p$-basis instead of a transcendence basis. A finite family $\tau$ in a field $K$
is a \emph{$p$-basis} if its monomials $\tau^I$, $I\in\{0,\dots,p-1\}^N$, form a
basis of $K$ over $K^p$; for a function field, $N=\trdeg_kK+\delta$. Since $K$ is
formally \'etale over $\F_p(\tau)$, a ring homomorphism $K\to K[[X]]$ with
constant term the identity is determined by the images of $\tau$, and every choice
of images occurs~\cite[Lemma~2.2]{P2b}. This replaces the \'etale charts of the
perfect case everywhere. Log coordinates at a point $x$ consist of boundary
monomials, parameters and lifts $W$ of a $p$-basis of $\kappa(x)$, with
$r+c+d=\trdeg_kK+\delta$~\cite[Def.~2.4]{P2b}. A finitely generated subalgebra
generated over its $p$-th powers by such coordinates (a \emph{log chart ring}) is
normal with log regular local rings, by a log version of Kunz's
criterion~\cite[Def.~2.6, Thm.~2.7]{P2b}. In Example~\ref{ex:regnotsmooth}(b)
with boundary $(y)$, the point $P$ has log coordinates $(y;\ ;x)$ and is snc.

Flows are now only ring homomorphisms, and they may move the constants. At $P$ the
log Taylor map along $(y;\ ;x)$ is $\tau(y)=y(1+X_1)$, $\tau(x)=x+X_2$, and hence
\[
\tau(s)=\tau(x^p-y^2)=s+X_2^p-y^2(2X_1+X_1^2).
\]
With these notions, and with one new axiom for chains, most of the frame theory
of \S\S\ref{sec:frames}--\ref{sec:patching} holds with the same
proofs~\cite[\S\S3--4]{P2b}. The exceptions are at points where a member of the
chain has unit radius: there the codimension can be negative, and the
codimension-zero statements need new proofs~\cite[Prop.~3.7]{P2b}. The
torification steps are rewritten with log chart rings~\cite[Prop.~4.6]{P2b}.

\subsection{Thick valuations}\label{sec:thickness}

\begin{definition}[Thickness; {\cite[Def.~6.1]{P2b}}]\label{def:thick}
A real valued field $(L,v)$ of characteristic $p$ with $[L:L^p]<\infty$ is
\emph{thick} if for every finite family $b_1,\dots,b_m$ of elements of $L$ that
are linearly independent over $L^p$ there is $c>0$ with
\[
c\,v(a_i)^p\ \le\ v\Big(\sum_jb_ja_j^p\Big)\qquad\text{for all }a\in L^m\text{ and all }i.
\]
\end{definition}

In words: on every finite-dimensional $L^p$-subspace of $L$ the valuation is
equivalent to the maximum norm in a basis. The following are
equivalent~\cite[Prop.~6.2, Thm.~6.3]{P2b}: $L$ is thick; a $p$-basis of $L$ is a
$p$-basis of its completion; the completion is separable over $L$; every
derivation of $L$ is bounded. So over a perfect ground, a valued function field
is thick exactly when its derivations are bounded, the second case of the
dichotomy of \S\ref{sec:dichotomy}. Example~\ref{ex:nonthick} is a valuation that
is not thick. The exposition's own example is a transcendental power series: for
$f\in x\F_p[[x]]$ transcendental over $\F_p(x)$, the valuation of $L=k(x,y)$
induced by $y\mapsto f$ has completion $k((x))$, of $p$-degree $1+\delta$, while
$L$ has $p$-degree $2+\delta$~\cite[Ex.~6.4]{P2b}.

Thickness comes from symmetry. A valuation $\eta$ of $K$ is \emph{invariant under
an \'etale ball} of radius $r$ if, for the flow $q$ that translates or rescales
the elements of a $p$-basis by independent variables,
$|\mathrm{coeff}_d\,q(f)|_\eta\,r^{|d|}\le|f|_\eta$ for all $f$ and
$d$~\cite[Def.~3.9]{P2b}. Such a valuation is thick, and its Gauss extensions to
purely transcendental extensions are again invariant under an \'etale
ball~\cite[Thm.~6.5]{P2b}: the bound on the Taylor coefficients bounds the dual
derivations. For thick valuations a \emph{Chevalley estimate} holds: on a ring
$p$-spanned by a $p$-basis, elements of small norm lie in high powers of the
maximal ideal, and the adic completion embeds into the valued
completion~\cite[Lemma~6.6]{P2b}.

\subsection{Frames return}\label{sec:return}

The chart input of the induction, local uniformization, is proved over an
$F$-finite field only for thick valuations. Over a perfect field the frame
theory finds charts at every point of the link (\S\ref{sec:inputs}). Over an
$F$-finite field it finds them only at points of \emph{admissible} frames, whose
Gauss points are valuations invariant under an \'etale
ball~\cite[Def.~3.9]{P2b}. Frames return restores what the induction needs.

\begin{theorem}[Frames return; {\cite[Thm.~1.4]{P2b}}]\label{thm:return}
Let $A$ be a frame over $k$ and $m\ge\operatorname{cod}(A)$. Suppose that every
admissible frame $B$ over $k$ with $n(B)=n(A)$, $j(B)=j(A)+1$ and
$\operatorname{cod}(B)\le m$ has property \textup{(R)} on every irrational wall.
Then $A$ has property \textup{(R)}.
\end{theorem}

Here an \emph{irrational wall} of $B$ is a set
$\{w\in L(B):\log|a_0|_w-\log|b_0|_w=x_0\}$ with $a_0,b_0$ stable and
$x_0\notin\Q$. The theorem is unconditional, and $A$ need not be admissible. Its
key is the \emph{absolute Jacobian ideal}
\[
\operatorname{Jac}=\operatorname{Fitt}_{\trdeg_kK+\delta}\big(\Omega_{X/\F_p}\big),
\]
computed on a chart $k[\theta]$ from the matrix of partial derivatives of the
relations together with the derivatives of their coefficients along a $p$-basis
of $k$. It cuts out the singular locus (Jacobian criterion), and it is preserved
by every flow: a flow on a local ring extends to an automorphism of a power series
ring over it, absolute differentials are compatible with this extension, and
Fitting ideals commute with base change~\cite[Prop.~5.2]{P2b}. The relative ideal
$\operatorname{Fitt}(\Omega_{X/k})$, which cuts out the non-smooth locus, is
preserved only by $k$-linear flows. In Example~\ref{ex:regnotsmooth}(b) the
absolute Jacobian ideal is the unit ideal, while the relative one is $(y)$; the
flow $x\mapsto x$, $y\mapsto y+X$ preserves the local ring at $P$ but not
$(y)$~\cite[Rem.~5.3]{P2b}.

The construction~\cite[\S5]{P2b}: adjoin a cube variable $\lambda$, restrict to
the stable region $|\lambda|\le|\operatorname{Jac}|^2|\beta|^M$, and append to the
chain the \emph{null flow}, the translation of radius $\lambda$ along a $p$-basis
of $K$ made of chart coordinates and of a $p$-basis of $k$. The bound on $\lambda$
is used twice. It makes the null flow adapted to the charts, and it makes the
null flow preserve every ideal containing $\beta^{M-1}$, so that the problem on
$A$ is a problem on the new frame. The Gauss points of this \emph{null frame} are
valuations invariant under an \'etale ball, so the null frame is
admissible~\cite[Cor.~5.9, Prop.~5.10]{P2b}. Property (R) on one irrational wall
$\{\log|\lambda|=\ell\}$ of the null frame spreads, by compactness of the link,
to a band around the wall, hence to a nearby rational slice, and slicing carries
it down to $A$ (Figure~\ref{fig:walls}).

\begin{example}[The null construction by hand; {\cite[Ex.~5.18]{P2b}}]
Take $X\colon y^2=x^p-s$ over $k=\F_p(s)$ as in
Example~\ref{ex:regnotsmooth}(b), with boundary $(y)$, trivial torus and trivial
chain. The absolute Jacobian ideal is the unit ideal, $(x,y)$ is a $p$-basis of
$K$ (as $s=x^p-y^2$), and for $M\ge2$ the region is $\lambda\in(y^M)$. The null
flow is
\[
N(x)=x+\lambda X_1,\quad N(y)=y+\lambda X_2,\quad N(\lambda)=\lambda,\quad
N(s)=s+\lambda^pX_1^p-2\lambda yX_2-\lambda^2X_2^2.
\]
It moves the constant $s$ by multiples of $\lambda$, and it preserves every ideal
containing $y^M$.
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[font=\small]
\draw[-{Stealth[length=2mm]}] (-0.2,0) -- (11,0) node[right]{level};
\draw[thick, fill=gray!20] (3.7,-0.14) rectangle (7.3,0.14);
\draw[very thick] (5.5,0.35) -- (5.5,-0.35) node[below]{$x_0\notin\Q$};
\foreach \x in {4.0,4.7,6.2,6.9} \fill (\x,0) circle (1.5pt);
\node[align=center] at (5.5,1.25) {property (R) for the null frame,\\ on the irrational wall at $x_0$};
\node[align=center] at (5.5,-1.45) {an interval of levels around $x_0$ contains rational levels (dots);\\ at a rational level the slice is a copy of the original frame};
\end{tikzpicture}
\caption{Frames return, schematically. The level is $\log|\lambda|_w$ for the
new cube variable $\lambda$.}\label{fig:walls}
\end{figure}

Frames return is not a phenomenon of imperfect fields: for $\delta=0$ the
construction runs verbatim, and the null flow is then
$k$-linear~\cite[Rem.~5.17]{P2b}. The cost is one torus rank. It is paid in the
patching theorem, which is run only on sets with an irrational level: there the
irrational value is one more independent value, which is what the strengthened
hypotheses (P6+), with one more log function, and (P8irr), local charts only at
points with an irrational level, need~\cite[Def.~4.1, Thm.~4.2]{P2b}. In the
resulting modified triple induction every frame, of every torus rank, admissible
or not, receives (R) only through Theorem~\ref{thm:return}, and the patching
theorem runs only on irrational walls of admissible
frames~\cite[Thm.~4.4, \S9]{P2b}.

\begin{theorem}[Relative resolution of frames; {\cite[Thm.~1.3]{P2b}}]\label{thm:RF}
Assume local uniformization of thick valuations in transcendence degree at most
$n$ over every $F$-finite field of characteristic $p$, and Theorem
$\mathrm{SC}_F$. Then every frame $A$ over the $F$-finite field $k$ with
$n(A)\le n$ has property \textup{(R)}.
\end{theorem}

The inputs enter only in the proof of a chart theorem at points whose valuation
is invariant under an \'etale ball~\cite[Thm.~1.6, Rem.~9.1]{P2b}. Local
uniformization is applied there to the invariant field of the torus, over a moved
$F$-finite ground (\S\ref{sec:movingground}). The mixed characteristic argument
applies Theorem~\ref{thm:RF} to frames over residue fields whose invariants grow
with the construction, which is why it is needed for all frames and not only
admissible ones~\cite[Cor.~9.2, Rem.~9.3]{P2b}.

\subsection{The inputs over an $F$-finite field}

Theorem $\mathrm{PF}_F$ is Theorem~\ref{thm:pf}. It asks for a \emph{normalized}
triple $(\kappa,L,v)$~\cite[Def.~7.2]{P2b}: $p$-bases of $\kappa$ and $L$ adapted
to the valuation, with part of the $p$-basis of $L$ of valuation one with residues
a $p$-basis of the residue field, and part with values forming a basis of
$\Gamma/\Gamma^p$. Over a perfect ground, $\mathrm{PF}_F$ is equivalent to
Theorem~\ref{thm:pfperfect}~\cite[Rem.~7.3(iii)]{P2b}. Theorem~PF does not
suffice for the $F$-finite theory, because the proof of local uniformization
applies $\mathrm{PF}_F$ over the grounds produced by a ground change, which need
not be perfect even when $\kappa$ is.

\begin{example}[{\cite[Ex.~7.10]{P2b}}]
Let $\kappa=\F_p(s)$ and $L=\kappa(x,y)$ with $x=t$ and
$y=\sum_mt^{1-1/\ell_m}$, as in Example~\ref{ex:hidden}. The residue field is $\kappa$, and the triple is normalized, with $s$ a
$p$-basis of $\kappa$ and of the residue field and $|x|$ a generator of
$\Gamma/\Gamma^p\cong\Z/p$. The flow $\theta(g)=g(x,y+T)$ of Hasse derivatives
along $y$ over $\kappa(x)$ has radius $\Lambda=|x|$ and an exact group law, and it
is polynomial on the $p$-basis $(s,x,y)$: $\theta(s)=s$, $\theta(x)=x$,
$\theta(y)=y+T$.
\end{example}

Theorem $\mathrm{SC}_F$ is the analogue of Theorem~\ref{thm:sc} over the Hahn
field $\Omega=\kappa((t^{\R}))$ with $\kappa$ algebraically closed and
uncountable~\cite[\S7]{P2b}. Thickness replaces the fullness of the perfect case,
and the given automorphism families must preserve the \emph{sharp henselization}:
the solutions, near a given approximation, of square systems of polynomials and
power series over the ground with unit Jacobian. For systems of polynomials alone
this is the henselization~\cite[Def.~7.4]{P2b}. The change is forced. Flows that
move $k$ are not automorphisms of a Hahn field; they are represented only
approximately, through values of bounded power series at Gauss tuples, and these
automorphisms preserve the sharp henselization but not the
henselization~\cite[Lemma~8.5, Prop.~8.6]{P2b}. The Hahn field is large by a
theorem of Kaplansky and Poonen~\cite{Kap42,Poo93}: it is complete and
algebraically closed, isometric embeddings of small subfields extend to
automorphisms, and over small subfields there are Gauss tuples of all
radii~\cite[Thm.~7.7]{P2b}.

The exposition notes that $\mathrm{SC}_F$ and Theorem~SC are not formally
comparable. Over a perfect field an implication from $\mathrm{SC}_F$ to SC would
follow from an Artin approximation statement for the local sharp
henselization~\cite[Rem.~7.6(iii)]{P2b}. The book proves $\mathrm{PF}_F$ in the form of
Theorem~\ref{thm:pf}, and $\mathrm{SC}_F$~\cite[Thm.~169.1,
Cor.~175.53]{Book}.

\subsection{The moving ground}\label{sec:movingground}

\begin{theorem}[Local uniformization of thick valuations; {\cite[Thm.~1.5]{P2b}}, {\cite[Thm.~185.1]{Book}}]\label{thm:luf}
Let $\kappa$ be $F$-finite, $K$ a field essentially of finite type over $\kappa$,
and $v$ a nontrivial real valuation of $K$, trivial on $\kappa$, which is thick.
Then for every affine model $A$ and every finite $\Psi\subseteq K^\times$ there is
a regular local ring $R\supseteq A$, essentially of finite type over $\kappa$,
dominated by $v$, with a regular system of parameters
$(x_1,\dots,x_r,y_1,\dots,y_c)$, $r=\rr(v)$, such that the $v(x_i)$ are
multiplicatively independent, $R$ is the localization at the centre of $v$ of
$A[a_1/b,\dots,a_q/b]$ with $b$ a unit of $R$ times a monomial in $x$, and every
$\psi\in\Psi$ is a unit of $R$ times a Laurent monomial in $x$.
\end{theorem}

This is the form of Corollary~B of the exposition on local
uniformization~\cite{P1b}, over an $F$-finite field. The proof is an induction on
the transcendence degree, as in \S\ref{sec:induction}, with one new feature: the
ground moves.

Over an imperfect field the residue field of a valuation can be inseparable over
the ground, even for a purely transcendental extension. Then no coefficient field
of the completion contains the ground.

\begin{example}[The ground must move; {\cite[Ex.~11.9]{P2b}}]\label{ex:groundmoves}
Let $\kappa_1=\F_p(s)$ and $L=\kappa_1(x,y)$ with the valuation of the prime
divisor $\varpi=y^p-s=0$ of the plane. The residue field is
$\F_p(\bar x,\bar y)$, in which $\bar s=\bar y^p$ is a $p$-th power. A
coefficient field of the completion containing $\kappa_1$ would contain a $p$-th
root of $s$. But $s^{1/p}=y-\varpi^{1/p}$, which does not lie in the completion
$\F_p(x,y)((\varpi))$. Over the other ground $\kappa_2=\F_p(x,y)$, on the other
hand, $L=\kappa_2(\varpi)$ is a valued function field of transcendence degree one,
with the chart $\kappa_2[\varpi]_{(\varpi)}$. Neither ground contains the other.
\end{example}

So the ground is replaced by a subfield $\kappa'$ of the completion, isomorphic to
the residue field of a centre, which moves the old ground by less than $1$ and
over which a dense subfield of the completion is again a valued function
field~\cite[Prop.~13.2]{P2b}. Such a change is harmless. Monomial chart
uniformization is a property of the completed chart inside the ambient field, and
the completed chart does not see the ground: in a \emph{thick ground change
setting}, two valued function fields with the same completion, a common $p$-basis
and approximate maps between their grounds, either both have monomial chart
uniformization or neither does~\cite[Def.~11.4, Thm.~11.8]{P2b}.

Over a perfect field nothing moves. If $\iota$ is a ring isomorphism of $k$ onto a
subfield with $\rho=\sup_{a\in k}|\iota(a)-a|<1$, then for $a\in k$ and
$b=a^{1/p^n}\in k$,
\[
|\iota(a)-a|=|\iota(b)^{p^n}-b^{p^n}|=|\iota(b)-b|^{p^n}\le\rho^{p^n}\to0,
\]
so $\iota(a)=a$.

The induction~\cite[\S15]{P2b} runs over all $F$-finite grounds at once, because
the grounds move.
\begin{description}
\item[Corank zero.] The whole residue field is lifted to a coefficient field of a
centre. A separable dense generator and Kuhlmann's
defectlessness~\cite{Kuh10} identify the completion with that of a monomial
field, whose toric charts descend~\cite[Thm.~13.5]{P2b}.
\item[Positive corank.] A \emph{normalized ground change} absorbs the
residually transcendental directions into the ground, which makes the triple
normalized~\cite[Thm.~13.6]{P2b}. Then $\mathrm{PF}_F$ gives an approximate
additive flow, and the slice theorem turns it into a \emph{terminal datum}: a
ground $\kappa''$ close to $\kappa$, a thick field $l$ of smaller transcendence
degree over it, and an element $T$ with $l(T)$ dense in the
completion~\cite[Def.~12.1, Thm.~13.9]{P2b}.
\item[The one-variable step.] Monomial chart uniformization passes from $l$ to
$l(T)$~\cite[Thm.~14.2]{P2b}.
\end{description}

\begin{theorem}[The slice; {\cite[Thm.~12.3]{P2b}}, {\cite[Thm.~184.6]{Book}}]\label{thm:slice}
Let $\kappa\subseteq L\subseteq\Omega$, with $\kappa$ $F$-finite and $L/\kappa$ a
thick valued function field carrying an approximate additive flow. Then there are
a trivially valued $F$-finite subfield $\kappa''\subseteq\Omega$ with a ring
isomorphism $\iota\colon\kappa\to\kappa''$ such that
$\sup_{a\in\kappa}|\iota(a)-a|<1$, a thick valued function field $l/\kappa''$ of
smaller transcendence degree with the same rational rank and residue
transcendence degree, and $W\in L$, such that $l(W)$ is dense in the completion of
$L$ and some $p$-basis of $l(W)$ consists of elements of $L$.
\end{theorem}

The construction is that of \S\ref{sec:flows}, with three changes over an
imperfect ground~\cite[\S12]{P2b}. The flow is only a ring homomorphism, so
separating transcendence bases are replaced by $p$-bases and $k$-derivations by
absolute ones. The flow may move the constants: what replaces $\theta(c)=c$ is a
\emph{ground margin}, a radius slightly above $\Lambda$ at which all constants are
moved by less than a fixed amount, uniformly. Overconvergence and the ground
margin get a new proof, by a Frobenius contraction on bounds for the coefficients
of total degree~\cite[Prop.~12.6]{P2b}. And the Teichm\"uller section is not the
identity on $\kappa$: it maps $\kappa$ to the nearby ground $\kappa''$.

The one-variable step uses the local mechanisms of \S\ref{sec:onevar}, organized
differently~\cite[\S14]{P2b}. Instead of an induction that descends charts along
henselizations, it builds a forward chain of states inside the completion, ending
at potential zero. It makes one chart there, transports monomiality backwards
along the chain inside completions, and descends once. No henselian descent and
no separating polynomial is used. The ground moves inside the step as well. In the
ramified step it moves to a subfield of a Cohen coefficient field of a completed
chart, since residue fields may be inseparable over $\kappa$. In the exchange step
it moves to the image of $\kappa$ under the exponential of a Hasse derivation dual
to an absolute $p$-basis, since $\kappa$-derivations cannot detect the distance
to $p$-th powers. The absolute form of Proposition~5.2 of~\cite{P1b} does:
\[
\operatorname{dist}(a,K^p)\le\max_i|t_i\,d_i(a)|\le\max_i|d_i(a)|
\]
for a $p$-basis $t$ of $K$ with $|t_i|\le1$ and its dual derivations
$d_i$~\cite[Prop.~14.6]{P2b}. Every field to which the inductive hypothesis is
applied is shown to be thick by one counting argument on $p$-degrees: if a closed
subfield $F$ of $\Omega$ has $p$-degree $m+1$, a subfield $l'$ has $p$-degree at
most $m$, and $l'(U')$ is dense in $F$, then $l'$ and $l'(U')$ are
thick~\cite[Prop.~14.7]{P2b}.

The exposition leaves some ingredients of the one-variable step to the
formalization: the stability of a closure operation under three kinds of steps,
the chart clauses of the exchange and folded steps, and parts of two potential
counts. It has read those parts of the code only at the level of
statements~\cite[\S1, App.~A]{P2b}. The book proves them in Chapters~4, 109,
110 and~116, and assembles them in Chapter~185~\cite[App.~D]{Book}.

\subsection{Log resolution by one blowup}\label{sec:oneblowup}

Theorem~\ref{thm:lf} is derived from Theorem~\ref{thm:RF} as in
\S\ref{sec:oneblowupperfect}~\cite[\S10]{P2b}. Perfectness entered the perfect
case only in two places: a regular point off the boundary is snc, and snc points
are described by regular systems of parameters. Both hold over $F$-finite fields
by the theory of log chart rings, and excellence of varieties holds over every
field~\cite[IV, 7.8.3]{EGA4}. What is new is the clause that the blowup is an
isomorphism exactly over the snc locus $G_D$. It needs a model that modifies only
the non-snc locus. This is obtained by resolving closures of boundary strata, as
in \S\ref{sec:patching}, on the trivial frame of the pair, followed by two
blowups and the toric step~\cite[Prop.~10.4]{P2b}. This uses (R) for frames other
than trivial ones.

\begin{example}[One blowup over an imperfect field; {\cite[Ex.~10.8(1)]{P2b}}]
Let $k=\F_p(s)$, $p$ odd, $g=x^p-s$ and $X\colon y^2=g^3$. Its normalization
$\widetilde X\colon z^2=g$, $z=y/g$, is the regular, non-smooth curve of
Example~\ref{ex:regnotsmooth}(b). The only singular point of $X$ is
$P=(y,g)$, with residue field $\F_p(s^{1/p})$, and the conductor is
$g\mathcal O_{\widetilde X}=\mathfrak m_P$. With $D=\emptyset$ and
$I_0=\mathfrak m_P$, the ideal $I_0\mathcal O_{\widetilde X}=(z^2)$ is already
invertible and snc on $\widetilde X$, so the construction of
\S\ref{sec:oneblowupperfect} gives
$\mathfrak a=\nu_*(g^s\mathcal O_{\widetilde X})=g^{s-1}\mathfrak m_P$ and
$\Bl_{\mathfrak a}X=\Bl_{\mathfrak m_P}X=\widetilde X$. The set where
$\mathfrak a$ is invertible is $X\setminus\{P\}=\Reg X=G_\emptyset$.
\end{example}

\section{From varieties to quasi-excellent schemes}\label{sec:global}

This section follows the exposition on quasi-excellent schemes~\cite{P2a} and
Chapter~215 of the book, which proves Theorem~215.1~\cite[pp.~2418--2432]{Book}. A scheme is
\emph{quasi-excellent} if it is locally Noetherian and covered by spectra of
Noetherian rings that are G-rings and J-2~\cite[IV, 7.8.2]{EGA4}. Universal
catenarity, which distinguishes excellent from quasi-excellent rings, is never
used. Blowups are taken in the sense of the universal property: the blowup of an
ideal $\mathfrak a$ is terminal among morphisms $T\to Y$ for which $\mathfrak
a\mathcal O_T$ is locally generated by a nonzerodivisor. No regularity of the
centre is required.

The passage from varieties to quasi-excellent schemes is the most classical
part of the argument. It has a local part and a global part. Locally, the
question at a point is reduced to the completion of the local ring, which is
regular over the original ring because the scheme is quasi-excellent; there
the cases are separated by the residue characteristic. Residue characteristic
zero is handled by Temkin's theorems; equal characteristic $p$ by algebraizing
the complete ring along a principal ideal, so that the results over
$F$-finite fields apply; and mixed characteristic by Section~\ref{sec:mixed}.
Globally, the local blowups are combined by Noetherian induction, and the
fact that a composite of blowups is again a blowup keeps the answer to one
blowup.

\subsection{The theorem and its corollaries}

Theorem~\ref{thm:main} is the main theorem of~\cite{P2a} (Theorem~A there) and
part~(ii) of~\cite[Thm.~215.1]{Book}. Besides
Corollaries~\ref{cor:resolution} and~\ref{cor:bases}, the exposition derives
three more consequences~\cite[Cors.~C--E]{P2a}. In each, $X$ is Noetherian,
reduced and quasi-excellent, and residue fields of positive characteristic at the
relevant points are $F$-finite.
\begin{description}
\item[Log resolution of pairs.] For a closed nowhere dense $Z$, one blowup makes
$X$ regular and the preimage of $Z\cup\Sing X$ an snc divisor, and it is an
isomorphism off $Z\cup\Sing X$.
\item[Principalization.] For an ideal $I$, two blowups, the first of $I$ itself,
make $X$ regular and $I$ invertible, with snc exceptional set.
\item[Local uniformization.] If $X$ is integral, then for every point $x$ and
every valuation ring $V$ of the function field dominating $\mathcal O_{X,x}$ there
is a blowup, with centre in $\Sing X$, on which $V$ has a regular centre over $x$.
This holds for valuations of every rank, in the original function field.
\end{description}

The remark in \S\ref{sec:intro} that the hypothesis need only be checked at closed
points has a short proof~\cite[proof of Thm.~215.1, step~10]{Book}. If $x$ has
residue characteristic $p$, choose a
closed point $y$ in the closure of $x$; then $y\in V(p)$, and
$\mathcal O_{X,y}/p$ is a Nagata ring. If $\kappa(y)$ is $F$-finite, a theorem of
Seydi~\cite[Cor.~23]{Hash15} gives finiteness of Frobenius on
$\mathcal O_{X,y}/p$, which passes to the quotient by the prime of $x$ and to its
fraction field $\kappa(x)$.

The exposition does not treat points of the boundary whose residue field has
infinite $p$-degree, such as a point of $\A^1$ over
$\F_p(t_1,t_2,\dots)$~\cite[\S1.6]{P2a}. Gabber's weak local uniformization
for Noetherian quasi-excellent schemes works in the prime-to-$\ell$ alteration
topology~\cite[Exp.~VII and X]{ILO14}, and de~Jong's alterations change the
function field~\cite{dJ96}. The corollary above gives a regular model dominated
by the given valuation ring in the original function field.

\subsection{From local to global}

Composition is what makes one blowup possible: if $\pi_1\colon Y_1=\Bl_{\mathfrak
a_1}Y\to Y$ and $\pi_2\colon\Bl_{\mathfrak a_2}Y_1\to Y_1$, then $\pi_1\pi_2$ is the
blowup of an ideal $\mathfrak b$ of $\mathcal O_Y$ with $V(\mathfrak b)\subseteq
V(\mathfrak a_1)\cup\pi_1(V(\mathfrak a_2))$~\cite[Lemma~2.1(d)]{P2a}. The proof
takes $\mathfrak b=\mathfrak a_1\mathfrak c_d$, where $\mathfrak c_d$ is the
largest ideal of $\mathcal O_Y$ whose pullback lies in
$(\mathfrak a_1\mathcal O_{Y_1})^d\mathfrak a_2$ for large $d$, by Serre's
theorems on $\mathcal O(d)$.

\begin{example}[{\cite[Ex.~3.7]{P2a}}]\label{ex:cuspcompose}
Let $X=\A^2_k$ over any field and $B=V(x^2-y^3)$. The non-snc locus is the origin,
and the classical embedded resolution of the cusp consists of three point
blowups. Its exceptional curves have multiplicities $2$, $3$ and $6$ in the total
transform of $x^2-y^3$, and after the third blowup the strict transform meets only
the last exceptional curve, transversally. By composition the three blowups are
the blowup of one ideal supported at the origin. The computation is independent
of the characteristic.
\end{example}

The local statement must be relative~\cite[Def.~3.1]{P2a}. For a Noetherian
local ring $A$, \emph{$\mathrm{LLR}(A)$} says: for every blowup $b\colon S\to\Spec
A$ with $S$ reduced, and every closed nowhere dense $B\subseteq S$ containing the
closed fibre, supporting an effective Cartier divisor, and with snc components
off the closed fibre, there is a blowup of $S$ with centre in the closed fibre
after which the components of the preimage of $B$ form an snc family everywhere.
The global argument is a Noetherian induction~\cite[Prop.~3.3, Lemma~3.5]{P2a}.
Consider blowups of $X$ with centre in $B$, isomorphisms over the snc locus $G$,
on which the ideal of $B$ is invertible, and the image in $X$ of their non-snc
locus. Take a maximal point $x$ of this image and pull the current blowup back to
$\Spec\mathcal O_{X,x}$. The pullback is a blowup of the local scheme carrying all
earlier modifications, and it is already snc over the proper generizations of $x$.
So $\mathrm{LLR}(\mathcal O_{X,x})$ gives a centre in the closed fibre; it is
pushed back to the current model by scheme-theoretic closure, and the two blowups
compose to one. The image of the non-snc locus loses $x$. The snc locus $G$ is
open by a J-2 argument~\cite[Prop.~2.15]{P2a}.

\subsection{Descent from the completion and components}\label{sec:descent}

Let $A$ be a quasi-excellent local ring of residue characteristic $p>0$. Then
$A\to\widehat A$ is regular. Blowups with centre in the closed fibre correspond
along it, because $A/\mathfrak m^N=\widehat A/\mathfrak m^N\widehat A$, and snc
families descend along it. So it suffices to work over
$\widehat A$~\cite[Prop.~4.5]{P2a}. Over a complete local ring the components of
$S$ are separated: one passes to the normalizations of the irreducible components,
and a conductor ideal made invertible on each component lets the blowups of the
components glue to a blowup of $S$~\cite[Prop.~4.7]{P2a}. Each normalized
component is integral and normal, with function field of characteristic $0$ or
$p$. In the first case it is handled by the mixed characteristic theorem of
\S\ref{sec:mixed}. In the second, the structure map factors through
$\Spec\widehat A/p\widehat A$, and the equal characteristic theorem below
applies~\cite[Prop.~4.8]{P2a}.

\begin{example}[{\cite[Ex.~4.9]{P2a}}]
Let $A=\Z_{(p)}[t]_{(p,t)}/(pt)$ and $B$ the closed point, which supports the
Cartier divisor $(p+t)$ and contains $\Sing\Spec A$. The completion is
$\Z_p[[t]]/(pt)=\Z_p\times_{\F_p}\F_p[[t]]$. The normalizations of its two
components are $\Spec\Z_p$, which takes the mixed route, and $\Spec\F_p[[t]]$,
which takes the equal route. The maximal ideal is the conductor, and
$\Bl_{\mathfrak m}\Spec A$ is the disjoint union of $\Spec\Z_{(p)}$ and
$\Spec\F_p[t]_{(t)}$.
\end{example}

\begin{example}[{\cite[Ex.~4.10]{P2a}}]\label{ex:arithcusp}
The mixed characteristic input has content already for regular schemes. Let
$A=\Z_p[[t]][y]/(y^2-t^3-p)$. It is a regular complete local ring of dimension
two, with maximal ideal $(t,y)$ and $p=y^2-t^3\in\mathfrak m^2$. The divisor
$D=V(p)=\operatorname{Spec}\F_p[[t,y]]/(y^2-t^3)$ is a cusp on this arithmetic
surface. Its embedded resolution takes three point blowups, with exceptional
curves of multiplicities $2$, $3$ and $6$ in the divisor of $p$, composed into
one blowup. One point blowup does not suffice: after it, the strict transform of
$D$ is tangent to the exceptional curve.
\end{example}

\subsection{Residue characteristic zero}

If $\kappa(x)$ has characteristic zero, $\mathcal O_{X,x}$ is a $\Q$-algebra, and
$\mathrm{LLR}$ follows from two theorems of Temkin~\cite[\S5]{P2a}: nonembedded
desingularization of generically reduced Noetherian quasi-excellent
$\Q$-schemes by blowups with regular centres over the singular
locus~\cite[Thm.~1.2.1]{Tem12}, and desingularization of divisorial boundaries
on regular quasi-excellent $\Q$-schemes~\cite[Thm.~1.1.3]{Tem18}. The second is
applied to the reduced components of the preimage of $B$, ordered; the sequences
of blowups compose to one. These rest on Hironaka's theorem~\cite{Hir64} and
Temkin's extension of it to quasi-excellent schemes~\cite{Tem08}.

\subsection{Equal characteristic: algebraization along a principal ideal}\label{sec:equal}

Let $A$ be a complete Noetherian local ring of characteristic $p$ with
$F$-finite residue field $\kappa$. By Cohen's theorem~\cite{Coh46} it is a
quotient of $\kappa[[t_1,\dots,t_m]]$, and after a preliminary blowup the problem
concerns a scheme $Y$ of finite type over $\kappa[[t]]$ with an invertible ideal
$(\varpi)$ containing the $t_i$, snc off $V(\varpi)$. Three facts reduce its log
resolution to the finite-type theorem over $\kappa$~\cite[\S6]{P2a}.
\begin{enumerate}[label=(\alph*)]
\item \emph{Formal invariance.} Whether $Y$ can be log resolved by blowups centred
in $V(\varpi)$ depends only on its $\varpi$-adic completion: such blowups
correspond, and snc families ascend and descend along flat maps that are
isomorphisms modulo all powers of $\varpi$~\cite[Prop.~6.9]{P2a}.
\item \emph{The Elkik blowup.} After one blowup along a product of Elkik ideals,
built from Jacobian minors of absolute derivations, $Y$ is covered by affine
pieces which, up to $\varpi$-torsion, are complete intersections over
$\kappa[[t]][X_1,\dots,X_N]$ whose Jacobian along a dual $p$-basis divides a power
of $\varpi$.
\item \emph{Newton's method along absolute derivations.} For such a piece it
produces a finitely generated $\kappa$-algebra $D$ with the same completion,
which is resolved by Theorem~\ref{thm:lf}.
\end{enumerate}
A Noetherian induction glues the pieces.

The absolute derivations are needed because $Y$ may be nowhere smooth over
$\kappa[[t]]$. Then Elkik's algebraization of formal schemes that are smooth
outside the closed fibre~\cite{Elk73} does not apply. Neither Artin approximation
nor Popescu's theorem is used, because Newton's method gives an isomorphism of
completions directly~\cite[\S1.5]{P2a}.

\begin{example}[{\cite[Ex.~6.23(i)]{P2a}}]\label{ex:nowheresmooth}
Let $p$ be odd, $\kappa=\F_p(s)$, $A=\kappa[[x,y]]$ and
$X_0=\Spec A[z]/(F)$ with $F=z^p-s-xy$. Relative to $A$ the Jacobian
$\partial F/\partial z=pz^{p-1}$ vanishes, so $X_0\to\Spec A$ is nowhere smooth,
with purely inseparable generic fibre. Absolutely, $\partial F/\partial s=-1$ is a
unit, so $X_0$ is regular. In the chart $y=xy'$ of the blowup of $(x,y)$, with
$\varpi=x$, the Jacobian of $(y-xy',\,z^p-s-x^2y')$ along $(\partial_y,\partial_s)$
is $-1$, so no Elkik blowup is needed, while the relative Jacobian in $(y',z)$
is $0$. The algebraization is $D=\kappa[x,y',z]/(z^p-s-x^2y')$, whose completion
along $x$ is the chart. At $x=y'=0$ the local ring of $D$ has maximal ideal
$(x,y')$ and residue field $\kappa(s^{1/p})$, and $(V(x),V(y'))$ is already snc.
\end{example}

The Newton step in the book's form~\cite[Prop.~215.2]{Book} keeps track of the
loss of precision through the cokernel of the linearization.

\begin{proposition}[Lifting with a bound on the cokernel; {\cite[Prop.~215.2]{Book}}]\label{prop:newton}
Let $R$ be a reduced ring of characteristic $p$ with a finite $p$-basis $v$, and
$C$ a ring complete and separated for an ideal $I$. Let $\phi\colon R\to C$ be a
ring homomorphism, $F_1,\dots,F_l\in R$, and $D_1,\dots,D_h\colon R\to R$
derivations killing a sublist $v_0$ of $v$. Put $M=(\phi(D_jF_i))_{i,j}$.
Suppose that for integers $m\ge0$ and $n>2m$
\[
I^mC^l\subseteq MC^h\qquad\text{and}\qquad \phi(F_i)\in I^n\quad(1\le i\le l).
\]
Then there is a homomorphism $\psi\colon R\to C$ with $\psi(F_i)=0$ for all $i$,
equal to $\phi$ on $v_0$ and congruent to $\phi$ modulo $I^{n-m}$. Moreover
$(\psi(D_jF_i))_{i,j}C^h=MC^h$.
\end{proposition}

The exposition uses the square form, with $\phi(\det(D_iF_j))$ dividing
$\varpi^m$~\cite[Prop.~6.14]{P2a}. The book notes that the cokernel can be much
smaller than the determinant: for the linearization $t^m$ times the $l\times l$
identity over $\F_p[[t]]$, the cokernel is killed by $t^m$ while the determinant
has order $lm$. It compares the statement with Tougeron's bound for smooth real
germs, where the correction lies in an ideal annihilating the
cokernel~\cite[Ch.~II, \S1]{Tou68}, and with later analytic formulations by
Hauser and Rond and by Elkik~\cite[Ch.~215]{Book}.

\begin{example}[The bound $n>2m$ is sharp]\label{ex:sharp}
Take $C=\F_2[[t]]$, $I=(t)$, $R=\F_2[T,X]$ with $p$-basis $\{T,X\}$,
$\phi(T)=t$, $\phi(X)=0$, $v_0=\{T\}$, $D=\partial_X$, and
$F=X^2+T^mX+T^{2m}$ with $m\ge1$. Then $\phi(\partial_XF)=t^m$, because $2X=0$,
and $\phi(F)=t^{2m}$. So the hypotheses hold with $n=2m$. A lift with
$\psi(T)=t$ and $\psi(X)\equiv0\bmod t^m$ would have $\psi(X)=t^mu$, and then
$\psi(F)=t^{2m}(u^2+u+1)=0$. That forces $u^2+u+1=0$ in $\F_2[[t]]$, which is
impossible modulo $t$.
\end{example}

\subsection{Where $F$-finiteness is used}

In the equal characteristic reduction, $F$-finiteness of $\kappa$ is used in three
places~\cite[\S6.9]{P2a}. Absolute derivations dual to a $p$-basis, and the
Jacobian criterion, need a finite $p$-basis of $\kappa[[t]][X]$, which exists
exactly when $[\kappa:\kappa^p]<\infty$. The Newton steps lift ring maps along the
$p$-basis. And the finite-type theorem is proved only over $F$-finite fields.
Formal invariance, the gluing, the combinatorics of the Elkik blowup and Cohen's
theorem do not use it. The exposition observes that an arbitrary residue field
would need substitutes for all three: derivations relative to a subfield with a
finite differential basis, a Newton lemma for them, and above all resolution of
varieties over arbitrary fields of characteristic $p$, which the project does not
provide.

\section{Mixed characteristic}\label{sec:mixed}

This section follows the exposition on mixed characteristic~\cite{P2c}, which the
expositions call a working manuscript, and the book's Parts~VII and
IX~\cite[Chs.~176--182, 185--190]{Book}.

\subsection{The statement}

Let $(A,\mathfrak m,k)$ be a complete Noetherian local ring with $F$-finite residue
field of characteristic $p>0$. Let $X$ be normal, integral and projective over $A$
with $p\neq0$ on $X$, so that its function field has characteristic zero, and let
$Z$ be its closed fibre. A finite family of closed sets has \emph{strict normal
crossings} at $x$ if $\mathcal O_{X,x}$ is regular and the reduced ideals of the
members through $x$ are generated by distinct members of one regular system of
parameters.

\begin{theorem}[{\cite[Thm.~A]{P2c}}, {\cite[Thm.~215.1(i)]{Book}}]\label{thm:mixed}
Suppose that $X\setminus Z$ is regular. Let $D_1,\dots,D_m$ be closed sets, each
the closure of its part off $Z$, forming a strict normal crossings family on
$X\setminus Z$, and let $I_1,\dots,I_l$ be coherent ideals cosupported on $Z$.
There is a coherent ideal $J$ cosupported on $Z$ such that, for
$\nu\colon W=\Bl_JX\to X$, the irreducible components of $\nu^{-1}(Z)$ and the
strict transforms of the $D_i$ form a strict normal crossings family everywhere
on $W$, and every $I_k\mathcal O_W$ is invertible.
\end{theorem}

In particular $W$ is regular. This is the input for components of mixed
characteristic in \S\ref{sec:global}. The exposition proves it from the inputs of
the $F$-finite case, $\mathrm{PF}_F$ and $\mathrm{SC}_F$, and from the
ingredients of the one-variable step listed in~\cite[\S1]{P2b}; it calls this
hypothesis (HF)~\cite[\S1]{P2c}. The book proves the theorem in
Chapter~215 from its Parts~VII and IX. There is no bound on the dimension.

\begin{example}[{\cite[Ex.~17.4]{P2c}}]\label{ex:zpt}
Take $X=\Spec\Z_p[[t]]$ over itself, $Z$ its closed point, $D=V(t)$ and
$I=(p,t)$. Blow up $(p,t)$. The two charts adjoin $u=t/p$ and $v=p/t$, and the
transforms of $I$ are $(p)$ and $(t)$. The reduced exceptional curve is
$\mathbb P^1_{\F_p}$. The strict transform of $D$ meets it only in the first chart,
at $(p,u)$, where $p,u$ is a regular system of parameters; in the second chart
it is empty. So one blowup principalizes $I$ and makes the family snc.
\end{example}

For comparison, in dimension at most three Cossart and Piltant resolve reduced
separated Noetherian quasi-excellent schemes in arbitrary
characteristic~\cite{CP19}, and the exposition cites further work in dimension at
most three by Koll\'ar and Witaszek and by Cossart, Piltant and
Schober~\cite[\S1]{P2c}. Temkin obtains regular alterations whose degree has no
prime factor invertible on the scheme, for schemes of finite type over a
quasi-excellent base of dimension at most three~\cite[Thm.~1.2.5]{Tem17}.
Theorem~\ref{thm:mixed} concerns one birational model, given by one blowup.

\subsection{Four layers}

The proof has four layers, which the exposition lists from the conclusion
backwards~\cite[\S1]{P2c}.
\begin{enumerate}[label=(\arabic*)]
\item \emph{Change of base.} By Cohen's structure theorem~\cite{Coh46}, $X$ is
projective over $\Lambda=O[[t_1,\dots,t_d]]$, with $O$ a Cohen ring of $k$ and
$\Lambda$ mapping injectively to the function field, and its closed fibre over
$\Lambda$ is $Z$. A normalized blowup with centre on $Z$ is an ordinary blowup
with centre on $Z$~\cite[\S17]{P2c}.
\item \emph{Induction on the divisors.} A relative assertion $P_m(\Lambda)$ is
proved by induction on the number $m$ of prescribed divisors: a model with the
required properties near a region $|a|\le e^{-q}|b|$ of the norm sphere extends
to one with these properties everywhere, agreeing with the given one after a log
blowup near a smaller region~\cite[Def.~16.1, Thm.~F]{P2c}. On a normalized
component of the next divisor there are fewer labels. If $p$ vanishes on it, the
equal characteristic theorem of \S\ref{sec:equal} applies; otherwise the
induction hypothesis applies over a faithful Cohen base for the component.
\item \emph{Patching on the norm sphere.} Local models exist near every point of
the norm sphere and can be joined~\cite[Thms.~D, E]{P2c}. This follows the
patching construction of \S\ref{sec:patching}.
\item \emph{Change of characteristic.} The local models come from the relative
resolution theorem in characteristic $p$, Theorem~\ref{thm:RF}, applied over the
residue field. A comparison of normalized blowups on paired charts carries ideal
norms and relative principalizations from characteristic $p$ to the mixed
characteristic frame~\cite[Thms.~B, C]{P2c}.
\end{enumerate}
New in mixed characteristic are the comparison across characteristics in layer
(4) and the verification of the patching hypotheses, in particular the
construction of local equations by a mixed Jacobian criterion.

\begin{example}[Why the components are separated; {\cite[Ex.~16.5]{P2c}}]
On the chart $p=tv$ of the blowup of $(p,t)$ in $\Spec\Z_p[[t]]$, consider at
$(t,v)$ the exceptional divisor $t=0$ and the strict transforms of $p=0$ and of
$t^2-p=0$, with equations $v=0$ and $t-v=0$. Any two of the three are transverse,
but three distinct curves through a point of a regular surface cannot be part of
one coordinate system. The divisor induction treats the labels one at a time. For
the label $v=0$ the lifting construction passes to the chart $v=t^eu$, where
$p=t^{e+1}u$; at $(t,u)$ the exceptional and the strict component have parameters
$t,u$, and $t-v=t(1-t^{e-1}u)$ contributes no third branch. This label selects a
component with function field of characteristic $p$; the other order selects
$p=t^2$, of characteristic zero.
\end{example}

\subsection{The norm sphere and untilts}

After the change of base, take the normalized blowup of a boundary ideal $\beta$
defining the closed fibre, so that $\beta$ is invertible. For a real seminorm $w$
with centre on the boundary and support off it, put $|I|_w=\max_i|f_i|_w$ for
local generators $f_i$ of $I$. The locus $|\beta|_w=e^{-1}$ is a model of the
normalized link of the boundary, the \emph{norm sphere}~\cite[\S1.1]{P2c}, as in
\S\ref{sec:frames} over a trivially valued field~\cite{Thu07}. Inequalities
between ideal norms on it specify the regions on which models must agree.

To compare the two characteristics one chooses an auxiliary complete perfect
valuation ring $O^\flat$ of characteristic $p$. The mixed characteristic side is
evaluated in fraction fields of Witt vector quotients $W(O^\flat)/(\xi)$ by
distinguished elements, the untilts in the sense of
Fargues--Fontaine and Scholze~\cite{Sch12,SW20}. The characteristic $p$ side is
evaluated in $O^\flat$ itself, on paired integral charts. Scholze's tilting
theorem compares rational subsets of a perfectoid space and of its
tilt~\cite[Thm.~6.3]{Sch12}. Here the charts are Noetherian, and what must be
compared are centres and local rings of normalized blowups. The ideals defining
the blowups are compared through their norms on whole polydiscs.

\begin{example}[A Teichm\"uller lift and its tilt; {\cite[Ex.~4.7]{P2c}}]
Over $\Z_2[[t]]$ take the $2$-chart of the blowup of $(2,t)$, with coordinate
$u=t/2$. After completion the corresponding chart has equation $2-x$, and its
tilt chart is the $x$-adic completion of $\F_2[u,x]$. The universal
Teichm\"uller lift of $u-2$ is $[u]-2$, and $2=[x]$ modulo $\xi=2-[x]$. To first
order the tilt is $u+x$. For the second order, write $-[x]=[x]+2[x]+\cdots$, from
$-1=\sum_{n\ge0}2^n$ in $\Z_2$, and use the Witt addition law
$[a]+[b]=[a+b]+2[(ab)^{1/2}]+\cdots$ for $p=2$:
\[
[u]-[x]=[u+x]+2\big[(ux)^{1/2}+x\big]+\cdots.
\]
Replacing $2$ by $[x]$ gives the approximation $u+x+x^{3/2}u^{1/2}+x^2$ in the
perfected tilt ring. Squaring clears the roots: $u^2+x^2+x^3u+x^4$ lies in the
original tilt chart.
\end{example}

\subsection{Comparing centres across characteristics}

A valuation with $|y|\le|x|\neq0$ has its centre on the $x$-chart of the blowup
of $(x,y)$, and which prime it is depends on which polynomials in $y/x$ vanish in
its residue field. On a normalized blowup of $I$ the centre of $w$ is determined
by which $a\in I^n$ satisfy $|a|_w<|I|_w^n$. On an open chart polydisc on which
the norm of $I$ is constant these tests do not depend on the point. They define
homogeneous primes of the normalized Rees algebra $\bigoplus_nI^n$, the
\emph{Rees primes}, and comparing them on the two sides recovers specialization of
centres~\cite[Lemma~6.1, Prop.~6.2]{P2c}.

Ideals $J$ and $J^\flat$ on corresponding charts are \emph{matched} if
$|J|_P=|J^\flat|_\tau$ for all corresponding points. The comparison theorem
needs an open-polydisc condition: the norm of $J$ is constant on open polydiscs of
radii fixed by the boundary~\cite[Def.~5.3]{P2c}. Under it, the boundary of one
normalized blowup is snc at a centre exactly when the boundary of the other is
snc at the corresponding centre, with boundary parameters of equal
norms~\cite[Thm.~B]{P2c}. For the local rings, one keeps the snc chart coordinates
and replaces the defining equation by that of the other characteristic. On
homogeneous chart domains, the \emph{windows}, the boundary has a generator
$\beta=T^{r_0}$ with $T$ a monomial in the boundary parameters. A logarithmic
Jacobian bound $|\Delta|\ge|T|^s$ holds~\cite[Lemma~6.11]{P2c}, and if
$r_0\ge2s+1$, then
\[
|\beta|=|T|^{r_0}\le|T|^{2s+1}<|T|^{2s}\le|\Delta|^2,
\]
which is the threshold for Newton lifting. Any two centred embeddings of the
resulting finite local extension then lie within the radius of Newton uniqueness;
as the extension of fraction fields is separable, it has degree one. By
excellence the completed local ring of the normalized blowup is normal, and the
finite birational inclusion identifies it with the completed local ring of the
chart with the new equation~\cite[\S6.2]{P2c}.

\begin{example}[{\cite[Ex.~6.16]{P2c}}]
Over $\Z_p$ take $\varpi^r=p$ with $r\ge3$. The mixed chart is $\Z_p[\varpi,t]$
with boundary $p$, its partner is $\F_p[x,t]$ with boundary $x^r$, and the common
completed chart has equation $p-x^r$. The ideals $(\varpi,t)$ and $(x,t)$ are
matched. Each blowup has two boundary components, an exceptional $\mathbb P^1$
and a strict transform $\A^1$, meeting in one point, and the centres correspond.
In the chart of $t/\varpi$ the Jacobian of the chart map has norm $|x|$, and the
inequality $|x|^r<|x|^2$ needed for Newton lifting holds because $r\ge3$.
\end{example}

The open-polydisc condition cannot be weakened to constancy on uniformizer balls.
Over $\Z_p$ with $E=p-x$, the ideals $(p,t)$ and $(x,t)$ are matched, but two
lifts of the same tilt point have different centres on the mixed blowup: in the
chart with coordinate $t/p$ their reductions are $0$ and
$1$~\cite[Ex.~6.17]{P2c}.

The window proposition~\cite[Thm.~C, Thm.~9.1]{P2c} uses this comparison. A
torsor over the thickened boundary gives the characteristic $p$ chart. At the
generic point of each boundary component, the divisorial valuation measures how
far translated sections agree, which gives equality on the
thickening~\cite[Prop.~8.3]{P2c}. The resulting charts carry ideal norms and
relative principalizations back to the original frame. In the book this is the
window construction of Chapter~179, with its transport of centres, and its
joins across overlaps in Chapter~185~\cite[Thms.~179.38, 185.35]{Book}.

\subsection{The window proposition}

The comparison of centres is used through one statement, the window
proposition~\cite[Thm.~C]{P2c}. A \emph{window} is a homogeneous chart domain
$V$ of a frame over $\Lambda$ on which the boundary ideal has a generator
$\pi=T^{r_0}$, with $T$ a monomial in the boundary parameters. On a window the
proposition gives four things, each for ideals that are stable at radius $|T|$
(that is, invariant under the moves of that radius).
\begin{enumerate}[label=(W\arabic*)]
\item For every ideal stable under moves, a power of its supremum over the
evaluation balls is the norm of a stable ideal. So ball suprema, which are
defined analytically, are again norms of ideals.
\item Every admissible ideal is majorized by a stable ideal, with equality on
any prescribed set of points along which its norm does not move.
\item Given a model that principalizes an ideal $J$ on a region
$|a|\le x|b|$ of the norm sphere, there is a stable ideal whose normalized
blowup principalizes $J$ on the same region, and agrees with the given model,
in the sense of unit balls, on a smaller region $|a|\le x'|b|$.
\item For every stable $J$ there is a stable ideal whose normalized blowup
makes $\pi$ snc principal and $J$ principal everywhere on $V$.
\end{enumerate}
The first two clauses construct ideal norms; the last two are relative and
absolute principalization on a window. All four are proved in the same
way~\cite[\S9]{P2c}. The given ideals are lifted to a frame in characteristic
$p$ (the tilt frame), where the relative resolution theorem,
Theorem~\ref{thm:RF}, applies; the result is carried back by the comparison of
evaluations, ideal norms, centres and unit balls on the two sides, which the
exposition lists as ten properties of the tilt frame. Clause (W3) is what the
patching needs: it lets a model chosen over part of the norm sphere be extended
without being changed on a smaller part, which is the overlap for joining.

\paragraph{Scope.} The exposition proves Theorem~\ref{thm:mixed} from the
hypothesis (HF) and records in an appendix where each input is used. It also
states that in the formalization the corresponding statement carries only the
geometric hypotheses, that its proof there uses no axioms beyond the three
standard ones of Lean, and that the inputs collected in (HF) are proved
there as well: (HF) records only that their written proofs are not in print in
the series~\cite[\S1.3]{P2c}. The book writes out $\mathrm{PF}_F$ and
$\mathrm{SC}_F$ in Parts~I--VI (\S\ref{sec:bookdescent}); its account of the
one-variable step, which follows Part~II of the exposition on $F$-finite
fields, is in Chapters~183--185: slicing over a valued ground in
Chapters~183--184 (its Part~VIII), the step itself in Chapter~185.

\subsection{Local equations: the mixed Jacobian criterion}

The local existence argument needs equations with independent cotangent classes
at points above $p$. Ordinary derivatives modulo $p$ miss the class of $p$. A
$p$-derivation does not: with a Frobenius lift $\varphi$,
\[
\delta G=\frac{\varphi(G)-G^p}{p},\qquad \delta(p)=1-p^{p-1}\equiv1\pmod p.
\]
On $A=\Lambda[x_1,\dots,x_N]$, with $\varphi(x_i)=x_i^p$ and a $p$-basis
$z=(s,t,x)$ of $A/pA$ made of lifts $s$ of a $p$-basis of $k$, the
\emph{Frobenius--Jacobian matrix} of $G_1,\dots,G_c$ has rows
$(\delta G_k,(\partial_iG_k)^p)$, where the $\partial_i$ lift the absolute
derivations dual to $z$. At a prime $Q\ni p$, the classes of the $G_k$ in
$\mathfrak m/\mathfrak m^2$ are independent if and only if some $c\times c$ minor
lies outside $Q$~\cite[Def.~14.1, Thm.~14.2]{P2c}. This criterion is due to Hochster
and Jeffries~\cite{HJ}.

\begin{example}[{\cite[Ex.~14.11]{P2c}}]
Over $\Z_p$, $G=x^p-p$ at $Q=(p,x)$ has $\partial_xG=px^{p-1}\in Q$, while
$\delta G\equiv-1\pmod Q$, so $G$ is a regular parameter: the quotient is the
ramified discrete valuation ring $\Z_p[p^{1/p}]$. At $(p,x,y)$, the equation
$xy-p$ is regular by the same calculation, whereas $xy-p^2$ lies in
$\mathfrak m^2$ and the hypersurface is singular. Over a Cohen ring of
$\F_p(s)$, the equation $x^p-s$ at $(p,x^p-s)$ has $\partial_xG\in Q$, and the
absolute derivative of the coefficient, $\partial_sG=-1$, gives a unit minor.
\end{example}

The minors of this matrix have norms that can be estimated on evaluation balls,
so that equations can be imposed one at a time on ambient models with snc
boundary~\cite[\S14]{P2c}. A Schwarz inequality on the evaluation balls bounds the
ratio of the supremum of an ideal to its norm at the centre under successive
refinements; this gives termination of the family
construction~\cite[\S12]{P2c}.

\begin{example}[The arithmetic cusp; {\cite[Ex.~14.12]{P2c}}]
Take $G=y^2-t^3-p$ in $\Z_p[[t]][y]$, the surface of Example~\ref{ex:arithcusp},
and blow up $(p,t,y)$. In the $t$-chart write $p=tp'$ and $y=ty'$. The total
transform is $G=-t(p'+t^2-ty'^2)$, and at the origin of the chart the bracket is a
regular parameter transverse to $t=0$. The strict transform has equation
$p=t^2(y'^2-t)$; it is regular there, with boundary $(t)$.
\end{example}

\section{Further results of the project}\label{sec:further}

\subsection{Functorial towers}\label{sec:functorial}

Over a perfect field of positive characteristic there are towers of ordinary
blowups, compatible with smooth morphisms, that resolve reduced varieties and
principalize labelled ideals. All stages are proper over the input; the stage at
any index at least the dimension is resolved, and the centre there is the unit
ideal~\cite[Thm.~193.18, Cor.~193.19]{Book}. The same holds for reduced separated
schemes of finite type over $\Z$~\cite[Thm.~196.30]{Book}. The overview states
these as Theorem~I~\cite[\S2.2]{Ov}. Unlike Theorem~\ref{thm:main}, this is a
sequence of blowups with a functoriality property.

\subsection{Semistable reduction}

Let $X$ be flat, separated and of finite type over an arbitrary discrete
valuation ring, with smooth generic fibre. After a finite extension of the
fraction field and a choice of place, one blowup with centre in the special fibre
makes $X$ regular and semistable: \'etale locally of the form $z_0\cdots z_r=t$
in suitable coordinates, with further smooth coordinates. The blowup is an
isomorphism over the whole generic fibre~\cite{PSS},
\cite[Cors.~214.9--214.10]{Book}. There is a version for families over curves
over an algebraically closed field of positive
characteristic~\cite[Cor.~214.11]{Book}. The proof uses the subdivision of
Knudsen, Mumford and Waterman~\cite{KKMS}. For finiteness of normalization over
valuation rings it uses a theorem of Lyu~\cite{Lyu} \cite[Ch.~206]{Book}.

\subsection{Large characteristic}

For each $d$ there is an explicit bound $P(d)\le\exp(C\,2^d)$ with the following
property~\cite{PLC}, \cite[Cor.~217.74]{Book}. Let $X$ be a quasi-compact reduced
excellent scheme of dimension at most $d$, every residue characteristic of which
is $0$ or at least $P(d)$, and $I$ a coherent ideal nonzero at every generic
point. Then a single blowup, with centre preserved by every automorphism of
$(X,I)$, makes $X$ regular and $I$ invertible, and is an isomorphism over
$\Reg X\setminus V(I)$. No $F$-finiteness is needed. The route is independent of
the rest of the project: the invariant is built from the multiplicity and an
optimal weighted score.

\subsection{Foliations}

In characteristic zero, the exposition~\cite{PFol} reduces the singularities of
a foliation of any rank on a smooth proper variety. It uses Zariski's strategy of
uniformization and patching, as in the rest of the project. The book derives
from the overview's reduction theorem~\cite[\S13, Thm.~A or B]{Ov} charts by
finite abelian quotients of smooth varieties. On those charts the logarithmic
foliation is log canonical and locally free, in the sense of Belotto da Silva
and Spicer~\cite{BS}; see~\cite[Cor.~182.67]{Book}, which is conditional on that
reduction theorem.

\subsection{Characteristic zero}

The project also contains a standalone library for functorial resolution in
characteristic zero, and a restatement of weak factorization with embedded
resolution and locally monomial principalization~\cite[\S\S11--12]{Ov}.

\section{A guide to the sources}\label{sec:guide}

\subsection{The nine expositions}

\begin{center}
\small
\begin{tabular}{@{}p{2.7cm}p{6.0cm}p{5.3cm}@{}}
\toprule
\textbf{Exposition} & \textbf{Main result} & \textbf{Inputs taken as given} \\
\midrule
Overview \cite{Ov} & statements of all main theorems, with Lean names; structure of the proofs & --- \\
Part 1a \cite{P1a} & resolution, principalization and embedded resolution over perfect fields, each by one blowup & LU (Part 1b), SC \\
Part 1b \cite{P1b} & local monomialization of real valuations over perfect fields & PF \\
Part 2a \cite{P2a} & Theorem~\ref{thm:main} and Corollaries B--F & the finite-type theorems of 2b, the theorem of 2c, Temkin's theorems \\
Part 2b \cite{P2b} & one-blowup resolution over $F$-finite fields; local uniformization of thick valuations; frames return & $\mathrm{PF}_F$, $\mathrm{SC}_F$, ingredients of the one-variable step (its \S14) \\
Part 2c \cite{P2c} & log principalization over complete local rings in mixed characteristic & the inputs of 2b \\
Part 3 \cite{PSS} & semistable reduction over discrete valuation rings and over curves & several results of the series proved only in the code \\
Large char.\ \cite{PLC} & principalization with invariant centre in large characteristic & projection, trace, Taylor and approximation results (its App.~A) \\
Foliations \cite{PFol} & reduction of singularities of foliations in characteristic zero & lifting, splitting and chart comparison results (its App.~A) \\
\bottomrule
\end{tabular}
\end{center}

\subsection{The book}

The book~\cite{Book} has twelve parts. The first six prove the two inputs; the
rest follow the expositions and prove what they leave out. Its own Reader's
Guide describes the route in detail and lists dependencies between the parts.

\begin{center}
\small
\begin{tabular}{@{}lp{8.6cm}lr@{}}
\toprule
\textbf{Part} & \textbf{Theme} & \textbf{Chapters} & \textbf{First chapter, p.} \\
\midrule
I & Valued fields, substitution rings, and ground frames & 1--23 & 35 \\
II & Henselian geometry and moving the ground field & 24--46 & 207 \\
III & Polynomial separation, Taylor towers, and finite word systems & 47--67 & 423 \\
IV & Descent through finite charts and prescribed grounds & 68--110 & 507 \\
V & Polynomial families, stable charts, and birational models & 111--137 & 734 \\
VI & Deck actions, terminal frames, and translation in positive corank & 138--175 & 947 \\
VII & Mixed-characteristic windows, frame quotients, and foliations & 176--182 & 1563 \\
VIII & Valued-ground flows and slicing & 183--184 & 1856 \\
IX & Forward stability, polydisc sections, and mixed-characteristic towers & 185--190 & 1866 \\
X & Functorial principalization, resolution over the integers, and finite forms & 191--196 & 1998 \\
XI & Semistable reduction: wild towers, Kummer models, frames, and curves & 197--216 & 2120 \\
XII & Projections and weighted centres in large characteristic & 217 & 2439 \\
\bottomrule
\end{tabular}
\end{center}

Appendix~D of the book (p.~2583) matches its chapters to the nine expositions,
and its table on p.~2646 locates 75 groups of proofs that the expositions leave
to the code. Appendix~A (p.~2537) collects questions, examples and
counterexamples to suggested extensions.

\subsection{Routes}

\begin{enumerate}[label=(\Alph*)]
\item \emph{The statement.} The overview, \S2~\cite{Ov}, for the definitions and
the formal statement; then Chapter~215 of the book for the top layer of the
proof.
\item \emph{The field case.} Part~2b~\cite{P2b}, read against Part~1a~\cite{P1a};
in the book, Chapter~185.
\item \emph{Local uniformization.} Part~1b~\cite{P1b}, then Part~II (\S\S11--15)
of Part~2b~\cite{P2b}; in the book, Chapters~183--185.
\item \emph{The two inputs.} Book, Parts I--VI, culminating in Chapter~169
(flows) and Chapter~175 (stable charts).
\item \emph{Mixed characteristic.} Part~2c~\cite{P2c}; in the book, Parts VII
and IX.
\item \emph{Semistable reduction, large characteristic, foliations.} \cite{PSS},
\cite{PLC} and \cite{PFol}; in the book, Parts XI and XII and Chapter~182.
\end{enumerate}

\subsection{Statements to check first}

A reader who wants to test the argument should start with the statements on which
the most rests. Page numbers refer to \hex{2612.02076v2}.
\begin{enumerate}
\item Theorem~169.1 (p.~1410) and Corollary~169.2 (p.~1411): approximate additive
flows (Theorems~\ref{thm:pf} and~\ref{thm:pfperfect}).
\item Theorem~168.3 (p.~1405): the descent from thirteen hypotheses
(Theorem~\ref{thm:descent}); among the hypotheses, Theorems~165.134 (p.~1339)
and 167.69 (p.~1400), the alternative at a wound flat level and terminal non-woundness.
\item Theorem~175.59 (p.~1552): stable charts adapted to axes over a perfect
ground (Theorem~\ref{thm:sc}); Corollary~175.53 (p.~1545): stable charts over all
grounds ($\mathrm{SC}_F$).
\item Lemma~42.16 (p.~385): bounded derivations imply thickness.
\item Theorem~184.6 (p.~1864): the slice (Theorem~\ref{thm:slice}).
\item Theorem~185.1 (p.~1866): local uniformization of thick valuations and
resolution over $F$-finite fields.
\item Theorems~179.38, 185.35 and 190.12 (pp.~1704, 1918, 1996): windows and
local snc structures in mixed characteristic.
\item Proposition~215.2 (p.~2429): Newton lifting (Proposition~\ref{prop:newton}).
\item Theorem~215.1 (p.~2418) and its proof: descent and the main theorem.
\end{enumerate}
In the expositions, the frames-return theorem~\cite[Thm.~1.4]{P2b}
(Theorem~\ref{thm:return}) and the patching theorem~\cite[\S8]{P1a}
(Theorem~\ref{thm:patching}) carry the global argument and deserve the same
attention, as does the one-variable step, whose wild case inside the value
group~\cite[\S5]{P1b} is the heart of local uniformization
(\S\ref{sec:exchange}).

\section{Credits}\label{sec:credits}

The proof is new in its overall construction, but it is built from a large body
of human work. The programme is Zariski's~\cite{Zar40,Zar44}. Hironaka's theorem
and its constructive descendants set the standard it meets in characteristic
zero~\cite{Hir64,Vil89,BM97,EV98,Wlo05,Kol07}. Its valuation theory rests on
Abhyankar, MacLane, Kaplansky and Kuhlmann~\cite{AbhVal,Abh56,Mac36,Kap42,Kuh10,KuhDefect},
and on Perron's algorithm and the toric geometry of~\cite{KKMS}; it extends the
local uniformization theorems of Knaf--Kuhlmann and
Temkin~\cite{KK05,KK09,Tem13}. The
descent of the flow theorem uses Artin--Schreier theory, the wound unipotent
groups of Tits, Oesterl\'e and Conrad--Gabber--Prasad~\cite{Oes84,CGP15}, and a
theorem of Ax~\cite{Ax70}; the slicing of frames uses torification from weak
factorization~\cite{AKMW02}. The geometry of the link is Thuillier's and
Kato's~\cite{Thu07,Kat94}, with toroidal methods from~\cite{KKMS}. The higher
derivations are Hasse and Schmidt's~\cite{HS37}, and the structure of complete
local rings is Cohen's~\cite{Coh46}. The lifting lemmas descend from Tougeron and
Elkik~\cite{Tou68,Elk73}. The comparison across characteristics uses Witt vectors and
untilts~\cite{Sch12,SW20} and the Jacobian criterion of Hochster and
Jeffries~\cite{HJ}. The characteristic-zero input is
Temkin's~\cite{Tem08,Tem12,Tem18}.
$F$-finiteness is controlled by the theorems of Kunz and Seydi~\cite{Kun69,Kun76,Hash15}.
The difficulties described in \S\ref{sec:hard} were analysed by Narasimhan, Moh
and Hauser~\cite{Nar83,Moh87,Hau03,Hau10}. The formal proof is the work of the
anonymous author of~\cite{Res}, and it was made public by Bhatt and
Koll\'ar~\cite{BK}.

\end{document}